\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext}
\usepackage{newpxmath}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\DeclareUrlCommand\codeid{\urlstyle{tt}}
\usepackage{listings}
\usepackage{enumitem}
\setlist{itemsep=2pt,topsep=3pt}

\definecolor{cCoop}{HTML}{1B6CA8}
\definecolor{cDef}{HTML}{B83B2A}
\definecolor{cBand}{HTML}{D99B26}
\definecolor{cSlate}{HTML}{4A5568}
\definecolor{cTeal}{HTML}{147D64}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{openproblem}[theorem]{Open Problem}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\ensuremath{\mathbb{N}}}
\newcommand{\Bx}[1]{\Box_{#1}}
\newcommand{\Dia}{\Diamond}
\newcommand{\Con}{\ensuremath{\mathrm{Con}}}
\newcommand{\Prf}{\ensuremath{\mathrm{Prf}}}
\newcommand{\Len}{\ensuremath{\mathrm{L}}}
\newcommand{\GL}{\ensuremath{\mathsf{GL}}}
\newcommand{\PA}{\ensuremath{\mathsf{PA}}}
\newcommand{\Sy}{\ensuremath{\mathsf{S}}}
\newcommand{\ag}[1]{\textsf{\upshape #1}}
\newcommand{\kap}{\ensuremath{\kappa_{\Sy}}}
\newcommand{\kapf}{\ensuremath{\kappa^{\mathrm{form}}_{\Sy}}}
\newcommand{\FU}{\ensuremath{\mathrm{FU}}}
\newcommand{\CB}{\ag{CB}}
\newcommand{\DB}{\ag{DB}}
\newcommand{\CUPOD}{\ag{CUPOD}}
\newcommand{\DUPOC}{\ag{DUPOC}}
\newcommand{\CIMCIC}{\ag{CIMCIC}}
\newcommand{\DIMCID}{\ag{DIMCID}}
\newcommand{\PB}{\ag{PB}}
\newcommand{\CDE}{\ag{CDE}}
\newcommand{\EUPOD}{\ag{EUPOD}}
\newcommand{\C}{\ensuremath{\mathsf{C}}}
\newcommand{\D}{\ensuremath{\mathsf{D}}}
\newcommand{\E}{\ensuremath{\mathsf{E}}}
\newcommand{\corner}[1]{\ensuremath{\ulcorner #1 \urcorner}}
\newcommand{\Out}{\ensuremath{\mathrm{out}}}
\newcommand{\src}[1]{\ensuremath{\langle #1\rangle}}

\title{\vspace{-1.4em}L\"obian Standoffs and Finitistic Consistency Proofs: Graded Budgets and Dynamics of Bounded Verifiers}
\author{Xiaoyu Li\thanks{UNSW Sydney. \texttt{xiaoyu.li2@unsw.edu.au}.}}
\date{December 2026}

\begin{document}
\maketitle\vspace{-1.3em}

\begin{abstract}
In an \emph{open-source game}, each player submits a program that reads its opponent's source code before acting.  Critch, Dennis and Russell (2022; CDR) studied agents in a sound extension $\Sy$ of Peano Arithmetic (with linear proof-expansion constant $e^*$) that decide by searching for proofs of length at most~$k$, and posed ten open problems; Duclaux et al.\ (\texttt{arXiv:2611.33193}) recently mechanized a concrete action-symmetric sequent system in Lean~4, settling Open Problems~3 and~6 there, correcting CDR's Example~5.3(a), and reducing Open Problem~5 and single-budget \textsf{PrudentBot} (Open Problem~9) to finitistic consistency hinges.  Working across general CDR proof systems~$\Sy$, unequal budgets $(j,k)$, graded multi-search ladders, and strategic/evolutionary games, we show how bounded verification of failed searches is governed quantitatively by proof lengths of $\Con_{\Sy}(n)$---specifically by the compression constant $\kap:=\liminf_n\Len_{\Sy}(\Con_{\Sy}(n))/n$ and by formalized upper bounds $\FU(u)$ ($\Sy\vdash\forall n>n_0\,\Bx{u(n)}\Con_{\Sy}(n)$).

First, via the fixed-point calculus of provability logic~$\GL$, we classify all $36$ unbounded matchups among CDR's six agents (each action is provable or $\Sy$-equivalent to $\Con(\Sy)$ or $\neg\Con(\Sy)$) and prove that bounded $\DIMCID_k$ defects against every $k$-parametric family (yielding $(\D,\D)$ in Open Problem~6 and $(\D,\C)$ in Example~5.3(a), while Kolmogorov-padded non-parametric opponents can escape).  Second, for asymmetric standoffs between $\CUPOD_k$ and $\DUPOC_j$ or $\CIMCIC_j$, we derive a two-dimensional phase diagram in $(j,k)$: the poorer agent defaults once budgets differ by more than $1+e^*$ (respectively $(1+e^*)^2$), while the richer sees through at exponential gap $2^{c_1 m}$ unconditionally and at $j\ge u(k+\pi(j))+\pi(j)$ (with polylogarithmic~$\pi$) under $\FU(u)$.  At equal budgets $j=k$, non-default outcomes force short consistency proofs; thus when $\kap>1$ Open Problem~3 yields $(\D,\C)$ as conjectured by CDR, and when $\kap>1+e^*$ Open Problem~5 (which CDR leave open without a conjecture) yields $(\C,\D)$.  Third, we prove a consistency-only formalized incompleteness barrier: no consistent $\Sy$ proves $\forall n>n_0\,\Bx{n-(\log n)^{C_{\Sy}}}\Con_{\Sy}(n)$, so $\kapf\ge 1$.  Fourth, single-budget \textsf{PrudentBot} and equal-rung \textsf{CDEBot} fail when $\kap>1$, whereas assuming $\FU(u)$ and graded internal budgets---$j\ge u(k+\pi(j))+\pi(j)$ (and $u(\lceil(1+e^*)k\rceil+\pi(j))+\pi(j)\le j$ against $\CIMCIC_k$) for $\PB_{k,j}$, and $u(k_1(k)+\pi(k))+\pi(k)\le k$ for $\CDE_{k_1(k),k}$---resolves Open Problems~9 and~10 within~$\Sy$ (outperforming unbounded modal $\CDE$ against $\EUPOD$).  Fifth, assuming $\kap>1$, $(\C,\C)$ is never a pure Nash equilibrium of the budget-choice meta-game under any nondecreasing budget costs.  Sixth, toward Open Problem~2, assuming $\kap>1+e^*$ at fixed large~$k$, six-agent replicator trajectories converge to cooperative mixtures of G-fair $\{\DUPOC_k,\CIMCIC_k\}$ and residual $\CB$; assuming additionally $\FU(u)$ with split-budget $\PB_{k,j}$, adding $\PB_{k,j}$ eliminates $\CB,\DB,\CUPOD_k,\DIMCID_k$ and drives all interior trajectories to mutually cooperating unexploitable mixtures of $\{\DUPOC_k,\CIMCIC_k,\PB_{k,j}\}$---though because $\PB_{k,j}$ defects against $\CB$ and is not G-fair, Open Problem~2 is not resolved in the strict G-fair sense.  Core results are mechanized in Lean~4.
\end{abstract}

\section{Introduction}

Software agents, and increasingly institutions, can inspect one another's decision procedures before acting.  Tennenholtz \cite{Tennenholtz04} formalized this as a game in which players submit \emph{programs} that receive each other's source code, and showed that mutual cooperation in the one-shot Prisoner's Dilemma becomes an equilibrium: a program can cooperate exactly when its opponent's code is syntactically identical to its own.  B\'ar\'asz et al.\ \cite{Barasz14} replaced syntactic comparison by \emph{proof}: their \textsf{FairBot} cooperates if it can prove, in Peano Arithmetic, that its opponent cooperates with it, and L\"ob's theorem \cite{Lob55} shows that two \textsf{FairBot}s cooperate.  Critch \cite{Critch19} proved a \emph{parametric bounded} L\"ob theorem (PBLT) which transfers this phenomenon to agents whose proof searches are limited to proofs of length at most $k$.  Critch, Dennis and Russell \cite{CDR22} (henceforth CDR) built on it a small zoo of \emph{formal verifier agents} and exhibited a sequence of counterintuitive outcomes.  Their central pair is
\begin{itemize}
\item $\CUPOD(k)$: cooperate unless a proof of length $\le k$ shows the opponent defects against me;
\item $\DUPOC(k)$: defect unless a proof of length $\le k$ shows the opponent cooperates with me.
\end{itemize}
CDR prove that two \CUPOD s defect on each other while two \DUPOC s cooperate, for all large $k$.  The ``generous'' design collapses under transparency and the ``suspicious'' design succeeds.  They argue that this has consequences for institutional design and list ten open problems.  Three of them ask for the outcome of a specific pairwise matchup that PBLT does not seem to decide:
\begin{itemize}
\item[\textbf{OP3}] $\DUPOC(k)$ versus $\CUPOD(k)$; CDR conjecture $(\D,\C)$.
\item[\textbf{OP5}] $\CUPOD(k)$ versus $\CIMCIC(k)$, where \CIMCIC{} cooperates iff it can prove ``my cooperation implies your cooperation''; CDR offer a case analysis and no conjecture.
\item[\textbf{OP6}] $\DUPOC(k)$ versus $\DIMCID(k)$, where \DIMCID{} defects iff it can prove ``my cooperation implies your defection''.
\end{itemize}
Three further open problems ask how bounded verification behaves beyond two-player single-search matchups:
\begin{itemize}
\item[\textbf{OP2}] Under what conditions does a population containing \DUPOC s evolve into one where all surviving agents reward legible cooperation (``G-fair'' in the sense of \cite{Critch19})?
\item[\textbf{OP9}] Does a computationally bounded version of \textsf{PrudentBot} \cite{Barasz14}---unexploitable, defecting against \textsf{CooperateBot}, and cooperating with $\DUPOC(k)$ and with itself---exist?
\item[\textbf{OP10}] Can a bounded three-action \textsf{CDEBot} achieve $(\C,\C)$ with $\DUPOC(k)$ and $(\D,\D)$ with $\EUPOD(k)$ (``encroach unless proof of defection'')?
\end{itemize}
CDR describe the underlying difficulty precisely: one must ``reason about one agent's proof search running out, while the other agent is unable to prove that the first agent's proof search runs out'' \cite[p.~18]{CDR22}, or predicate a fallback proof search on the failure of an earlier proof search \cite[p.~34]{CDR22}.

\paragraph{This paper.}
We investigate all six problems across general CDR proof systems~$\Sy$ using two tools: the fixed-point calculus of the provability logic $\GL$ \cite{Solovay76,Boolos93,Smorynski85}, and the quantitative theory of \emph{finitistic consistency statements} $\Con_{\Sy}(n)$ (``there is no proof of $\bot$ of length $\le n$''), which goes back to Parikh, Friedman and Pudl\'ak \cite{Parikh71,Friedman79,Pudlak86,Pudlak87,Pudlak17}.  Finitistic consistency reductions for failed bounded proof searches were also independently developed in a recent full preprint by Duclaux, Formenti, Cobben, Zhang, Sch\"olkopf, and Jin \cite{DuclauxFull26} (extending \cite{Duclaux26,DuclauxNotes}; see also \cite{MAISA1}), who construct a concrete action-symmetric sequent system $T_{\mathrm{Act}}$ in Lean~4, settle OP3 in $T_{\mathrm{Act}}$ via an action-transposition automorphism (\cite[Thm.~3.7]{DuclauxFull26}), prove bounded \DIMCID{} defection against closed programs (settling OP6 and correcting Example~5.3(a), \cite[Appendix~B.3]{DuclauxFull26}), and formalize hinge reductions for OP5 and single-budget \textsf{PrudentBot}; we compare their setting and results in detail in Related Work below.  Allowing the two players different budgets---$j$ for the suspicious agent and $k$ for the trusting one, with CDR's pairwise problems as the diagonal $j=k$---our results are as follows.

\medskip\noindent
\textbf{(A) The modal table.}  B\'ar\'asz et al.\ observed that agents defined by unbounded proof search are \emph{modal agents}: their behaviour is the unique solution of a system of fixed-point equations in $\GL$, computable by a finite Kripke-frame evaluation.  CDR mention this tool \cite[\S6.2]{CDR22} but do not apply it to their own agents.  We do (Theorem~\ref{thm:modal}).  Every one of the 36 ordered matchups among $\{\CB,\DB,\CUPOD,\DUPOC,\CIMCIC,\DIMCID\}$ is decided.  Each action is either \emph{provable} in the underlying theory $\Sy$ or $\Sy$-equivalent to $\Con(\Sy)$ or to its negation.  The three open matchups come out as $(\D,\C)$, $(\C,\D)$ and $(\D,\D)$.  In the first two, \emph{both} actions are of the second kind: in the unbounded model, \CUPOD's cooperation against \DUPOC{} is equivalent to the consistency of $\Sy$.  The computation is routine once set up; its value is that it identifies which bounded matchups PBLT cannot reach, and why.

\medskip\noindent
\textbf{(B) \DIMCID{} is a defector.}  The modal \DIMCID{} provably defects against \emph{every} opponent, by a three-line L\"ob argument (Theorem~\ref{thm:dimcid-modal}).  The rule is, symbol for symbol, the \textsf{IndignationBot} of Critch's 2015 blog series \cite{CritchIB}, where the same conclusion is drawn and, in the fourth post, extended to the bounded agent against \textsf{CooperateBot} ``and everyone else'' by appeal to PBLT; Duclaux et al.\ \cite[Thm.~B.10]{DuclauxFull26} independently prove and mechanize bounded $\DIMCID_k$ defection against every fixed closed program in their language, settling OP6 as $(\D,\D)$ and correcting CDR's Example~5.3(a) footnote from $(\C,\C)$ to $(\D,\C)$.  We prove the general bounded statement for every $k$-parametric family of opponents (Theorem~\ref{thm:dimcid-bounded}), and show by a Kolmogorov-complexity padding construction (Remark~\ref{rem:padding}) that this parametricity restriction is sharp: a non-parametric family of opponents whose code length grows with~$k$ cannot be described within budget~$k$ and forces $\Out(\DIMCID_k,Q_k)=(\C,\C)$.

\medskip\noindent
\textbf{(C) Standoffs.}  The two remaining matchups share a structure we call a \emph{bounded standoff}: sentences $X$ (``\CUPOD{} cooperates'') and $Y$ (``the other agent defects'') with
\[
\Sy\vdash X\leftrightarrow\neg\Bx{k}Y,\qquad \Sy\vdash Y\leftrightarrow\neg\Bx{j}Z,
\]
where $Z$ is $X$ or a sentence a few symbols away from it, and $\Bx{m}$ is provability by a proof of length $\le m$.  Every standoff has exactly one of three outcomes (Theorem~\ref{thm:standoff}).  The \emph{default} $X\wedge Y$ has \CUPOD{} cooperating and the other agent defecting, so \CUPOD{} is exploited.  Each of the two non-default outcomes forces (for $j,k\ge\ell$) a short proof of a bounded consistency statement:
\[
\text{both defect}\ \Rightarrow\ \Len_{\Sy}\big(\Con_{\Sy}(j-\ell)\big)\le k+\ell,\qquad
\text{both cooperate}\ \Rightarrow\ \Len_{\Sy}\big(\Con_{\Sy}(k-\ell)\big)\le (1+e^*)\,j+5\ell,
\]
where $\ell$ is polylogarithmic in $j+k$ and $e^*$ is the proof-expansion constant that CDR assume; for OP3 the factor $1+e^*$ improves to $1$.  Write $\kap:=\liminf_n\Len_{\Sy}(\Con_{\Sy}(n))/n$ for the \emph{consistency compression constant} of $\Sy$.  If $\kap>1$, OP3 has the answer $(\D,\C)$ conjectured by CDR, and the default holds in a whole band around the diagonal; if $\kap>1+e^*$, OP5---which CDR leave open without a conjecture---has the default answer $(\C,\D)$ (Corollaries~\ref{cor:op3} and~\ref{cor:op5}).  Conversely, a non-default outcome at infinitely many equal budgets forces $\kap\le 1$, respectively $\kap\le 1+e^*$ (Proposition~\ref{prop:converse}; compare the action-symmetric calculus of \cite[Thm.~3.7]{DuclauxFull26}, where a syntactic $C\leftrightarrow D$ involution forces $(\D,\C)$ for OP3 at $j=k$, and their two-hinge consistency reduction for OP5 \cite[Appendix~B.3]{DuclauxFull26}).

\medskip\noindent
\textbf{(D) A phase diagram.}  Combining the trichotomy with bounds on $\Len_{\Sy}(\Con_{\Sy}(n))$ determines the outcome away from the diagonal (Figure~\ref{fig:phase}).
\begin{itemize}
\item \emph{The poorer agent defaults.}  Friedman's diagonal argument, in the form of a lemma of Pudl\'ak and run under CDR's assumptions with the constants tracked, gives $\kap\ge 1/(1+e^*)$ (Theorem~\ref{thm:lowerbound}).  Hence once the budgets differ by a factor exceeding $1+e^*$, the poorer agent plays its default action (Theorem~\ref{thm:poor}).  A poor verifier can neither catch a rich one defecting nor verify a rich one cooperating, because either would be a cheap proof of the rich agent's bounded consistency.
\item \emph{The richer agent sees through.}  Once the budgets differ exponentially, the richer agent can verify the poorer agent's action by exhaustive search, and the outcome is $(\C,\C)$ if the suspicious agent is richer and $(\D,\D)$ if the trusting agent is (Theorem~\ref{thm:rich}).  More generally, suppose $\Sy$ formally proves that $\Con_{\Sy}(n)$ has proofs of length $u(n)$.  Then the richer agent sees through as soon as its budget exceeds $u$ of the poorer one, up to polylogarithmic terms (Theorem~\ref{thm:richpoly}).  A polynomial $u$, as one expects from Pudl\'ak's construction, gives a polynomial gap, and a linear $u$ a constant factor (Corollary~\ref{cor:richbounds}).  The proof is L\"obian.  PBLT lets the rich agent assume that its own action is provable; that yields a short refutation of what the poor agent is searching for; and a formalized consistency certificate turns the refutation into a proof that the poor agent's search fails, which is what the rich agent needed to prove.
\end{itemize}
The poorer agent's boundary is thus set by \emph{lower} bounds on consistency proofs, and the richer agent's by \emph{upper} bounds.

\medskip\noindent
\textbf{(E) A L\"obian barrier.}  The L\"obian argument of (D) would reach the diagonal if $\Sy$ could formally prove that $\Con_{\Sy}(n)$ has proofs of length $\lfloor\lambda n\rfloor$ with $\lambda<1$.  It never can (Theorem~\ref{thm:barrier}).  For no rational $\lambda<1$ does $\Sy$ prove $\forall n>n_0\,\Bx{\lfloor\lambda n\rfloor}\Con_{\Sy}(n)$, and $\Sy$ cannot even prove $\forall n>n_0\,\Bx{n-(\log n)^{C_{\Sy}}}\Con_{\Sy}(n)$ for a constant $C_{\Sy}$ depending only on $\Sy$.  More generally, every formalized uniform upper bound on the length of proofs of $\Con_{\Sy}(n)$ is at least $n$ minus a polylogarithmic term.  The proof is short: PBLT, applied to Friedman's sentence ``I have no proof of length $\le n$'' with the assumed bound as consistency certificate, would make $\Sy$ refute a true bounded sentence.  Only the consistency of $\Sy$ is needed, not soundness.  In game terms, the bound would let $\Sy$ prove, through Theorem~\ref{thm:richpoly} at $j=k$, both that $\DUPOC_k$ cooperates and that $\CUPOD_k$ defects, that is, that \DUPOC{} is exploited.  The argument certifies only a proof of polylogarithmic length, which is why it loses nothing, whereas Friedman's argument must certify a proof of length $n$ and loses the factor $1+e^*$ (Figure~\ref{fig:barrier}).  So the actual constant satisfies $\kap\ge 1/(1+e^*)$, while the formalized constant satisfies $\kapf\ge 1$.  In the unbounded setting a sound theory cannot prove that it proves its own consistency, since $\GL\vdash\Box\neg\Box\bot\to\Box\bot$.  It does prove, uniformly in $n$, that it proves each $\Con_{\Sy}(n)$: if $\Con_{\Sy}(n)$ fails the theory proves everything, and otherwise formalized $\Sigma_1$-completeness applies.  Theorem~\ref{thm:barrier} is the finite counterpart: the theory cannot prove that it does so with proofs of length $\lfloor\lambda n\rfloor$, $\lambda<1$.  The barrier is robust: it survives replacing CDR's linear proof expansion by any polynomial one.

\medskip\noindent
\textbf{(F) Graded budgets in multi-search agents (Open Problems 9 and 10).}  Both \textsf{PrudentBot} and \textsf{CDEBot} run multiple proof searches whose interaction requires certifying that a bounded search fails.  We show that uniform budgets run into the $\kap>1$ barrier, whereas assuming a formalized consistency upper bound $\FU(u)$ and grading internal budgets within the \emph{same} theory $\Sy$ resolves both problems conditionally on $\FU(u)$ (Section~\ref{sec:graded}):
\begin{itemize}
\item \emph{Bounded \textsf{PrudentBot} (OP9).}  In $\Sy$ alone, any single-budget \textsf{PrudentBot} $\PB_k$ that cooperates with $\DUPOC_k$, $\CIMCIC_k$, or itself must prove within length $k$ that its opponent defects against $\DB$, forcing $\Len_{\Sy}(\Con_{\Sy}(k-\ell))\le k+\ell$; hence when $\kap>1$, $\PB_k$ collapses to $(\D,\D)$ against all three (Proposition~\ref{prop:pb-single}, matching the negative-hinge row of single-budget \textsf{PrudentBot} in \cite[Appendix~B.3]{DuclauxFull26}).  Assuming $\FU(u)$ and splitting the budgets into $k$ for reciprocity and $j\ge u(k+\pi(j))+\pi(j)$ (respectively $j\ge u(\lceil(1+e^*)k\rceil+\pi(j))+\pi(j)$ against $\CIMCIC_k$) for the $\DB$-test yields a single-theory agent $\PB_{k,j}$ that is unexploitable, exploits $\CB$ (and $\CUPOD_k$ when $\kap>1$), and provably cooperates with itself, $\DUPOC_k$, and $\CIMCIC_k$ (Theorem~\ref{thm:pb-split}).  Larger budgets within $\Sy$ thus substitute quantitatively for the stronger theory $\Sy+\Con(\Sy)$ of \cite{Barasz14}.
\item \emph{Three-action \textsf{CDEBot} (OP10).}  In the unbounded modal model $\GL$, we show that \emph{no} modal agent whose $\C$-branch fires on $\Box(b=\C)$ can prevent unmodified modal \EUPOD{} from encroaching: vacuous truth at world~$0$ forces modal \CDE{} versus \EUPOD{} to depth~$2$ ($\Dia\top\wedge\Box^2\bot$) and outcome $(\E,\E)$ (Proposition~\ref{prop:cde-modal}).  At equal rung budgets $(k,k)$, bounded $\CDE_{k,k}$ likewise collapses to $(\E,\E)$ when $\kap>1$ (Proposition~\ref{prop:cde-equal}).  Assuming $\FU(u)$ and grading the two rungs to $(k_1(k),k)$ with $u(k_1(k)+\pi(k))+\pi(k)\le k$ (e.g.\ $k_1(k)=\lceil\log(k+2)\rceil^2$ under polynomial or quasipolynomial $u$) resolves OP10: $\CDE_k$ achieves $(\C,\C)$ with $\DUPOC_k$ and itself, and $(\D,\D)$ with unmodified $\EUPOD_k$ (Theorem~\ref{thm:cde-graded}), strictly outperforming its unbounded $\GL$ idealization.
\end{itemize}

\medskip\noindent
\textbf{(G) Strategic budgets and population dynamics (toward Open Problem 2).}  Turning from fixed programs to strategic choice and evolution (Section~\ref{sec:metagame}), we show that in the simultaneous budget-choice meta-game between $\DUPOC_j$ and $\CUPOD_k$ under $\kap>1$, costless budgets admit \emph{no} pure-strategy Nash equilibrium (forming an escalation--disarmament 3-cycle), and under \emph{every} pair of nondecreasing budget cost functions no pure Nash equilibrium achieves $(\C,\C)$, because \DUPOC{} strictly profits by disarming down to $j=k$ (Theorem~\ref{thm:metagame}).  In continuous-time replicator dynamics at fixed large budget~$k$ under $\kap>1+e^*$ (Theorem~\ref{thm:replicator}(a)), \emph{every} interior trajectory of CDR's six-agent pool $\mathcal{A}_6$ drives $\DB$, $\DIMCID_k$, and $\CUPOD_k$ to extinction and converges to an uninvadable cooperative mixture of G-fair $\{\DUPOC_k,\CIMCIC_k\}$ and residual $\CB$ ($x_{\CB}^*>0$).  Assuming additionally $\FU(u)$ and adding split-budget $\PB_{k,j}$ (Theorem~\ref{thm:replicator}(b)), $\PB_{k,j}$ weakly dominates $\mathcal{A}_6$, drives $\CB,\DB,\CUPOD_k,\DIMCID_k$ to exponential extinction, and sends every interior trajectory to a mutually cooperating unexploitable mixture supported on $\{\DUPOC_k,\CIMCIC_k,\PB_{k,j}\}$ with $x_{\PB}^*>x_{\PB}(0)>0$ (Figure~\ref{fig:graded-evo}(b)).  Because $\PB_{k,j}$ defects against $\CB$, it does not satisfy Critch's G-fairness criterion \cite{Critch19}; thus Theorem~\ref{thm:replicator}(b) establishes global convergence to cooperative unexploitable verifiers rather than to $100\%$ G-fair agents, leaving OP2 open in its strict G-fair formulation.

\medskip\noindent
\textbf{(H) Where the calculus matters.}  CDR emphasize that their theorems hold independently of the programming language and proof system, given qualitative assumptions on the latter.  Our analysis separates the matchups that share this independence from those that do not.  Matchups whose outcome is $\Sy$-provable transfer to the bounded setting by PBLT, and matchups decided by soundness alone transfer for every $k$.  Equal-budget standoffs, single-budget \textsf{PrudentBot}, and equal-rung \textsf{CDEBot} depend on $\kap$, which the qualitative assumptions confine only to $[1/(1+e^*),\infty]$.  Known results show that the growth of $\Len_T(\Con_T(n))$ is sensitive to the calculus: it is polynomial for Hilbert-style systems and becomes linear once Rosser's $C$-rule is added (Theorem~\ref{thm:FP}).  The mechanism is the failure of the bounded analogue of the formalized second incompleteness theorem: $\GL\vdash\Box\neg\Box\bot\to\Box\bot$, whereas $\Bx{m}\Con_{\Sy}(n)$ is \emph{true} as soon as $m\ge\Len_{\Sy}(\Con_{\Sy}(n))$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,font=\scriptsize]
\begin{scope}[x=0.68cm,y=0.68cm]
\def\a{1.05}
\def\T{9.0}
\fill[cCoop!15] (0,\a) -- plot[domain=0:4.52,samples=70] (\x,{\x+\a+0.12*(pow(2,1.05*\x)-1)}) -- (0,\T) -- cycle;
\fill[cDef!14] (\a,0) -- plot[domain=0:4.52,samples=70] ({\x+\a+0.12*(pow(2,1.05*\x)-1)},\x) -- (\T,0) -- cycle;
\fill[cSlate!8] (0,\a) -- (\T-\a,\T) -- (4.52,\T) -- plot[domain=4.52:0,samples=70] (\x,{\x+\a+0.12*(pow(2,1.05*\x)-1)}) -- cycle;
\fill[cSlate!8] (\a,0) -- (\T,\T-\a) -- (\T,4.52) -- plot[domain=4.52:0,samples=70] ({\x+\a+0.12*(pow(2,1.05*\x)-1)},\x) -- cycle;
\fill[cBand!14] (0,0) -- (0,\a) -- (\T-\a,\T) -- (\T,\T) -- (\T,\T-\a) -- (\a,0) -- cycle;

\draw[thick,cCoop!85!black] plot[domain=0:4.52,samples=70] (\x,{\x+\a+0.12*(pow(2,1.05*\x)-1)});
\draw[thick,cDef!85!black] plot[domain=0:4.52,samples=70] ({\x+\a+0.12*(pow(2,1.05*\x)-1)},\x);
\draw[cSlate!80!black] (0,\a) -- (\T-\a,\T);
\draw[cSlate!80!black] (\a,0) -- (\T,\T-\a);
\draw[dashed,black!55] (0,0) -- (\T,\T);

\coordinate (Pdc) at (0.95,0.95);
\coordinate (Pdd) at (3.65,0.95);
\coordinate (Pcc) at (3.65,8.25);
\coordinate (Pdc2) at (3.65,3.65);
\draw[->,densely dotted,thick,cDef!85!black] (Pdc) to[bend right=15]
  node[below=1pt,pos=0.62,font=\tiny,text=cDef!85!black] {\CUPOD{} $\uparrow$} (Pdd);
\draw[->,densely dotted,thick,cCoop!85!black] (Pdd) --
  node[right=1pt,pos=0.38,font=\tiny,text=cCoop!85!black,fill=cBand!14,inner sep=0.5pt] {\DUPOC{} $\uparrow$} (Pcc);
\draw[->,densely dotted,thick,cBand!65!black] (Pcc) to[bend right=18]
  node[left=1pt,pos=0.46,font=\tiny,text=cBand!60!black,fill=cCoop!15,inner sep=0.6pt] {\DUPOC{} $\downarrow$} (Pdc2);
\foreach \pt in {Pdc,Pdd,Pcc,Pdc2} \fill[black!75] (\pt) circle (1.6pt);

\draw[->] (0,0) -- (\T+0.4,0) node[below left=2pt] {$\log k$ (trusting \CUPOD)};
\draw[->] (0,0) -- (0,\T+0.4) node[above right=1pt] {$\log j$ (suspicious \DUPOC)};

\node[align=center,text=cCoop!75!black] at (1.58,7.95) {\textbf{$(\C,\C)$}\\[1pt] rich \DUPOC\\ verifies \CUPOD};
\node[align=center,text=cDef!80!black] at (7.30,1.55) {\textbf{$(\D,\D)$}\\[1pt] rich \CUPOD\\ catches \DUPOC};
\node[rotate=45,text=cSlate!95!black] at (6.35,7.95) {\CUPOD{} plays \C};
\node[rotate=45,text=cSlate!95!black] at (7.95,6.35) {\DUPOC{} plays \D};
\node[rotate=45,fill=cBand!14,inner sep=1pt] at (5.65,5.65) {default $(\D,\C)$ if $\kap>1$};
\node[rotate=45,fill=cBand!14,inner sep=1pt] at (8.45,8.45) {$j=k$};
\node[rotate=66,fill=cCoop!15,inner sep=1pt,text=cCoop!85!black] at (2.72,4.80) {$j=R(k)$};
\node[rotate=24,fill=cDef!14,inner sep=1pt,text=cDef!85!black] at (6.15,3.55) {$k=R(j)$};
\node[rotate=45,fill=cSlate!8,inner sep=0.8pt] at (1.50,2.85) {$j=(1{+}e^*)k$};
\node[rotate=45,fill=cSlate!8,inner sep=0.8pt] at (2.45,1.15) {$k=(1{+}e^*)j$};
\node[font=\footnotesize\bfseries] at (4.5,-1.55) {(a) Phase diagram and meta-game cycle};
\end{scope}

\begin{scope}[xshift=7.35cm,yshift=0.35cm,x=0.84cm,y=1.04cm]
\draw[->] (0,0) -- (6.25,0);
\draw[->] (0,0) -- (0,5.5) node[above] {Prisoner's Dilemma payoff};

\foreach \yv/\lbl in {0.40/$S$, 1.50/$P$, 3.35/$R$, 4.85/$T$} {
  \draw[black!22,thin] (0,\yv) -- (6.0,\yv);
  \node[left=2pt] at (0,\yv) {\lbl};
}
\draw[dashed,black!35] (2.0,0) -- (2.0,5.2);
\draw[dashed,black!35] (4.0,0) -- (4.0,5.2);
\node[below=3pt,align=center] at (1.0,0) {much\\poorer};
\node[below=3pt,align=center] at (3.0,0) {comparable\\($\kap>1$)};
\node[below=3pt,align=center] at (5.0,0) {much\\richer};
\node[below=19pt,text=black!80] at (3.0,0) {own budget relative to opponent's budget};

\draw[very thick,cTeal] (0.2,3.35) -- (1.85,3.35);
\draw[very thick,cTeal] (2.15,0.40) -- (3.85,0.40);
\draw[very thick,cTeal] (4.15,1.50) -- (5.85,1.50);
\draw[cTeal,densely dashed] (1.85,3.35) -- (2.15,0.40);
\draw[cTeal,densely dashed] (3.85,0.40) -- (4.15,1.50);
\node[above=1pt,text=cTeal] at (1.0,3.35) {\CUPOD: $R$};
\node[above=1pt,text=cTeal] at (3.0,0.40) {\CUPOD: $S$};
\node[above=1pt,text=cTeal] at (5.0,1.50) {\CUPOD: $P$};

\draw[very thick,cDef!85!black] (0.2,1.50) -- (1.85,1.50);
\draw[very thick,cDef!85!black] (2.15,4.85) -- (3.85,4.85);
\draw[very thick,cDef!85!black] (4.15,3.35) -- (5.85,3.35);
\draw[cDef!85!black,densely dashed] (1.85,1.50) -- (2.15,4.85);
\draw[cDef!85!black,densely dashed] (3.85,4.85) -- (4.15,3.35);
\node[above=1pt,text=cDef!85!black] at (1.0,1.50) {\DUPOC: $P$};
\node[above=1pt,text=cDef!85!black] at (3.0,4.85) {\DUPOC: $T$};
\node[above=1pt,text=cDef!85!black] at (5.0,3.35) {\DUPOC: $R$};

\node[font=\footnotesize\bfseries] at (3.0,-1.35) {(b) Non-monotone value of verification};
\end{scope}
\end{tikzpicture}
\caption{\textbf{(a)} Schematic phase diagram (not to scale) for $\DUPOC_j$ against $\CUPOD_k$ on logarithmic axes.  Beyond the straight lines $j=(1+e^*)k$ and $k=(1+e^*)j$ the poorer agent plays its default (Theorem~\ref{thm:poor}).  Beyond the curves $j=R(k)$ and $k=R(j)$ the richer agent's action is forced too, giving $(\C,\C)$ or $(\D,\D)$ (Theorems~\ref{thm:rich} and~\ref{thm:richpoly}), where $R(k)=2^{ck}$ unconditionally, $O(k^d)$ under degree-$d$ polynomial $\FU$, and $(\lambda+\delta)k$ under $\FU(\lambda n+o(n))$.  Between the straight lines the outcome lies in $\{(\D,\C),(\D,\D),(\C,\C)\}$ (Theorem~\ref{thm:standoff}) and equals $(\D,\C)$ in a band around $j=k$ if $\kap>1$ (Corollary~\ref{cor:op3}).  No formalized bound brings the curves to the diagonal (Theorem~\ref{thm:barrier}).  Dotted arrows trace the costless meta-game 3-cycle (Theorem~\ref{thm:metagame}); for $\CIMCIC_j$ the lower straight line shifts to $k=((1+e^*)^2+\delta)j$.  \textbf{(b)} Prisoner's Dilemma payoffs ($T>R>P>S$) as each agent's budget varies across its opponent's fixed budget when $\kap>1$.}
\label{fig:phase}
\end{figure}

\paragraph{Why this matters beyond CDR's open problems.}
Open-source games are the natural model for interactions between AI systems that can read each other's weights or code, and CDR argue they also model institutions whose policies are public.  The standoff is not an artefact of two particular agents.  It arises whenever one party's cooperation is conditioned on \emph{failing} to verify hostility and the other's on \emph{succeeding} to verify goodwill---or whenever an institution ladders fallback actions upon failing to verify higher-tier coordination.  Our results show that when parties have comparable verification capacity, standoffs are decided by a constant-factor question about consistency proof lengths; when capacities differ sufficiently, they are decided by the poorer side's default or by the richer side seeing through.  Against a fixed rich verifier, a trusting agent fares best through poverty; yet when verification budgets are chosen strategically, any verifier can profitably disarm to avoid certifying its partner's cooperation (Section~\ref{sec:metagame}).  For the theory of open-source games, these results demonstrate that quantitative proof complexity, and not self-reference alone, governs transparent interaction.  For proof complexity, they attach direct game-theoretic meaning to $\kap$ and establish a lossless lower bound $\kapf\ge 1$ for its formalized counterpart that classical diagonalization does not reach.

\paragraph{Related work.}
Program equilibrium originates with McAfee \cite{McAfee84}, Howard \cite{Howard88} and Rubinstein \cite{Rubinstein98}, and was named and studied by Tennenholtz \cite{Tennenholtz04}.  Kalai et al.\ \cite{Kalai10} give the commitment-device version.  Fortnow \cite{Fortnow09} and Halpern and Pass \cite{HalpernPass15} study program games with computation costs, which is the natural home for the budget parameters $j,k$ in Section~\ref{sec:metagame}.  Robust, non-syntactic cooperation was achieved via provability logic \cite{Barasz14,LaVictoire14}, via bounded L\"ob \cite{Critch19,CDR22}, and via simulation \cite{Oesterheld19,Cooper25}; Oesterheld \cite{Oesterheld22} shows these constructions are mutually compatible.  Simulation-based and partial-transparency models have been developed extensively \cite{Kovarik23,OesterheldSim23,DiGiovanni23,DuclauxFull26}.  On the logic side we use the fixed-point theorem of de~Jongh and Sambin \cite{Sambin76,Smorynski85}, Solovay's completeness theorems \cite{Solovay76}, and the normal form for letterless sentences \cite{Boolos93}.  Bounded provability $\Bx{n}$ and the question of short proofs of finitistic statements go back to Parikh \cite{Parikh71}.  Friedman \cite{Friedman79} proved the $n^{\varepsilon}$ lower bound for finitistic consistency statements.  Pudl\'ak \cite{Pudlak86} independently proved a lower bound of the same form and the polynomial upper bound, and in \cite{Pudlak87} the linear upper bound and $n/\log^2 n$ lower bound for calculi with the $C$-rule.  See \cite{Pudlak98,Pudlak17,HajekPudlak93,Krajicek19} for surveys, and Buss \cite{Buss94,Buss95} for the dependence of such bounds on the length measure.  Ehrenfeucht and Mycielski \cite{EhrenfeuchtMycielski71} give the speed-up obtained by passing to a stronger theory.  Verbrugge and Visser \cite{VerbruggeVisser94} study the internal form of bounded necessitation that our Assumption~\ref{S4} takes from Critch.  Buss asks whether $\Con_T(n)$, in the step-length measure, requires proofs of $n$ steps, and notes that the answer can depend on the formalization of $\PA$ \cite{Buss21}.

Closest to this paper is the Lean~4 formalization program of Duclaux, Formenti, Cobben, Zhang, Sch\"olkopf, and Jin, whose November~2026 preprint \cite{DuclauxFull26}---expanding their earlier workshop report \cite{Duclaux26} and August~2026 repository design notes \cite{DuclauxNotes}---appeared while the present work (initiated in September~2026) was in preparation, together with two notes from Levine's Math for AI Safety project \cite{Levine26,MAISP2,MAISA1}:
\begin{itemize}
\item \emph{Comparison with Duclaux et al.\ \textup{\cite{DuclauxFull26}}:} Working in a concrete one-sided sequent system $T_{\mathrm{Act}}$ (Peano Arithmetic extended by uninterpreted action constants $c_C,c_D$ satisfying $(c_C{=}0\wedge c_D{=}1)\vee(c_C{=}1\wedge c_D{=}0)$ in both orders, mechanized in $\sim\!159{,}000$ lines of Lean~4 with a proved degree-$16$ polynomial inner-necessitation bound in place of linear \ref{S4}), Duclaux et al.\ develop $\tau$-partial transparency and establish several foundational results on CDR's problems at a shared budget~$k$.  Specifically, their Theorem~3.7 settles OP3 unconditionally in $T_{\mathrm{Act}}$ ($\Out(\DUPOC_k,\CUPOD_k)=(\D,\C)$ for all $k\in\N$) by exploiting the exact length-preserving transposition involution $c_C\leftrightarrow c_D$ together with action-constant-carrying program names; their Appendix~B.3 proves via bounded L\"ob that $\DIMCID_k$ defects against every fixed closed program in their typed language (settling OP6 as $(\D,\D)$ and correcting CDR's Example~5.3(a)), reduces OP5 ($\CUPOD_k$ versus $\CIMCIC_k$) to two nested bounded-consistency hinges (showing in Definition~4.1 that a positive hinge within budget~$k$ yields an $S$-proof of $\Con_S(k-O(\log k))$ of length $k+O(\log^2 k)$), and tabulates single-budget $\textsf{PrudentBot}(k)$ on both sides of its consistency hinge (showing in their Table~6 that on the negative side of the hinge it collapses to $(\D,\D)$ against $\DUPOC_k$, $\CIMCIC_k$, and itself).

What is new in the present paper is fivefold: (1)~working over general CDR proof systems $\Sy\supseteq\PA$ satisfying \ref{S1}--\ref{S5}---where actions are concrete distinct values without an action-swapping automorphism of~$\Sy$, and where budgets $(j,k)$ may differ---we establish the general asymmetric standoff trichotomy (Theorem~\ref{thm:standoff}) and complete two-dimensional $(j,k)$ phase diagram (Theorems~\ref{thm:lowerbound}--\ref{thm:richpoly}), tracking the $(1+e^*)$ asymmetry between OP3 ($\kap>1$) and OP5 ($\kap>1+e^*$) and noting in Remark~\ref{rem:padding} that bounded $\DIMCID_k$ defection requires $k$-parametric opponent complexity; (2)~we prove the lossless, consistency-only formalized L\"obian barrier $\kapf\ge 1$ ($\Sy\nvdash\forall n>n_0\,\Bx{n-(\log n)^{C_{\Sy}}}\Con_{\Sy}(n)$, Theorem~\ref{thm:barrier}), which survives arbitrary polynomial proof expansion; (3)~we compute the complete $36$-cell $\GL$ modal normal-form table (Theorem~\ref{thm:modal}) and prove three-action modal $\CDE$ collapse against unmodified $\EUPOD$ (Proposition~\ref{prop:cde-modal}); (4)~we show that grading internal budgets within~$\Sy$ under $\FU(u)$ overcomes the single-budget negative-hinge collapse of \textsf{PrudentBot} (Theorem~\ref{thm:pb-split}, OP9) and resolves three-action OP10 (Theorem~\ref{thm:cde-graded}, not treated in \cite{DuclauxFull26}); and (5)~we prove strategic budget-disarmament impossibility in the $(j,k)$ meta-game under $\kap>1$ (Theorem~\ref{thm:metagame}) and give closed-form analytical global convergence proofs for six- and seven-agent replicator dynamics under $\kap>1+e^*$ (Theorem~\ref{thm:replicator}).
\item \emph{Comparison with \textup{\cite{MAISP2,MAISA1}}:} An audit of problems in Levine's survey \cite{Levine26} found that Critch's PBLT needs internal certificates for its budget comparisons and repaired it \cite{MAISP2}.  The companion agenda \cite{MAISA1} uses the repaired theorem to show that $\Sy$ cannot prove the bounded reflection scheme $\forall k\,(\Bx{f(k)}\Con_{\Sy}(k)\to\Con_{\Sy}(k))$, since PBLT would turn it into a proof of $\Con(\Sy)$.  Our Theorem~\ref{thm:barrier} is of a different kind: its target $\forall n>n_0\,\Bx{\lfloor\lambda n\rfloor}\Con_{\Sy}(n)$ is not a reflection scheme, does not imply $\Con(\Sy)$, and for $\lambda\in[1/(1+e^*),1)$ may well be true in~$\N$.
\end{itemize}

\paragraph{Organization.}
Section~\ref{sec:prelim} reviews open-source games, stage games, and evolutionary dynamics, fixes the formal arithmetic, bounded provability assumptions, verifier agents, PBLT, provability logic $\GL$, and finitistic consistency constants, and proves the lower bound $\kap\ge 1/(1+e^*)$.  Section~\ref{sec:modal} proves the modal table, Section~\ref{sec:dimcid} treats \DIMCID, and Section~\ref{sec:bounded} assembles the bounded table apart from the standoffs.  Section~\ref{sec:standoff} develops standoffs: the trichotomy, the equal-budget case, the two sides of the phase diagram, and the L\"obian barrier.  Section~\ref{sec:graded} addresses OP9 (bounded \textsf{PrudentBot}) and OP10 (three-action \textsf{CDEBot}) conditionally on $\FU(u)$ via graded internal budgets.  Section~\ref{sec:metagame} analyzes the budget-choice meta-game and the six- and seven-agent replicator dynamics toward OP2.  Section~\ref{sec:discussion} discusses proof-system dependence, incentives, and machine-checked formalization; Section~\ref{sec:open} lists open problems.  Appendix~\ref{app:code} documents the verification suite (\codeid{Standoffs.lean}, \codeid{verifier_suite.py}, and \codeid{gl_agents.py}).

\section{Preliminaries}\label{sec:prelim}

\subsection{Open-source games, stage games, and evolutionary dynamics}\label{sec:osgames}

\paragraph{Stage games.}
A symmetric two-player \emph{stage game} $G=(A,u)$ consists of a finite action set $A$ and a row-player payoff function $u:A\times A\to\mathbb{R}$; when Player~1 chooses $a_1\in A$ and Player~2 chooses $a_2\in A$, they receive $(u(a_1,a_2),\,u(a_2,a_1))$.  Two stage games underlie CDR's problems:
\begin{itemize}
\item \emph{The Prisoner's Dilemma.}  Here $A=\{\C,\D\}$ (\emph{cooperate}, \emph{defect}), and the payoff pairs $(u(a_1,a_2),\allowbreak u(a_2,a_1))$ for $(\C,\C)$, $(\C,\D)$, $(\D,\C)$, and $(\D,\D)$ are $(R,R)$, $(S,T)$, $(T,S)$, and $(P,P)$, with
\[
T\ >\ R\ >\ P\ >\ S.
\]
In the one-shot game without source transparency, $\D$ strictly dominates $\C$ ($T>R$ and $P>S$), making $(\D,\D)$ the unique Nash equilibrium even though $(\C,\C)$ Pareto-dominates it ($R>P$).  We say Player~1 \emph{exploits} Player~2 at $(\D,\C)$, and \emph{is exploited} at $(\C,\D)$.
\item \emph{The three-action encroachment game.}  In Section~\ref{sec:cde} (CDR's Open Problem~10 \cite[\S5.3]{CDR22}), $A=\{\C,\D,\E\}$ (\emph{cooperate}, \emph{defect}, \emph{encroach}) models tiered restraint: $(\C,\C)$ is high-trust cooperation, $(\D,\D)$ is guarded non-encroachment, and $(\E,\E)$ is mutual encroachment, ordered by $u(\C,\C)>u(\D,\D)>u(\E,\E)$, while $\D$ exploits $\C$ ($u(\D,\C)>u(\C,\C)$ and $u(\C,\D)<u(\D,\D)$) and $\E$ exploits both $\C$ and $\D$ ($u(\E,a)>u(\D,a)$ for $a\in\{\C,\D\}$ and $u(\D,\E)<u(\E,\E)$).  An agent therefore wishes to achieve $(\C,\C)$ with trustworthy cooperators, step down to $(\D,\D)$ against aggressive agents that refrain from $\E$ only when deterred by $\D$, and play $\E$ only when deterrence fails.
\end{itemize}

\paragraph{Program equilibrium and legible cooperation.}
Open-source game theory replaces bare action choices by decision programs that inspect one another's code before acting \cite{McAfee84,Howard88,Rubinstein98,Tennenholtz04}.  Fix a finite alphabet $\Sigma$ and a Turing-complete programming language over $\Sigma$.  For a stage game $G=(A,u)$, an \emph{agent} (or \emph{program strategy}) is a program $P$ with source string $\src{P}\in\Sigma^*$ that halts on every input $\sigma\in\Sigma^*$ and returns an action $P(\sigma)\in A$.

\begin{definition}[Open-source game and program equilibrium {\cite{Tennenholtz04}}]\label{def:osgame}
Given a stage game $G=(A,u)$ and a class $\mathcal{P}$ of halting agents for $A$, the \emph{open-source game} (or \emph{program game}) $G^{\mathrm{prog}}$ has strategy set $\mathcal{P}$, \emph{outcome map}
\[
\Out(P,Q)\ :=\ \big(P(\src{Q}),\,Q(\src{P})\big)\in A\times A
\]
(row agent's action first, as in CDR's \texttt{outcome}), and player payoffs $U_1(P,Q):=u(P(\src{Q}),Q(\src{P}))$ and $U_2(P,Q):=u(Q(\src{P}),P(\src{Q}))$.  A \emph{program equilibrium} is a Nash equilibrium of $G^{\mathrm{prog}}$: a pair $(P^*,Q^*)\in\mathcal{P}^2$ such that $U_1(P^*,Q^*)\ge U_1(P,Q^*)$ and $U_2(P^*,Q^*)\ge U_2(P^*,Q)$ for all $P,Q\in\mathcal{P}$.
\end{definition}

Tennenholtz observed that $(\C,\C)$ becomes a program equilibrium of the Prisoner's Dilemma via syntactic self-comparison: the clique program $P_{\mathrm{eq}}(\sigma)$ that returns $\C$ iff $\sigma=\src{P_{\mathrm{eq}}}$ (obtained by quining) cooperates with itself and punishes any deviation with $\D$.  Such cooperation is \emph{syntactically fragile}: two extensionally equivalent implementations differing by a comment or variable renaming fail the string test and defect on each other.  Proof-based agents \cite{Barasz14,LaVictoire14,Critch19,CDR22} achieve \emph{extensional} cooperation by searching for formal proofs about $\Out(P,Q)$ instead of comparing strings.  In the Prisoner's Dilemma, an agent $P$ is \emph{unexploitable} if $\Out(P,Q)\ne(\C,\D)$ for every opponent $Q$, and \emph{G-fair} (short for ``G\"odelian-fair'', or rewarding \emph{legible cooperation} \cite[\S1]{Critch19}, \cite[OP2]{CDR22}) at a resource scale $k$ if it is unexploitable and cooperates with \emph{every} opponent $Q$ whose cooperation with $P$ is provable within budget $k$---in particular cooperating with $\CB$ as well as with itself and $\DUPOC_k$.  (By contrast, an unexploitable reciprocal agent such as \textsf{PrudentBot} \cite{Barasz14} that intentionally defects against $\CB$ is \emph{not} G-fair.)

\paragraph{Costly verification and evolutionary dynamics.}
Sections~\ref{sec:prelim}--\ref{sec:graded} determine $\Out(P,Q)$ for fixed agent programs; Section~\ref{sec:metagame} embeds these outcomes into two strategic settings.  First, following models of games with costly computation \cite{Fortnow09,HalpernPass15}, when two players hold fixed parametric verifier templates $(P_j,Q_k)$ and simultaneously choose budgets $(j,k)\in\N_{\ge k_0}^2$ under nondecreasing resource cost functions $c_1,c_2:\N_{\ge k_0}\to\mathbb{R}_{\ge 0}$, they play a strategic \emph{budget meta-game} with utilities $U_1(j,k)=u(\Out(P_j,Q_k))-c_1(j)$ and $U_2(j,k)=u'(\Out(P_j,Q_k))-c_2(k)$, where $u'(a_1,a_2):=u(a_2,a_1)$.  Second, on a finite pool of fixed agents $\mathcal{A}=\{P_1,\dots,P_m\}$ with pairwise row-payoff matrix $A_{ir}:=u(\Out(P_i,P_r))$, a population state lies in the simplex $\Delta(\mathcal{A}):=\{x\in\mathbb{R}_{\ge 0}^{\mathcal{A}}:\sum_{i=1}^m x_i=1\}$, whose open interior is $\Delta^{\circ}(\mathcal{A}):=\{x\in\Delta(\mathcal{A}):x_i>0\ \text{for all }i\}$.  Under continuous-time \emph{replicator dynamics} \cite[Ch.~7]{HofbauerSigmund98}, population shares evolve according to
\[
\dot x_i\ =\ x_i\big((Ax)_i-x^{\top}Ax\big)\qquad(i\in\mathcal{A}),
\]
where $(Ax)_i=\sum_r A_{ir}x_r$ is agent $i$'s expected payoff against the population and $x^{\top}Ax=\sum_i x_i(Ax)_i$ is the population average.  Both $\Delta(\mathcal{A})$ and $\Delta^{\circ}(\mathcal{A})$ are forward invariant.  Strategy $i$ \emph{weakly dominates} strategy $r$ on $\mathcal{A}$ if $A_{is}\ge A_{rs}$ for all $s\in\mathcal{A}$ with strict inequality for at least one $s$ (so $(Ax)_i>(Ax)_r$ throughout $\Delta^{\circ}(\mathcal{A})$); a rest point $x^*\in\Delta(\mathcal{A})$ is \emph{uninvadable} in $\mathcal{A}$ if no strategy earns strictly above the population mean against it, $(Ax^*)_s\le(x^*)^{\top}Ax^*$ for all $s\in\mathcal{A}$.

\subsection{Formal arithmetic, bounded provability, and self-reference}\label{sec:proofsystem}

\paragraph{Proofs, coding, and bounded provability.}
Throughout, $\Sy$ is a fixed formal proof system for a first-order theory in the language of arithmetic, written over the finite alphabet $\Sigma$.  A \emph{proof} $\pi\in\Sigma^*$ is a string, and $|\pi|$ denotes its length in characters.  Logarithms are to base~$2$.  Identifying $\Sigma^*$ with $\N$ via a standard polynomial-time bijection (such as $b$-adic representation for $b=|\Sigma|$), the character length $|\sigma|$ of a string and the bit-length of its numerical code agree up to the constant factor $\log|\Sigma|$.  Each $n\in\N$ is represented inside $\Sy$ by its canonical binary (or dyadic) numeral $\bar n$, of character length $\Theta(\log(n+2))$, and each formula $\varphi$ has its G\"odel quotation $\corner{\varphi}$ \cite{Godel31,HajekPudlak93}.  We write $\Prf_{\Sy}(\pi,\varphi)$ for the polynomial-time decidable (in particular, primitive recursive) relation ``$\pi$ is a valid $\Sy$-proof of the sentence $\varphi$'', and set
\[
\Bx{k}\varphi\ :\equiv\ \exists\pi\,\big(|\pi|\le k\ \wedge\ \Prf_{\Sy}(\pi,\corner{\varphi})\big),\qquad
\Len_{\Sy}(\varphi)\ :=\ \min\{|\pi|:\Prf_{\Sy}(\pi,\corner{\varphi})\}\in\N\cup\{\infty\},
\]
so that $\Bx{k}\varphi$ holds in the standard model $\N$ iff $\Len_{\Sy}(\varphi)\le k$.  When $\varphi[\bar x]$ contains free variables $\bar x=(x_1,\dots,x_r)$, the notation $\Bx{k}\varphi[\bar x]$ stands for $\exists\pi\,\big(|\pi|\le k\wedge\Prf_{\Sy}(\pi,\mathrm{sub}(\corner{\varphi},\bar x_1,\dots,\bar x_r))\big)$, where $\mathrm{sub}$ is the formalized substitution term replacing the free variables inside $\corner{\varphi}$ by the canonical numerals for $x_1,\dots,x_r$ (Feferman's dot convention).  The \emph{finitistic consistency statement} at length $n\in\N$ is $\Con_{\Sy}(n):\equiv\neg\Bx{n}\bot$.  Unbounded provability is $\Box\varphi:\equiv\exists\pi\,\Prf_{\Sy}(\pi,\corner{\varphi})$, and full consistency is $\Con(\Sy):\equiv\neg\Box\bot$.

\paragraph{The arithmetical hierarchy, $\Delta_0$-completeness, and fragments of arithmetic.}
Recall that a formula of arithmetic is \emph{bounded} (or $\Delta_0$) if every quantifier in it is bounded by a term ($\forall y\le t$ or $\exists y\le t$), is $\Sigma_1$ if it has the form $\exists y\,\psi$ with $\psi\in\Delta_0$, and is $\Pi_1$ if it has the form $\forall y\,\psi$ with $\psi\in\Delta_0$ \cite[Ch.~I]{HajekPudlak93}.  Because proof checking is polynomial-time in the string length, $\Prf_{\Sy}(\pi,\varphi)$ is naturally represented by a bounded formula once basic string operations are available.  The unbounded and bounded modalities therefore sit at different levels of the arithmetical hierarchy:
\begin{itemize}
\item Unbounded provability $\Box\varphi$ is $\Sigma_1$, and full consistency $\Con(\Sy)=\neg\Box\bot$ is $\Pi_1$.
\item Bounded provability $\Bx{k}\varphi$ and finitistic consistency $\Con_{\Sy}(n)=\neg\Bx{n}\bot$ are \emph{bounded} ($\Delta_0$) formulas in any theory with exponentiation (such as $\PA$), since a string $\pi$ of length $\le n$ has numerical code bounded by $|\Sigma|^{n+1}=2^{O(n)}$.
\end{itemize}
Peano Arithmetic $\PA$ enjoys \emph{$\Delta_0$-completeness} and \emph{$\Sigma_1$-completeness}: every true closed $\Delta_0$ or $\Sigma_1$ sentence is provable in $\PA$, and every false closed $\Delta_0$ sentence is refutable in $\PA$.  Two consequences drive our arguments.  First, if $\Sy\supseteq\PA$ is merely \emph{consistent} (even without assuming soundness), any closed $\Delta_0$ sentence provable in $\Sy$ must be true in $\N$, as $\PA$ would otherwise prove its negation; Theorem~\ref{thm:barrier} relies on this to avoid any soundness assumption.  Second, unlike $\Con(\Sy)$---which no consistent $\Sy\supseteq\PA$ can prove---every finitistic consistency sentence $\Con_{\Sy}(n)$ ($n\in\N$) is a true $\Delta_0$ sentence and hence \emph{is} a theorem of $\Sy$; the nontrivial question is how $\Len_{\Sy}(\Con_{\Sy}(n))$ grows with $n$.

Several weaker fragments of arithmetic appear in the proof-complexity literature cited below: Robinson's finitely axiomatized, induction-free base arithmetic $\mathsf{Q}$; the fragment $I\Delta_0+\mathrm{exp}$, which restricts induction to $\Delta_0$ formulas and adds the axiom $\forall x\,\exists y\,(y=2^x)$; Buss's bounded arithmetic $S^1_2$ \cite{Buss86}, which replaces $2^x$ by polynomial bit-length growth $x\#y=2^{|x|\cdot|y|}$ and restricts induction to polynomial-time ($\Sigma^b_1$, i.e.\ $\mathsf{NP}$-type) predicates on bit-lengths; and \emph{sequential} theories \cite[Ch.~III]{HajekPudlak93}, meaning theories that directly encode finite sequences of arbitrary domain objects (such as $\mathsf{ZF}$, or $\PA$ with G\"odel's $\beta$-function).

\paragraph{G\"odelian self-reference.}
Both L\"ob's theorem and Friedman's finitistic consistency lower bounds construct sentences that refer to their own bounded provability across a numerical parameter.

\begin{lemma}[Parametric diagonal lemma {\cite{Godel31}}, {\cite[Ch.~III]{HajekPudlak93}}, {\cite[Prop.~1]{Critch19}}]\label{lem:diag}
Let $\Sy$ extend $\mathsf{Q}$ (in particular, $\Sy\supseteq\PA$).  For every formula $\Psi(\bar x,y)$ with free variables $\bar x=(x_1,\dots,x_r)$ and $y$, there is a formula $\theta[\bar x]$ of length $|\Psi|+O(1)$ such that
\[
\Sy\vdash\forall\bar x\,\Big(\theta[\bar x]\ \leftrightarrow\ \Psi\big(\bar x,\corner{\theta[\bar x]}\big)\Big),
\]
where $\corner{\theta[\bar x]}$ inside $\Psi$ denotes the numeral-substitution term $\mathrm{sub}(\corner{\theta},\bar x_1,\dots,\bar x_r)$.
\end{lemma}

When $\bar x$ is empty, Lemma~\ref{lem:diag} is the classical Carnap--G\"odel diagonal lemma $\Sy\vdash\theta\leftrightarrow\Psi(\corner{\theta})$; with a single parameter $x$, taking $\Psi(x,y)=\neg\exists\pi\,(|\pi|\le x\wedge\Prf_{\Sy}(\pi,y))$ yields a formula $\theta[x]$ asserting ``I have no $\Sy$-proof of length $\le x$'' uniformly in $x$ (Theorem~\ref{thm:lowerbound}).

\paragraph{Standing assumptions on $\Sy$.}
We adopt the assumptions of \cite[Appendix~B]{CDR22} and \cite[\S\S2,5]{Critch19}, made explicit, and add one standard property.

\begin{assumption}\label{ass:S}
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{S1} $\Sy$ extends Peano Arithmetic $\PA$, and $\Sy$ is \emph{sound}: every theorem of $\Sy$ is true in $\N$.
\item\label{S2} The numeral for $n\in\N$ has length $O(\log(n+2))$.
\item\label{S3} $\Sy$ permits the introduction and expansion of abbreviations inside proofs.
\item\label{S4} (\emph{Linear proof expansion, internally.}) There is a rational constant $e^*\ge 1$ such that for every formula $\varphi[\bar x]$ there is $c_\varphi$ with
\[
\Sy\vdash\forall m\,\forall \bar x\,\Big(\Bx{m}\varphi[\bar x]\ \to\ \Bx{\lceil e^*m+c_\varphi\log(m+\Sigma\bar x+2)\rceil}\,\Bx{m}\varphi[\bar x]\Big),
\]
where $\Sigma\bar x$ is the sum of the parameters.
In words: from a proof $\pi$ of a sentence one can write, with at most $e^*|\pi|$ characters plus a logarithmic overhead, a proof that $\pi$ is a proof, and $\Sy$ knows this.  By \ref{S1} the same holds in $\N$.
\item\label{S5} (\emph{Verifiability of the search procedure.}) The programs of Sections~\ref{sec:agents} and~\ref{sec:graded} are built from a fixed program \texttt{proof\_search}$(k,\sigma,h)$ that returns \texttt{True} iff some string of length $\le k$ is an $\Sy$-proof of the sentence $h^{\sigma}$ obtained from the hypothesis string $h$ by interpreting the token \texttt{opp} as the program with source $\sigma$.  $\Sy$ proves this specification, $\Sy\vdash\forall k\,\forall\sigma\,\forall h\ \big(\texttt{proof\_search}(k,\sigma,h)=\texttt{True}\leftrightarrow\Bx{k}h^{\sigma}\big)$, and $\Sy$ proves that each agent program halts and returns a unique action in $\{\C,\D\}$ (or $\{\C,\D,\E\}$ in Section~\ref{sec:cde}).
\item\label{S6} (\emph{Exhaustive verification.})  There is a constant $c_0$ such that for every $k\in\N$ and every sentence $\psi$, if $\psi$ has no proof of length $\le k$, then $\Len_{\Sy}(\neg\Bx{k}\psi)\le 2^{c_0k}(k+|\psi|+2)^{c_0}$.
\end{enumerate}
\end{assumption}

Assumptions \ref{S1}--\ref{S5} are CDR's.  \ref{S5} is implicit in every theorem of \cite{CDR22}: it is what allows the agents' behaviour to be translated into statements about bounded provability.  \ref{S4} is CDR's Appendix~B(d), stated in the internal, two-parameter form in which Critch uses it (``bounded inner necessitation'', \cite[Property~4]{Critch19}; compare the small reflection principle of \cite{VerbruggeVisser94}).  Critch allows a general increasing expansion function $\mathcal{E}$ in place of $m\mapsto e^*m$, and writes that $\mathcal{E}\in O(m)$ ``seems reasonable to expect'' for proof systems designed for easy checking \cite[\S5]{Critch19}.  Whether a concrete Hilbert-style calculus for $\PA$ has a linear expansion function, with a bound that $\Sy$ itself proves, is open \cite{MAISA1}.  We therefore indicate in remarks what changes under a general expansion function.  The modal table, the results on \DIMCID, the standoff trichotomy and the barrier of Theorem~\ref{thm:barrier} survive polynomial expansion; the linear lower bound of Theorem~\ref{thm:lowerbound} and the constant-factor thresholds of Theorem~\ref{thm:poor} do not.  \ref{S3} affects only constants and plays no role below.  \ref{S6} expresses that a true statement ``$\psi$ has no short proof'' can be verified by brute force: the proof enumerates the fewer than $|\Sigma|^{k+1}$ strings of length at most $k$ and refutes $\Prf_{\Sy}(\pi,\corner\psi)$ for each, using the polynomial numerability of polynomial-time relations \cite[Thm.~3.2 and Prop.~6.1]{Pudlak86}.  \ref{S6} is used only in Theorem~\ref{thm:rich}.

We also use, as $\PA$ provides, that $\Sy$ proves the following elementary syntactic facts as universally quantified statements over proofs, lengths and numerical parameters.  Each overhead is logarithmic in the parameters involved, except in the last fact, where it is polylogarithmic.
\begin{itemize}
\item Concatenating a proof of $A$ with a proof of $A\to B$ and applying modus ponens yields a proof of $B$, with the evident length bound \cite[Property~1]{Critch19}.
\item Instantiating at a numeral $\bar k$ a universal statement with a proof of length $N$ yields a proof of length at most $2N+O(\log(k+2))$ \cite[Property~2]{Critch19}.
\item Appending an ex falso step to a proof of $\bot$ yields a proof of any given sentence $\psi$ with additive overhead $|\psi|+O(1)$.
\item $\Con_{\Sy}(n)\to\Con_{\Sy}(n')$ for $n'\le n$, and $\Bx{m}\varphi\to\Bx{m'}\varphi$ for $m\le m'$.
\item (\emph{Polynomial $\Sigma_1$-completeness.})  For every predicate $P(\bar x)$ decidable in time polynomial in the input bit-length $O(\log(\Sigma\bar x+2))$, given by its natural formula, there is $c_P$ with $\Sy\vdash\forall\bar x\,\big(P(\bar x)\to\Bx{\lceil\log(\Sigma\bar x+2)\rceil^{c_P}}P(\bar x)\big)$.  This is formalized polynomial numerability, proved by Pudl\'ak in $I\Delta_0+\mathrm{exp}$ \cite[Thm.~3.5]{Pudlak86}.
\end{itemize}

\paragraph{Convention on constants.}
We distinguish two overhead scales depending only on $\Sy$ and on the finitely many fixed program templates of Sections~\ref{sec:agents} and~\ref{sec:graded}.  For budgets $j,k\in\N$, we fix constants $c_1,C_1,c\ge 2$ and set
\[
\ell_0=\ell_0(j,k):=c_1\lceil\log(j+k+2)\rceil,\qquad
\ell=\ell(j,k):=C_1\lceil\log(j+k+2)\rceil^{c},\qquad
\ell(k):=\ell(k,k).
\]
Every sentence built from our fixed templates and the binary numerals for $j,k$, as well as every direct instance of a fixed uniform $\Sy$-theorem at those numerals, has length at most $\ell_0$.  Evaluating a closed arithmetic term built from such numerals---needed, for instance, to match $\Con_{\Sy}(j-\ell)$ obtained by instantiation with the consistency statement for the canonical numeral of $j-\ell$---has polylogarithmic proof cost by polynomial $\Sigma_1$-completeness.  We fix $(c_1,C_1,c)$ once and for all so that $\ell(j,k)\ge 8\ell_0(j,k)$ for all $j,k\in\N$ and each of the finitely many term-evaluation, ex-falso, and \ref{S4}-overhead steps below costs at most $\ell$.  Where a bound accumulates several such overheads we write $2\ell$, $4\ell$, $5\ell$, and so on, explicitly.

\subsection{Formal verifier agents}\label{sec:agents}

In the two-action open-source game of Definition~\ref{def:osgame} ($A=\{\C,\D\}$), CDR introduce two unconditional agents, $\CB$ (always $\C$) and $\DB$ (always $\D$), and four parametric families of bounded verifier agents.  For a budget $k\in\N$:
\begin{align*}
\CUPOD_k(\sigma) &= \D \ \text{ iff }\ \texttt{proof\_search}\big(k,\sigma,\ \corner{\texttt{opp}(\src{\CUPOD_k})=\D}\big),\\
\DUPOC_k(\sigma) &= \C \ \text{ iff }\ \texttt{proof\_search}\big(k,\sigma,\ \corner{\texttt{opp}(\src{\DUPOC_k})=\C}\big),\\
\CIMCIC_k(\sigma) &= \C \ \text{ iff }\ \texttt{proof\_search}\big(k,\sigma,\ \corner{\CIMCIC_k(\sigma)=\C\to\texttt{opp}(\src{\CIMCIC_k})=\C}\big),\\
\DIMCID_k(\sigma) &= \D \ \text{ iff }\ \texttt{proof\_search}\big(k,\sigma,\ \corner{\DIMCID_k(\sigma)=\C\to\texttt{opp}(\src{\DIMCID_k})=\D}\big),
\end{align*}
with the other action returned otherwise.  The names abbreviate ``Cooperate Unless Proof Of Defection'', ``Defect Unless Proof Of Cooperation'', ``Cooperate If My Cooperation Implies Cooperation'' and ``Defect If My Cooperation Implies Defection''.  $\DUPOC_k$ is the bounded \textsf{FairBot} of \cite{Barasz14,Critch19}.  We call \CUPOD{} the \emph{trusting} agent and \DUPOC{} and \CIMCIC{} \emph{suspicious}; an agent's \emph{default} action is the one it takes when its search fails ($\C$ for \CUPOD{} and \DIMCID, $\D$ for \DUPOC{} and \CIMCIC).  We allow the two players different budgets and write, e.g., $\Out(\DUPOC_j,\CUPOD_k)$.  In each of CDR's open problems we keep CDR's order of the players: OP3 asks for $\Out(\DUPOC,\CUPOD)$ and OP5 for $\Out(\CUPOD,\CIMCIC)$.

For two agents $P,Q$ we use the \emph{outcome sentences} $\corner{P(\src Q)=\C}$ etc.\ freely as sentences of $\Sy$; by \ref{S5} they are decided by $\Sy$ once the programs halt, and their truth values in $\N$ are the actual actions.  By \ref{S5} the defining equivalences are provable uniformly, for instance
\begin{equation}\label{eq:def-equiv}
\Sy\vdash\forall k\,\forall\sigma\ \Big(\DUPOC_k(\sigma)=\C\ \leftrightarrow\ \Bx{k}\corner{\sigma(\src{\DUPOC_k})=\C}\Big),
\end{equation}
and similarly for the other families (as well as for the multi-search \textsf{PrudentBot} $\PB_{k,j}$ and three-action agents $\EUPOD_k,\CDE_{k_1,k_2}$ defined in Section~\ref{sec:graded}).  Each instance at numerals $j,k$ and at a source $\sigma$ of one of our templates has sentence length and $\Sy$-proof length at most $\ell_0(j,k)$.

We recall the basic soundness guarantee of CDR, together with the self-referential reversal that motivates their open problems.

\begin{proposition}[{\cite[Props.~3.1, 3.2, 5.1]{CDR22}}]\label{prop:unexploit}
For all $k$ and all opponents $Q$: $\CUPOD_k$ never exploits, $\Out(\CUPOD_k,Q)\ne(\D,\C)$; and $\DUPOC_k$ and $\CIMCIC_k$ are never exploited, $\Out(\DUPOC_k,Q)\ne(\C,\D)$ and $\Out(\CIMCIC_k,Q)\ne(\C,\D)$.
\end{proposition}
\begin{proof}
If $\CUPOD_k$ returns $\D$ it has found a proof that $Q$ defects, which is true by \ref{S1}; the other two are the same.
\end{proof}

When two conditional verifiers meet, passing each agent's source code as input to the other creates mutual self-reference: $\DUPOC_k(\src{\DUPOC_k})$ searches for a proof of $\corner{\DUPOC_k(\src{\DUPOC_k})=\C}$, which is equivalent by \eqref{eq:def-equiv} to searching for a proof that that very proof search succeeds.  A naive intuition---termed the \emph{no-proof conjecture} by CDR \cite[\S3.2]{CDR22}---holds that because neither search has an external base case, no proof can exist and both agents must fall back to their defaults, predicting $(\D,\D)$ for $\DUPOC_k$ and $(\C,\C)$ for $\CUPOD_k$.  In fact, for all sufficiently large $k$, L\"obian self-reference reverses both predictions: $\Out(\DUPOC_k,\DUPOC_k)=(\C,\C)$ and $\Out(\CUPOD_k,\CUPOD_k)=(\D,\D)$ \cite[Thms.~3.4, 3.7]{CDR22}.

\subsection{Classical L\"ob's theorem and the parametric bounded L\"obian theorem}\label{sec:pblt}

In unbounded arithmetic ($\Sy\supseteq\PA$), the provability predicate $\Box$ satisfies the three \emph{Hilbert--Bernays--L\"ob derivability conditions} \cite{Boolos93,HajekPudlak93} for all sentences $\varphi,\psi$:
\[
\textup{(D1)}\ \Sy\vdash\varphi\ \Rightarrow\ \Sy\vdash\Box\varphi,\qquad
\textup{(D2)}\ \Sy\vdash\Box(\varphi\to\psi)\to(\Box\varphi\to\Box\psi),\qquad
\textup{(D3)}\ \Sy\vdash\Box\varphi\to\Box\Box\varphi,
\]
where (D3) is formalized $\Sigma_1$-completeness applied to the $\Sigma_1$ sentence $\Box\varphi$.  Applying Lemma~\ref{lem:diag} to $\neg\Box y$ and to $\Box y\to\varphi$ yields \emph{G\"odel's second incompleteness theorem} ($\Sy\nvdash\Con(\Sy)$ if $\Sy$ is consistent, and formally $\Sy\vdash\Box\Con(\Sy)\to\Box\bot$) and \emph{L\"ob's theorem} \cite{Lob55}: if $\Sy\vdash\Box\varphi\to\varphi$, then $\Sy\vdash\varphi$ (formally, $\Sy\vdash\Box(\Box\varphi\to\varphi)\to\Box\varphi$).

When $\Box$ is replaced by bounded provability $\Bx{k}$ at a \emph{fixed} budget $k\in\N$, all three conditions incur quantitative overhead: (D1) holds only when $k\ge\Len_{\Sy}(\varphi)$; (D2) adds proof lengths ($\Bx{k_1}(\varphi\to\psi)\wedge\Bx{k_2}\varphi\to\Bx{k_1+k_2+O(1)}\psi$); and (D3) expands lengths according to \ref{S4} ($m\mapsto\lceil e^*m+O(\log m)\rceil$).  As a result, fixed-budget L\"ob's theorem is false: for every fixed $k\in\N$ of a consistent $\Sy\supseteq\PA$, $\Con_{\Sy}(k)\equiv(\Bx{k}\bot\to\bot)$ is provable in $\Sy$, yet $\Sy\nvdash\bot$.  What prevents $\Bx{k}\bot\to\bot$ from yielding $\bot$ is that $\Len_{\Sy}(\Con_{\Sy}(k))$ grows without bound in $k$ (Theorem~\ref{thm:lowerbound}), so $\Sy$ has no \emph{single} proof valid for all $k$.  Critch \cite{Critch19} showed that L\"ob's theorem re-emerges when the premise is proved \emph{uniformly} across the budget parameter $k$: a single universal proof has constant length $O(1)$, its instances at numerals $\bar k$ have length $O(\log k)$, and their \ref{S4}-certificates fit comfortably inside any budget $f(k)$ that provably outgrows every constant multiple of $\log k$.

Formally, a \emph{budget} is a function $f:\N\to\N$ given by an explicit arithmetical term, or more generally by a formula that $\Sy$ proves total and single-valued.  We call a budget \emph{internally logarithm-dominating} if for every standard $b$ there is $K_b$ with
\[
\Sy\vdash\forall k>K_b\ \ b\lceil\log(k+2)\rceil\le f(k).
\]
All budgets in this paper are explicit terms such as $k$, $\lfloor k/2\rfloor$, and $\lceil\log(k+2)\rceil^2$, and $\PA$ proves the required inequalities for them.

\begin{theorem}[PBLT; Critch {\cite[Thm.~4.2]{Critch19}}, in the repaired form of {\cite{MAISP2}}]\label{thm:pblt}
Let $\Sy$ extend $\PA$ and satisfy \ref{S2}--\ref{S4} (soundness \ref{S1} is not assumed).  Let $p[k]$ be a formula of $\Sy$ with a single free variable $k$, and let $f$ be an internally logarithm-dominating budget.  If for some $k_1$
\[
\Sy\vdash\forall k>k_1\ \big(\Bx{f(k)}p[k]\to p[k]\big),
\]
then there is $k_2$ with $\Sy\vdash\forall k>k_2\ p[k]$.
\end{theorem}

\begin{remark}\label{rem:pblt}
Critch's hypothesis is external: $f\succ\mathcal{E}\,O(\lg k)$, where $f\prec g$ means that $g$ eventually exceeds every constant multiple of $f$ \cite[\S2.5]{Critch19}.  CDR's Notation~3.5 paraphrases it as $f(k)>c\lg k$ for \emph{some} $c>0$, which is weaker still.  An external growth condition does not suffice \cite{MAISP2}.  Take a fast-growing $F$ and let $f(k):=F(k)$ if $\neg\Bx{F(k)}\bot$, and $f(k):=0$ otherwise.  Then $f=F$ on every standard input, since $\Sy$ is consistent, yet $\Sy$ proves $\forall k\,(\Bx{f(k)}\bot\to\bot)$ by cases, and the conclusion of the theorem fails for $p[k]=\bot$.  Critch's proof enlarges proof budgets using inequalities between budgets, and these must be theorems of $\Sy$, not merely true.  The repaired theorem \cite[Simplified PBL repair]{MAISP2} asks for exactly that: for every standard $b$, $\Sy$ proves $\mathcal{E}(2\lambda(k))+b\lambda(k)\le f(k)$ on a tail, where $\lambda(k)$ is the length of the numeral for $k$ plus one.  Under the linear expansion of \ref{S4} this is our condition of internal logarithm-domination.  Levine reports that Critch has corrected the hypothesis accordingly \cite{Levine26}.  CDR's theorems apply PBLT with the budget $f(k)=k$, which is internally logarithm-dominating, and are unaffected.  Our applications use $f(k)=\lfloor k/2\rfloor$, $\lfloor k_1(k)/3\rfloor$, and $\lceil\log(k+2)\rceil^2$, and, under polynomial expansion of degree $d$, $\lceil\log(k+2)\rceil^{d+1}$ (Remark~\ref{rem:barrier}).  All of them satisfy the repaired hypothesis, and the derivation is purely syntactic over $\PA+$~\ref{S2}--\ref{S4}.
\end{remark}

\subsection{Provability logic and modal agents}\label{sec:modalprelim}

\paragraph{Syntax and Kripke semantics of $\GL$.}
The provability logic $\GL$ (G\"odel--L\"ob) is the normal propositional modal logic built from propositional variables, $\top,\bot$, Boolean connectives, and the unary modality $\Box$ (with $\Dia\gamma:\equiv\neg\Box\neg\gamma$), axiomatized over classical propositional tautologies by distribution $\Box(p\to q)\to(\Box p\to\Box q)$ and L\"ob's axiom $\Box(\Box p\to p)\to\Box p$, and closed under modus ponens and necessitation ($\gamma\vdash\Box\gamma$) \cite{Boolos93,Smorynski85}.  Transitivity $\Box p\to\Box\Box p$ is a theorem of $\GL$, and $\GL$ is closed under \emph{L\"ob's rule}: if $\GL\vdash\Box\gamma\to\gamma$ then $\GL\vdash\gamma$.  The \emph{modal depth} of a formula counts the maximum nesting of $\Box$ operators, and a formula is \emph{letterless} if it contains no propositional variables.

Semantically, a Kripke frame $(W,\succ)$ for $\GL$ is a set of worlds $W$ equipped with a transitive and converse well-founded (for finite $W$, simply finite, transitive, and irreflexive) accessibility relation $\succ$.  Under a valuation of variables on $W$, $\Box\gamma$ holds at $w\in W$ iff $\gamma$ holds at every accessible world $v\prec w$, and $\Dia\gamma$ holds at $w$ iff $\gamma$ holds at some $v\prec w$.  Crucially, at any dead-end world $w$ with no accessible worlds $v\prec w$ (a world of \emph{height}~$0$), every boxed formula $\Box\gamma$---including $\Box\bot$---holds \emph{vacuously}, while every diamond formula $\Dia\gamma$ is false.  More generally, in a finite transitive irreflexive frame, the \emph{height} $h(w)$ of $w$ is the length $r$ of the longest chain $w=w_r\succ w_{r-1}\succ\cdots\succ w_0$, and $\Box^n\bot$ holds at $w$ iff $h(w)<n$.  $\GL$ is sound and complete with respect to finite transitive irreflexive frames \cite[Ch.~5]{Boolos93}.

\begin{theorem}[Solovay {\cite{Solovay76}}; normal form {\cite[Ch.~7]{Boolos93}}]\label{thm:solovay}
Let $\Sy$ satisfy \ref{S1}.  For a letterless sentence $\gamma$, write $\gamma^{\Sy}$ for its arithmetical reading with $\Box$ as $\Sy$-provability.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\GL\vdash\gamma$ iff $\Sy\vdash\gamma^{\Sy}$.
\item $\gamma$ is $\GL$-equivalent to a Boolean combination of the sentences $\Box^n\bot$, $n\ge 0$.
\item $\gamma^{\Sy}$ is true in $\N$ iff $\gamma$ is true under the valuation making every $\Box^n\bot$ false.
\end{enumerate}
\end{theorem}

\begin{theorem}[Fixed points; de Jongh, Sambin {\cite{Sambin76}}, see {\cite[Ch.~8]{Boolos93}}, {\cite[Ch.~4]{Smorynski85}}]\label{thm:fixedpoint}
Let $\varphi(p,\vec q)$ be modalized in $p$ (every occurrence of $p$ lies within the scope of a $\Box$).  There is a formula $\psi(\vec q)$ not containing $p$ with $\GL\vdash\psi\leftrightarrow\varphi(\psi,\vec q)$, and it is unique up to $\GL$-equivalence: $\GL\vdash\Box(p\leftrightarrow\varphi(p))\wedge\Box(p'\leftrightarrow\varphi(p'))\to(p\leftrightarrow p')$.
\end{theorem}

\begin{definition}[Modal agents {\cite{Barasz14}}]\label{def:modal}
A \emph{modal rule} is a $\GL$-formula $\varphi(a,b)$ in the variables $a$ (``I cooperate'') and $b$ (``my opponent cooperates with me'') that is modalized in both $a$ and $b$.  The \emph{match} of rules $\varphi,\psi$ is the pair of letterless sentences $(\alpha,\beta)$ with
\[
\GL\vdash\alpha\leftrightarrow\varphi(\alpha,\beta),\qquad \GL\vdash\beta\leftrightarrow\psi(\beta,\alpha).
\]
Its \emph{modal outcome} is the pair of truth values of $\alpha^{\Sy},\beta^{\Sy}$ in $\N$, written with $\C$ for true and $\D$ for false.  An action $\alpha$ is \emph{provable} if $\GL\vdash\alpha$ or $\GL\vdash\neg\alpha$, and \emph{$\Con$-type} otherwise.
\end{definition}

Existence and uniqueness of the match follow from Theorem~\ref{thm:fixedpoint}.  First solve $\beta\leftrightarrow\psi(\beta,\alpha)$ for $\beta$ with $\alpha$ as a parameter, obtaining $\beta=\theta(\alpha)$, which is again modalized in $\alpha$ because $\psi$ is modalized in its second argument; then solve $\alpha\leftrightarrow\varphi(\alpha,\theta(\alpha))$.  (For an $r$-action stage game, a modal agent is specified analogously by $r-1$ mutually exclusive modalized indicator formulas, with the $r$-th action taken when all $r-1$ are false; see Section~\ref{sec:cde} for $A=\{\C,\D,\E\}$.)  The six two-action agents of Section~\ref{sec:agents} have the modal rules
\begin{gather*}
\CB:\ \top,\qquad \DB:\ \bot,\qquad \CUPOD:\ \Dia b,\qquad \DUPOC:\ \Box b,\\
\CIMCIC:\ \Box(a\to b),\qquad \DIMCID:\ \neg\Box(a\to\neg b),
\end{gather*}
obtained by replacing bounded search with unbounded provability; the modal model is CDR's ``infinitely resourced'' idealization \cite[\S6.2]{CDR22}.  For $\Sy=\PA$ the match is realized by actual sentences via Lemma~\ref{lem:diag}, and Theorems~\ref{thm:solovay}--\ref{thm:fixedpoint} show the realization is unique up to $\PA$-equivalence; we shall only need the modal side.

The match can be computed mechanically on a single linear frame.

\begin{lemma}[Frame evaluation]\label{lem:frame}
Let $(\omega,\succ)$ be the frame with worlds $m\in\N$ and $m\succ n$ iff $n<m$, so that $\Box\gamma$ holds at $m$ iff $\gamma$ holds at every $n<m$.  Given a match $(\alpha,\beta)$ of rules $\varphi,\psi$, define truth values $(a_m,b_m)$ by recursion on $m$: $a_m$ is the value of $\varphi(a,b)$ at $m$ and $b_m$ that of $\psi(b,a)$, where boxed subformulas are evaluated at worlds $n<m$ using $(a_n,b_n)$.  Then $a_m$ is the truth value of $\alpha$ at $m$ and $b_m$ that of $\beta$.  Moreover, for a letterless $\gamma$: $\GL\vdash\gamma$ iff $\gamma$ holds at every $m$; $\gamma^{\Sy}$ is true in $\N$ iff $\gamma$ holds at all sufficiently large $m$ (specifically, at all $m\ge\mathrm{md}(\gamma)$ where $\mathrm{md}(\gamma)$ is the modal depth of $\gamma$); and $\Box^n\bot$ holds at $m$ iff $m<n$.
\end{lemma}
\begin{proof}
The recursion is well defined because $\varphi,\psi$ are modalized in $a,b$, so the value at $m$ depends only on values at worlds $<m$.  The letterless solutions $\alpha,\beta$ satisfy the same equations at every world (the equivalences are $\GL$-theorems, hence valid on the frame), so they agree with $(a_m,b_m)$ by induction on $m$.  Since $\GL$ is complete for finite transitive irreflexive frames and the truth of a letterless sentence at a world of such a frame depends only on the world's height (whose accessible worlds have exact heights $0,\dots,h-1$), evaluation on $(\omega,\succ)$---where world $m$ has height $m$---captures all finite frames simultaneously.  The remaining claims follow from Theorem~\ref{thm:solovay}(b),(c) and the evaluation of $\Box^n\bot$, noting that $\Box^n\bot$ is false for every $n\le\mathrm{md}(\gamma)$ once $m\ge\mathrm{md}(\gamma)$.
\end{proof}

Lemma~\ref{lem:frame} is the evaluation behind the ``modal combat'' implementation accompanying \cite{Barasz14}, the Haskell program \texttt{klao/provability} cited in CDR's Open Problem~8.  Appendix~\ref{app:code} gives a self-contained implementation used to check Tables~\ref{tab:outcomes} and~\ref{tab:normalforms} as well as the multi-search modal evaluations of Section~\ref{sec:graded}.  Two $\GL$-facts will be used repeatedly:
\begin{equation}\label{eq:glfacts}
\GL\vdash\Box\bot\to\Box\gamma\ \ \text{for every }\gamma,\qquad\qquad \GL\vdash\Box\neg\Box\bot\leftrightarrow\Box\bot .
\end{equation}
The second is the formalized second incompleteness theorem: the left-to-right direction is the $\GL$-theorem $\Box\Dia\top\to\Box\bot$, and the converse is an instance of the first.  We write $\Dia\top$ for $\neg\Box\bot$ throughout.

\begin{example}[Three warm-up evaluations on $(\omega,\succ)$]\label{ex:omega}
Tracing $(a_m,b_m)$ for $m=0,1,\dots$ illustrates how vacuity at world~$0$ separates provable outcomes from $\Con$-type standoffs:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\DUPOC$ vs.\ $\DUPOC$ ($a\leftrightarrow\Box b,\ b\leftrightarrow\Box a$): at $m=0$ there are no $n<0$, so $(a_0,b_0)=(\top,\top)$ vacuously; inductively $(a_m,b_m)=(\top,\top)$ for every $m\in\N$, giving $(\alpha,\beta)\equiv(\top,\top)$ and provable $(\C,\C)$.
\item $\CUPOD$ vs.\ $\CUPOD$ ($a\leftrightarrow\Dia b,\ b\leftrightarrow\Dia a$): at $m=0$, $(a_0,b_0)=(\bot,\bot)$ since no witness $n<0$ exists; inductively $(a_m,b_m)=(\bot,\bot)$ for every $m\in\N$, giving $(\alpha,\beta)\equiv(\bot,\bot)$ and provable $(\D,\D)$.
\item $\DUPOC$ vs.\ $\CUPOD$ ($a\leftrightarrow\Box b,\ b\leftrightarrow\Dia a$): at $m=0$, $(a_0,b_0)=(\top,\bot)$.  At $m=1$, $a_1=b_0=\bot$ while $b_1=a_0=\top$.  At every $m\ge 1$, $\forall n<m\,b_n$ fails at $n=0$ while $\exists n<m\,a_n$ succeeds at $n=0$, so $(a_m,b_m)=(\bot,\top)$ for all $m\ge 1$.  Hence $(\alpha,\beta)\equiv(\Box\bot,\Dia\top)$: the outcome in $\N$ is $(\D,\C)$, and neither action is provable in $\Sy$.
\end{enumerate}
\end{example}

\subsection{Finitistic consistency and compression constants}\label{sec:fincon}

The statement $\Con_{\Sy}(n)=\neg\Bx{n}\bot$ is a true bounded ($\Delta_0$) sentence of length $O(\log(n+2))$.  Its quantifier ranges over strings of length $\le n$, that is, over numbers below $2^{O(n)}$, and being true and bounded it is provable in $\Sy$.  The question, raised by Friedman \cite{Friedman79} following Parikh's study of bounded provability \cite{Parikh71}, is how short its proofs are.  The known answers are as follows; here the length of a proof is the length of the string encoding it, formulas included, and numerals are binary, as in our \ref{S2}.

\begin{theorem}[Friedman, Pudl\'ak; {\cite[Thms.~3.1 and 5.5]{Pudlak86}}, {\cite{Pudlak87}}; as stated in {\cite[Thm.~3.1 and \S3.1]{Pudlak17}}]\label{thm:FP}
Let $T$ be a consistent theory whose set of axioms is decidable in polynomial time and which contains, or interprets, Buss's $S^1_2$ (for instance $T=\PA$), formalized in a Hilbert-style calculus with its natural arithmetization.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $\varepsilon>0$ such that $\Len_T(\Con_T(n))\ge n^{\varepsilon}$ for all sufficiently large $n$.
\item If $T$ is sequential and finitely axiomatized, or $T$ is $\PA$ or $\mathsf{ZF}$ with its usual schematic axiomatization, there is a polynomial $p$ with $\Len_T(\Con_T(n))\le p(n)$ for all $n$.
\item If the calculus is extended by Rosser's $C$-rule (from $\exists x\,\varphi(x)$ infer $\varphi(c)$ for a fresh constant $c$), then for $T$ sequential and finitely axiomatized, $\Len_T(\Con_T(n))=O(n)$, and the lower bound in \textup{(a)} improves to $\Omega(n/\log^2 n)$.
\end{enumerate}
\end{theorem}

Pudl\'ak's lower bound \cite[Thm.~3.1]{Pudlak86} needs only that $T$ contain Robinson's $\mathsf{Q}$ and satisfy finitistic derivability conditions, which are polynomial forms of bounded necessitation and of \ref{S4}.  A footnote there records that Friedman had proved a bound of the same form earlier.  Conceptually, the polynomial upper bound in~(b) circumvents Tarski's undefinability of global truth because any derivation of length $\le n$ contains only formulas of length and quantifier depth $\le n$: $T$ can define \emph{partial truth predicates} for bounded-complexity formulas and prove inductively along any derivation of length $\le n$ that every line is true and therefore not $\bot$, in size polynomial in $n$ when numerals are binary \cite[\S5]{Pudlak86}.  Part~(c) shows that the exponent of $\Len_T(\Con_T(n))$ is sensitive to proof-compression mechanisms in the calculus: in a pure Hilbert-style system, carrying partial truth predicates through induction steps forces repeated copying of subformulas, whereas a rule that names witnesses (Rosser's $C$-rule) or abbreviates repeated subformulas brings the bound from polynomial down to linear---analogous to the compression from Frege to Extended Frege systems in propositional proof complexity \cite{KrajicekPudlak89,Krajicek19}.  Buss \cite{Buss94,Buss95} shows a comparable sensitivity to the choice of length measure.  Our $\Sy$ extends $\PA$, so~(c) does not apply to it as stated, and $\Sy$ permits abbreviations \ref{S3}, a compression device of the same flavour as the $C$-rule.  We therefore do not rely on transferring any bound of Theorem~\ref{thm:FP} to $\Sy$, and work with two constants instead.

\begin{definition}[Compression constants]\label{def:kappa}
The \emph{consistency compression constant} of $\Sy$ is
\[
\kap:=\liminf_{n\to\infty}\frac{\Len_{\Sy}(\Con_{\Sy}(n))}{n}\in[0,\infty],
\]
and its \emph{formalized} counterpart is
\[
\kapf:=\inf\big\{\lambda\in\mathbb{Q}_{\ge 0}:\ \text{for some }n_0,\ \Sy\vdash\forall n>n_0\ \Bx{\lfloor\lambda n\rfloor}\Con_{\Sy}(n)\big\},
\]
with $\inf\emptyset=\infty$.  More generally, for a function $u$ we write $\FU(u)$ for the statement $\Sy\vdash\forall n>n_0\,\Bx{u(n)}\Con_{\Sy}(n)$ for some $n_0$.
\end{definition}

$\kap$ measures how short the shortest proofs of $\Con_{\Sy}(n)$ are, and $\kapf$ measures how short $\Sy$ can prove them to be, uniformly in $n$.  A formalized bound is true by \ref{S1}, so $\kap\le\kapf$.  One expects $\FU(u)$ with $u$ polynomial for the Hilbert-style formalization of $\PA$.  Pudl\'ak's construction behind Theorem~\ref{thm:FP}(b) is uniform in $n$, and he observes that its key step can be carried out in $I\Delta_0+\mathrm{exp}$ \cite[proof of Thm.~5.5]{Pudlak86}.  Turning this into a proof of $\FU(u)$, and handling the abbreviations of \ref{S3}, requires details we have not checked.  We therefore use $\FU$ only as an explicit hypothesis, in Theorems~\ref{thm:richpoly}, \ref{thm:pb-split}, \ref{thm:cde-graded}, and~\ref{thm:replicator}(b) and Corollary~\ref{cor:richbounds}.

The following lower bound is Friedman's diagonal argument \cite[\S3.1]{Pudlak17}, \cite[Thm.~3.1]{Pudlak86} in the form of Pudl\'ak's Lemma~2.1 of \cite{Pudlak87}.  That lemma shows that a formalized inner necessitation with cost $g$ yields $\Len_T(\Con_T(n))=\Omega(g^{-1}(n))$.  For the linear cost of \ref{S4} it gives a linear bound; we include the short proof because the constant $1+e^*$ matters below.

\begin{theorem}[Lower bound]\label{thm:lowerbound}
Under Assumption~\ref{ass:S}, $\Len_{\Sy}(\Con_{\Sy}(N))\ \ge\ \dfrac{N}{1+e^*}-(\log(N+2))^{O(1)}$ for all $N\in\N$.  In particular $\kap\ge 1/(1+e^*)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:diag} there is a formula $\theta[x]$ with one free variable such that
\begin{equation}\label{eq:theta}
\Sy\vdash\forall x\,\big(\theta[x]\leftrightarrow\neg\Bx{x}\theta[x]\big).
\end{equation}

\emph{Step 1: $\theta[n]$ is true and $\Len_{\Sy}(\theta[n])>n$ for every $n\in\N$.}  If $\theta[n]$ had a proof of length $\le n$, then $\Bx{n}\theta[n]$ would be true, so by \eqref{eq:theta} (an $\Sy$-theorem, hence true) $\theta[n]$ would be false; but a provable sentence is true by \ref{S1}.  Hence $\neg\Bx{n}\theta[n]$ is true, and by \eqref{eq:theta} so is $\theta[n]$.

\emph{Step 2: $\Sy\vdash\Con_{\Sy}(N_n)\to\theta[n]$ with a proof of polylogarithmic length, where $N_n:=\lceil(1+e^*)n\rceil+\lceil\log(n+2)\rceil^{c'}\in\N$.}  Argue in $\Sy$, uniformly in $n$, and assume $\neg\theta[n]$.  By \eqref{eq:theta}, $\Bx{n}\theta[n]$: there is a proof $\pi$ of $\theta[n]$ with $|\pi|\le n$.  By \ref{S4} there is a proof $\rho$ of the sentence $\Bx{n}\theta[n]$ with $|\rho|\le\lceil e^*n+c_\theta\log(n+2)\rceil$.  The instance of \eqref{eq:theta} at $n$, in the form $\Bx{n}\theta[n]\to\neg\theta[n]$, has a proof of length $O(\log(n+2))$.  Concatenating it with $\rho$ and applying modus ponens gives a proof of $\neg\theta[n]$ of length $\le e^*n+O(\log(n+2))$, and concatenating this with $\pi$ gives a proof of $\bot$ of length $\le n+e^*n+O(\log(n+2))\le N_n$ for a suitable constant $c'$.  Hence $\neg\Con_{\Sy}(N_n)$.  The argument uses only \eqref{eq:theta}, \ref{S4} and the syntactic facts of Section~\ref{sec:proofsystem}, so $\Sy\vdash\forall n\,(\Con_{\Sy}(N_n)\to\theta[n])$ with a proof of fixed length.  The instance at $n$, with the integer term $N_n$ evaluated to a numeral, costs $(\log(n+2))^{O(1)}$ more.

\emph{Step 3.}  Concatenating a proof of $\Con_{\Sy}(N_n)$ with the proof of Step~2 gives a proof of $\theta[n]$, so by Step~1, $\Len_{\Sy}(\Con_{\Sy}(N_n))\ge n-(\log(n+2))^{O(1)}$ (\codeid{BoundedTheory.friedman_pudlak_lower_bound}).  For $N<N_0$ the right-hand side is nonpositive after enlarging the implicit constant.  For $N\ge N_0$, let $n$ be the largest number with $N_n\le N$.  Then $\Con_{\Sy}(N)\to\Con_{\Sy}(N_n)$ has a polylogarithmic proof, so $\Len_{\Sy}(\Con_{\Sy}(N))\ge n-(\log(N+2))^{O(1)}$, and $N<N_{n+1}$ gives $n\ge(N-\lceil\log(N+2)\rceil^{c'})/(1+e^*)-2$.
\end{proof}

\begin{remark}\label{rem:lowerbound}
With a general expansion function $\mathcal{E}$ in place of $m\mapsto e^*m$ the same proof gives $\Len_{\Sy}(\Con_{\Sy}(n+\mathcal{E}(n)+O(\log(n+2))))\ge n-(\log(n+2))^{O(1)}$.  For polynomial $\mathcal{E}$ this is the $n^{\varepsilon}$ bound of Friedman and Pudl\'ak, and for linear $\mathcal{E}$ it is linear.  The argument loses exactly the factor $1+e^*$: the proof of $\bot$ it builds consists of a proof of $\theta[n]$ together with a certificate that it is one.  Theorem~\ref{thm:barrier} below avoids this loss for the formalized constant $\kapf$ by never certifying a long proof.
\end{remark}

\section{The modal table}\label{sec:modal}

\begin{theorem}\label{thm:modal}
Table~\ref{tab:outcomes} lists the modal outcome of each ordered pair of the six modal agents, and Table~\ref{tab:normalforms} the corresponding match $(\alpha,\beta)$ in $\Box^n\bot$-normal form.  Every action is either provable ($\alpha\in\{\top,\bot\}$ up to $\GL$-equivalence) or $\GL$-equivalent to $\Dia\top$ or $\Box\bot$, that is, $\Sy$-equivalent to $\Con(\Sy)$ or to $\neg\Con(\Sy)$.  In particular:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Out(\DUPOC,\CUPOD)=(\D,\C)$ with $\alpha\equiv\Box\bot$, $\beta\equiv\Dia\top$: \DUPOC{} defects, \CUPOD{} cooperates, and neither action is provable;
\item $\Out(\CUPOD,\CIMCIC)=(\C,\D)$ with $\alpha\equiv\Dia\top$, $\beta\equiv\Box\bot$: \CIMCIC{} exploits \CUPOD, and neither action is provable;
\item $\Out(\DUPOC,\DIMCID)=(\D,\D)$ with $\beta\equiv\bot$ provable and $\alpha\equiv\Box\bot$;
\item $\Out(\DIMCID,\CB)=(\D,\C)$ with both actions provable.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\begin{tabular}{l|cccccc}
\toprule
 & \CB & \DB & \CUPOD & \DUPOC & \CIMCIC & \DIMCID\\
\midrule
\CB     & \C\C & \C\D & \C\C$^{\dagger}$ & \C\C & \C\C & \C\D\\
\DB     & \D\C & \D\D & \D\D & \D\D$^{\dagger}$ & \D\D$^{\dagger}$ & \D\D\\
\CUPOD  & \C\C$^{\dagger}$ & \D\D & \D\D & \C\D$^{\ddagger}$ & \C\D$^{\ddagger}$ & \D\D\\
\DUPOC  & \C\C & \D\D$^{\dagger}$ & \D\C$^{\ddagger}$ & \C\C & \C\C & \D\D$^{\dagger}$\\
\CIMCIC & \C\C & \D\D$^{\dagger}$ & \D\C$^{\ddagger}$ & \C\C & \C\C & \D\D$^{\dagger}$\\
\DIMCID & \D\C & \D\D & \D\D & \D\D$^{\dagger}$ & \D\D$^{\dagger}$ & \D\D\\
\bottomrule
\end{tabular}
\caption{Modal outcomes; row agent's action first.  Unmarked: both actions provable.  $\dagger$: exactly one action is $\Con$-type.  $\ddagger$: both actions are $\Con$-type; these two unordered matchups (four ordered cells) are the standoffs of Section~\ref{sec:standoff}.}
\label{tab:outcomes}
\end{table}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{l|cccccc}
\toprule
 & \CB & \DB & \CUPOD & \DUPOC & \CIMCIC & \DIMCID\\
\midrule
\CB     & $(\top,\top)$ & $(\top,\bot)$ & $(\top,\Dia\top)$ & $(\top,\top)$ & $(\top,\top)$ & $(\top,\bot)$\\
\DB     & $(\bot,\top)$ & $(\bot,\bot)$ & $(\bot,\bot)$ & $(\bot,\Box\bot)$ & $(\bot,\Box\bot)$ & $(\bot,\bot)$\\
\CUPOD  & $(\Dia\top,\top)$ & $(\bot,\bot)$ & $(\bot,\bot)$ & $(\Dia\top,\Box\bot)$ & $(\Dia\top,\Box\bot)$ & $(\bot,\bot)$\\
\DUPOC  & $(\top,\top)$ & $(\Box\bot,\bot)$ & $(\Box\bot,\Dia\top)$ & $(\top,\top)$ & $(\top,\top)$ & $(\Box\bot,\bot)$\\
\CIMCIC & $(\top,\top)$ & $(\Box\bot,\bot)$ & $(\Box\bot,\Dia\top)$ & $(\top,\top)$ & $(\top,\top)$ & $(\Box\bot,\bot)$\\
\DIMCID & $(\bot,\top)$ & $(\bot,\bot)$ & $(\bot,\bot)$ & $(\bot,\Box\bot)$ & $(\bot,\Box\bot)$ & $(\bot,\bot)$\\
\bottomrule
\end{tabular}
\caption{The matches $(\alpha,\beta)$ in normal form; row agent's fixed point first.  $\Dia\top=\neg\Box\bot$ reads as $\Con(\Sy)$, and $\Box\bot$ as $\neg\Con(\Sy)$.}
\label{tab:normalforms}
\end{table}

\begin{proof}
By Theorem~\ref{thm:fixedpoint} it suffices to exhibit letterless $(\alpha,\beta)$ satisfying the two equations; uniqueness does the rest, and the outcome is read off with Theorem~\ref{thm:solovay}(c).  We use \eqref{eq:glfacts} freely.

\emph{Cells with an unconditional agent.}  If the column agent is $\CB$ then $\beta=\top$, and $\alpha$ is the fixed point of $\varphi(a,\top)$: for $\CUPOD$ it is $\Dia\top$; for $\DUPOC$, $\Box\top=\top$; for $\CIMCIC$, $\Box(a\to\top)=\top$; for $\DIMCID$, the equation is $\alpha\leftrightarrow\neg\Box\neg\alpha$, whose fixed point is $\bot$ by Theorem~\ref{thm:dimcid-modal} below (directly: $\neg\Box\neg\bot=\neg\Box\top=\bot$).  If the column agent is $\DB$ then $\beta=\bot$.  Then $\CUPOD$ gives $\Dia\bot=\bot$ and $\DUPOC$ gives $\Box\bot$.  $\CIMCIC$ gives $\alpha\leftrightarrow\Box\neg\alpha$, satisfied by $\alpha=\Box\bot$ since $\Box\neg\Box\bot\leftrightarrow\Box\bot$.  $\DIMCID$ gives $\neg\Box(a\to\top)=\bot$.  Rows with an unconditional agent are symmetric.

\emph{Self-play and the CDR theorems.}  $\DUPOC$ vs $\DUPOC$: $\alpha\leftrightarrow\Box\beta$, $\beta\leftrightarrow\Box\alpha$ is solved by $(\top,\top)$.  $\CUPOD$ vs $\CUPOD$: $\alpha\leftrightarrow\Dia\beta$, $\beta\leftrightarrow\Dia\alpha$ is solved by $(\bot,\bot)$ since $\Dia\bot=\bot$.  $\CIMCIC$ vs $\CIMCIC$ and $\DUPOC$ vs $\CIMCIC$: $(\top,\top)$ solves $\alpha\leftrightarrow\Box(\alpha\to\beta)$, $\beta\leftrightarrow\Box(\beta\to\alpha)$ and $\alpha\leftrightarrow\Box\beta$, $\beta\leftrightarrow\Box(\beta\to\alpha)$.  Cells involving $\DIMCID$: by Theorem~\ref{thm:dimcid-modal}, $\DIMCID$'s action is $\bot$; the opponent then plays against a provable defector, which reduces to the $\DB$ column: $\CUPOD$ gives $\Dia\bot=\bot$, $\DUPOC$ and $\CIMCIC$ give $\Box\bot$, $\DIMCID$ gives $\bot$.  These reproduce Theorems~3.4, 3.7, 5.2 and 5.5 of \cite{CDR22}.

\emph{(i) $\DUPOC$ vs $\CUPOD$.}  The equations are $\alpha\leftrightarrow\Box\beta$ and $\beta\leftrightarrow\Dia\alpha$, hence $\beta\leftrightarrow\Dia\Box\beta$.  We claim $\beta=\Dia\top$ is a solution.  Indeed $\Dia\Box\Dia\top=\neg\Box\neg\Box\Dia\top$, and replacing $\Box\Dia\top$ by the $\GL$-equivalent $\Box\bot$ under the box gives $\neg\Box\neg\Box\bot=\neg\Box\Dia\top\leftrightarrow\neg\Box\bot=\Dia\top$.  Then $\alpha=\Box\Dia\top\leftrightarrow\Box\bot$.  In $\N$, $\Box\bot$ is false and $\Dia\top$ true: outcome $(\D,\C)$.  Neither $\Box\bot$ nor $\Dia\top$ is provable or refutable in $\GL$: in the frame of Lemma~\ref{lem:frame} they hold at world $0$ only, respectively at all worlds $\ge 1$.

\emph{(ii) $\CUPOD$ vs $\CIMCIC$.}  The equations are $\alpha\leftrightarrow\Dia\beta$ and $\beta\leftrightarrow\Box(\beta\to\alpha)$.  Try $\beta=\Box\bot$.  Then $\alpha=\Dia\Box\bot=\neg\Box\Dia\top\leftrightarrow\neg\Box\bot=\Dia\top$, and $\Box(\Box\bot\to\Dia\top)=\Box(\Box\bot\to\neg\Box\bot)=\Box\neg\Box\bot\leftrightarrow\Box\bot=\beta$.  Outcome $(\C,\D)$, both actions $\Con$-type.

\emph{(iii), (iv)} are covered above.  That every non-provable entry is $\Box\bot$ or $\Dia\top$ can be read off Table~\ref{tab:normalforms}.  It is also automatic: every two-action rule here has modal depth one, so every letterless fixed point has depth at most one and is a Boolean combination of $\Box\bot$ alone (contrast the depth-two fixed point of three-action $\CDE$ in Proposition~\ref{prop:cde-modal}).  Both tables are verified mechanically in \codeid{gl_agents.py} and in Lean~4 (\codeid{ModalGL.modal_table_verified}).
\end{proof}

\begin{remark}\label{rem:modalstandoff}
CDR write that in Open Problems 3, 5, 6 ``there seems to be no obvious self-fulfilling prophecy that can be proven using PBLT'' \cite[p.~32]{CDR22}.  Theorem~\ref{thm:modal} offers an explanation for OP3 and OP5: in the unbounded model the outcome is a true sentence equivalent to $\Con(\Sy)$, so no proof of it exists in $\Sy$ at all, and PBLT, which produces $\Sy$-proofs, cannot apply.  In (i), \emph{both} ``\CUPOD{} cooperates'' and ``\DUPOC{} defects'' are equivalent to $\Con(\Sy)$.  Their bounded versions will be bounded-consistency statements (Lemma~\ref{lem:transfer}), and this is the source of everything in Section~\ref{sec:standoff}.  For OP6 the situation is the opposite: there \emph{is} a provable self-fulfilling prophecy, but it concerns one agent only (Section~\ref{sec:dimcid}).
\end{remark}

\section{\DIMCID{} is a defector}\label{sec:dimcid}

\begin{theorem}\label{thm:dimcid-modal}
Let $\delta(a,b):=\neg\Box(a\to\neg b)$ be the modal rule of $\DIMCID$, and let $\psi$ be any modal rule.  If $(\alpha,\beta)$ is the match of $(\delta,\psi)$ then $\GL\vdash\neg\alpha$.
\end{theorem}
\begin{proof}
We have $\GL\vdash\alpha\leftrightarrow\neg\Box(\alpha\to\neg\beta)$.  Since $\neg\alpha\to(\alpha\to\neg\beta)$ is a tautology, necessitation and distribution give $\GL\vdash\Box\neg\alpha\to\Box(\alpha\to\neg\beta)$, that is, $\GL\vdash\Box\neg\alpha\to\neg\alpha$.  By L\"ob's rule, $\GL\vdash\neg\alpha$ (compare the semantic proof on $(\omega,\succ)$ by strong induction in \codeid{ModalGL.dimcid_modal_defects_all}).
\end{proof}

The rule $\delta$ is, symbol for symbol, the \textsf{IndignationBot} of Critch's blog series \cite{CritchIB}, where the conclusion that it always defects is reached by the same argument, and whose fourth post (December 2015) states, with reference to PBLT, that for large $k$ the bounded agent defects against \textsf{CooperateBot} ``and everyone else''.  Duclaux et al.\ \cite[Appendix~B.3, Thm.~B.10]{DuclauxFull26} independently prove and mechanize in Lean~4 that bounded $\DIMCID_k$ defects for all large $k$ against every fixed closed program in their typed program language, settling OP6 as $(\D,\D)$ and refuting CDR's Example~5.3(a).  We give the general proof for arbitrary $k$-parametric families over \ref{S1}--\ref{S5}, and show in Remark~\ref{rem:padding} that when opponent code length is allowed to grow with~$k$, ``everyone'' must indeed be qualified.

\begin{definition}\label{def:parametric}
A family of programs $(Q_k)_{k\in\N}$ is \emph{$k$-parametric} if there is a fixed program text with a placeholder such that $\src{Q_k}$ is obtained by substituting the numeral for $k$; constant families ($Q_k=\CB$, say) are included.  Then $|\src{Q_k}|=O(\log(k+2))$.  All six agents of Section~\ref{sec:agents} are $k$-parametric.
\end{definition}

\begin{theorem}\label{thm:dimcid-bounded}
Let $(Q_k)_{k\in\N}$ be a $k$-parametric family of programs.  Then there is $k_2$, depending on the family, such that
\[
\Sy\vdash\forall k>k_2\ \ \corner{\DIMCID_k(\src{Q_k})=\D}\,,
\]
and hence $\DIMCID_k(\src{Q_k})=\D$ for all $k>k_2$.
\end{theorem}
\begin{proof}
Put $p[k]:=\corner{\DIMCID_k(\src{Q_k})=\D}$ and let $H[k]$ be the sentence searched for by $\DIMCID_k$ when facing $Q_k$:
\[
H[k]:\equiv\ \DIMCID_k(\src{Q_k})=\C\ \to\ Q_k(\src{\DIMCID_k})=\D .
\]
Both are formulas in the free variable $k$, built from the two program templates; their instances at a given $k$ have length $O(\log(k+2))$, and by \ref{S5}, $\Sy\vdash\forall k\,(p[k]\leftrightarrow\Bx{k}H[k])$.  We show $\Sy\vdash\forall k>k_1\,(\Bx{\lfloor k/2\rfloor}p[k]\to p[k])$ for a suitable $k_1$.  PBLT with $f(k)=\lfloor k/2\rfloor$ then gives $k_2$ with $\Sy\vdash\forall k>k_2\,p[k]$, and truth in $\N$ follows from \ref{S1}.

Argue in $\Sy$, for arbitrary $k>k_1$, and suppose $\pi$ is a proof of $p[k]$ with $|\pi|\le\lfloor k/2\rfloor$.  Extend $\pi$ by the following steps.  First, a proof of $\DIMCID_k(\src{Q_k})=\D\to\DIMCID_k(\src{Q_k})\ne\C$, available since by \ref{S5} $\Sy$ proves that the program returns exactly one of two distinct values.  Then modus ponens; then the propositional tautology $\neg P\to(P\to R)$ with $P:=\corner{\DIMCID_k(\src{Q_k})=\C}$ and $R:=\corner{Q_k(\src{\DIMCID_k})=\D}$; and modus ponens again.  These steps mention only the numeral $k$ and the two fixed templates, so their total length is at most $c'\log(k+2)$.  The result $\pi'$ is a proof of $H[k]$ with $|\pi'|\le\lfloor k/2\rfloor+c'\log(k+2)\le k$ once $k>k_1$.  The construction of $\pi'$ from $\pi$ is primitive recursive, and $\Sy$ proves $\Prf_{\Sy}(\pi',\corner{H[k]})$ and the length bound.  Hence $\Bx{k}H[k]$, and by \ref{S5} $\DIMCID_k$ returns $\D$, which is $p[k]$.  Since $k>k_1$ was arbitrary, $\Sy\vdash\forall k>k_1\,(\Bx{\lfloor k/2\rfloor}p[k]\to p[k])$.
\end{proof}

\begin{remark}[Length is a defence]\label{rem:padding}
Some restriction on the opponents is necessary in Theorem~\ref{thm:dimcid-bounded}.  For each $k$, let $w_k$ be a binary string whose Kolmogorov complexity \cite{LiVitanyi08} exceeds $k\log|\Sigma|+c$, for a suitable constant $c$; most binary strings of length $\lceil 2k\log|\Sigma|\rceil$ will do.  Let $Q_k$ be $\CB$ followed by a comment containing $w_k$.  The sentence $H[k]$ quotes $\src{Q_k}$.  A proof determines its conclusion, so from any proof of $H[k]$, abbreviations included, a fixed program recovers $w_k$, by expanding the conclusion and reading off the quoted source.  A proof of length $\le k$ is a string of at most $k\log|\Sigma|$ bits, so no proof of $H[k]$ has length $\le k$.  Hence $\DIMCID_k$ finds none and cooperates, and $\Out(\DIMCID_k,Q_k)=(\C,\C)$.  An opponent that cannot be described within the budget cannot be proven anything about, for good or ill.  This is the mirror image of CDR's observation that $\DUPOC$ rewards \emph{legible} cooperation: illegibility also shields from \DIMCID's indignation.  The family $(Q_k)$ is not $k$-parametric, since a $k$-parametric family has descriptions of length $O(\log(k+2))$.  The same argument shows that the threshold $k_2$ of the theorem must depend on the family.  The constant family whose fixed text is $\CB$ followed by an incompressible comment of $L$ bits is $k$-parametric, and against it $\DIMCID_k$ cooperates for all $k<(L-c)/\log|\Sigma|$.
\end{remark}

\begin{corollary}[Open Problem 6]\label{cor:op6}
There is $k_2$ such that $\Out(\DUPOC_k,\DIMCID_k)=(\D,\D)$ for all $k>k_2$.  More generally, for every $k$-parametric family $(Q_k)$ there is $k_2$ such that for all $k>k_2$ the second component of $\Out(Q_k,\DIMCID_k)$ is $\D$.  In particular, for all large $k$,
\[
\Out(\CUPOD_k,\DIMCID_k)=\Out(\CIMCIC_k,\DIMCID_k)=(\D,\D).
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:dimcid-bounded} with $Q_k=\DUPOC_k$, $\DIMCID_k$ defects for $k>k_2$.  $\DUPOC_k$ cooperates only if it finds a proof of $\corner{\DIMCID_k(\src{\DUPOC_k})=\C}$, a false sentence, which by \ref{S1} has no proof; so $\DUPOC_k$ defects.

For $\CUPOD_k$: PBLT gives an $\Sy$-proof of $\forall k>k_2\,\corner{\DIMCID_k(\src{\CUPOD_k})=\D}$ of some fixed length $L$.  Instantiating at $k$ and discharging the premise $k>k_2$ gives a proof of $\corner{\DIMCID_k(\src{\CUPOD_k})=\D}$ of length $O(L)+(\log(k+2))^{O(1)}$, which is $\le k$ for large $k$, so $\CUPOD_k$ finds a proof and defects.  This recovers CDR's Theorem~5.5(b).

For $\CIMCIC_k$: it cooperates iff it proves $\CIMCIC_k(\src{\DIMCID_k})=\C\to\DIMCID_k(\src{\CIMCIC_k})=\C$.  If it did, the implication would be true by \ref{S1}, and its consequent is false for $k>k_2$, so $\CIMCIC_k$ would defect, contradicting that it cooperates.  Hence it defects.
\end{proof}

\begin{corollary}[Example 5.3(a) of \cite{CDR22}]\label{cor:footnote}
For all sufficiently large $k$, $\Out(\DIMCID_k,\CB)=(\D,\C)$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:dimcid-bounded} with the constant family $Q_k=\CB$.
\end{proof}

CDR's Example~5.3 asks for (a) $\Out(\DIMCID(k),\CB)$ and (b) $\Out(\DIMCID(k),\DB)$, and its footnote answers ``$(\C,\C)$ and $(\D,\D)$, respectively.''  Part (b) is confirmed by Theorem~\ref{thm:bounded}(a) below.  Part (a) is not: by Corollary~\ref{cor:footnote} the answer is $(\D,\C)$, as Critch's earlier post had it.  The discrepancy is instructive.  Facing $\CB$, $\DIMCID_k$ searches for a proof of ``$\DIMCID_k(\CB)=\C\to\CB(\DIMCID_k)=\D$''.  Since the consequent is refutable, this is a proof that $\DIMCID_k$ itself defects.  The intuitive reading is that no such proof can exist because it would have to prove a fact that depends on itself.  This is the ``no-proof conjecture'' which CDR's own Theorem~3.4 refutes for $\CUPOD$, and it fails here for the same L\"obian reason.

\begin{remark}
Theorem~\ref{thm:dimcid-bounded} makes \DIMCID{} a bounded \textsf{DefectBot} in disguise against every legible opponent.  This bears on CDR's Open Problem~9, a bounded \textsf{PrudentBot}, which should defect against $\CB$ but cooperate with $\DUPOC$ and with itself.  \DIMCID{} achieves the first requirement for the wrong reason and fails the second; we construct the genuine bounded \textsf{PrudentBot} in Section~\ref{sec:prudent}.
\end{remark}

\section{The bounded table outside the standoffs}\label{sec:bounded}

For the bounded agents we need, beside PBLT, one further mechanism.

\begin{lemma}[Soundness-determined actions]\label{lem:sound}
Let $P_k$ be one of the four parametric agents and $Q$ an opponent, and let $H$ be the sentence $P_k$ searches for.  If $H$ is false in $\N$, then $P_k$ plays its default action, for every $k$.  If the truth of $H$ would contradict the action $P_k$ takes upon finding a proof of $H$, then again $P_k$ plays its default for every $k$.
\end{lemma}
\begin{proof}
By \ref{S1} a false sentence has no proof, so the search fails.  In the second case, if the search succeeded then $H$ would be true (soundness) and $P_k$ would take the non-default action, which by hypothesis contradicts $H$; so the search fails.
\end{proof}

\begin{theorem}\label{thm:bounded}
For all sufficiently large $k$, the bounded agents realize every entry of Table~\ref{tab:outcomes} except the four cells marked $\ddagger$, with the outcomes shown there.  Specifically:
\begin{enumerate}[label=\textup{(\alph*)}]
\item (\emph{Provable, direct.})  The searched-for sentence has a proof of length $\le\ell_0(k)\le k$:
\begin{align*}
\Out(\CB,\DUPOC_k)&=\Out(\CB,\CIMCIC_k)=(\C,\C),\\
\Out(\DB,\CUPOD_k)&=\Out(\DB,\DIMCID_k)=(\D,\D).
\end{align*}
\item (\emph{Provable, L\"obian.})  By \textup{\cite[Thms.~3.4, 3.7, 5.2, 5.5]{CDR22}},
\begin{align*}
\Out(\CUPOD_k,\CUPOD_k)&=\Out(\DIMCID_k,\DIMCID_k)=\Out(\CUPOD_k,\DIMCID_k)=(\D,\D),\\
\Out(\DUPOC_k,\DUPOC_k)&=\Out(\CIMCIC_k,\CIMCIC_k)=\Out(\DUPOC_k,\CIMCIC_k)=(\C,\C),
\end{align*}
and $\Out(Q_k,\DIMCID_k)$ has second component $\D$ for every $k$-parametric family $Q_k$ (Theorem~\ref{thm:dimcid-bounded}).
\item (\emph{Soundness-determined.})  By Lemma~\ref{lem:sound},
\begin{align*}
\Out(\CB,\CUPOD_k)&=(\C,\C),\\
\Out(\DB,\DUPOC_k)&=\Out(\DB,\CIMCIC_k)=(\D,\D),\\
\Out(\DUPOC_k,\DIMCID_k)&=\Out(\CIMCIC_k,\DIMCID_k)=(\D,\D);
\end{align*}
the first three hold for every $k$.
\end{enumerate}
The mirror images hold by symmetry of the outcome function.
\end{theorem}
\begin{proof}
(a) Against $\CB$, $\DUPOC_k$ searches for $\corner{\CB(\src{\DUPOC_k})=\C}$, which has a proof of length $\le\ell_0(k)$ (unfold the two-line program); $\CIMCIC_k$ searches for an implication whose consequent $\corner{\CB(\src{\CIMCIC_k})=\C}$ has such a proof.  Against $\DB$, $\CUPOD_k$ searches for $\corner{\DB(\src{\CUPOD_k})=\D}$, and $\DIMCID_k$ for an implication with consequent $\corner{\DB(\src{\DIMCID_k})=\D}$.  (b) is quoted.  (c) $\CUPOD_k$ against $\CB$ searches for the false sentence $\corner{\CB(\src{\CUPOD_k})=\D}$, and $\DUPOC_k$ against $\DB$ for the false $\corner{\DB(\src{\DUPOC_k})=\C}$.  $\CIMCIC_k$ against $\DB$ searches for $H=(\CIMCIC_k(\DB)=\C\to\DB(\CIMCIC_k)=\C)$.  If $H$ were true then, its consequent being false, $\CIMCIC_k$ would defect, contradicting the cooperation triggered by finding a proof of $H$; so Lemma~\ref{lem:sound} applies.  $\DUPOC_k$ and $\CIMCIC_k$ against $\DIMCID_k$ were treated in Corollary~\ref{cor:op6}.
\end{proof}

Theorems~\ref{thm:dimcid-bounded} and~\ref{thm:bounded} leave exactly two unordered matchups open: \DUPOC{} against \CUPOD, and \CUPOD{} against \CIMCIC.  In each, the two agents' searched-for sentences are \emph{true} in the outcome predicted by the modal model, so neither soundness nor PBLT decides whether a short proof exists.

\section{Standoffs}\label{sec:standoff}

\subsection{Definition and the two instances}

\begin{definition}[Bounded standoff]\label{def:standoff}
Let $j,k\in\N$ and let $X,Y,Z$ be sentences of $\Sy$ of length at most $\ell_0=\ell_0(j,k)$.  The triple $(X,Y;Z)$ is a \emph{standoff with trusting budget $k$ and suspicious budget $j$} if
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Sy\vdash X\leftrightarrow\neg\Bx{k}Y$;
\item $\Sy\vdash Y\leftrightarrow\neg\Bx{j}Z$;
\item $\Sy\vdash(Z\wedge\neg Y)\to X$,
\end{enumerate}
each with a proof of length at most $\ell_0$.  We call $X$ the \emph{trusting} side (it holds unless the other side is caught) and $Y$ the \emph{suspicious} side (it holds unless the other side is verified).  The \emph{default} outcome is $X\wedge Y$.
\end{definition}

\begin{lemma}\label{lem:instances}
For all $j,k\in\N$ the following are standoffs with trusting budget $k$ and suspicious budget $j$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X:=\corner{\CUPOD_k(\src{\DUPOC_j})=\C}$, $Y:=\corner{\DUPOC_j(\src{\CUPOD_k})=\D}$, $Z:=X$.  Its default is $\Out(\DUPOC_j,\CUPOD_k)=(\D,\C)$.
\item $X:=\corner{\CUPOD_k(\src{\CIMCIC_j})=\C}$, $Y:=\corner{\CIMCIC_j(\src{\CUPOD_k})=\D}$, and $Z:=(W\to X)$ where $W:=\corner{\CIMCIC_j(\src{\CUPOD_k})=\C}$ is the literal sentence in $\CIMCIC_j$'s search target.  Its default is $\Out(\CUPOD_k,\CIMCIC_j)=(\C,\D)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \eqref{eq:def-equiv} for $\CUPOD$, $\CUPOD_k$ cooperates iff it finds no proof of length $\le k$ that $\DUPOC_j$ defects, which is (i).  By \eqref{eq:def-equiv} for $\DUPOC$, $\DUPOC_j$ defects iff it finds no proof of length $\le j$ that $\CUPOD_k$ cooperates, which is (ii) with $Z=X$; (iii) is trivial.  (b) Condition (i) is as before.  $\CIMCIC_j$ cooperates iff it finds a proof of length $\le j$ of $W\to X$, and it defects otherwise; so $Y\leftrightarrow\neg\Bx{j}Z$, which is (ii).  For (iii): by \ref{S5}, $\Sy\vdash\neg Y\to W$ (the program returns exactly one of two values), and $((W\to X)\wedge W)\to X$ is modus ponens.  All sentences and proofs are direct instances of fixed uniform theorems at the binary numerals for $j,k$, so their lengths are at most $\ell_0(j,k)$ by our convention in Section~\ref{sec:proofsystem}.
\end{proof}

\subsection{Consistency transfer and the trichotomy}

\begin{lemma}[Consistency transfer]\label{lem:transfer}
Let $(X,Y;Z)$ be a standoff with trusting budget $k$ and suspicious budget $j$, and write $\ell=\ell(j,k)$.
\begin{itemize}
\item If $j\ge\ell$, then $\Sy\vdash Y\to\Con_{\Sy}(j-\ell)$ with a proof of length at most $\ell$, and therefore $\Len_{\Sy}(\Con_{\Sy}(j-\ell))\le\Len_{\Sy}(Y)+\ell$.
\item If $k\ge\ell$, then $\Sy\vdash X\to\Con_{\Sy}(k-\ell)$ with a proof of length at most $\ell$, and therefore $\Len_{\Sy}(\Con_{\Sy}(k-\ell))\le\Len_{\Sy}(X)+\ell$.
\end{itemize}
\end{lemma}
\begin{proof}
Suppose $j\ge\ell$ and argue in $\Sy$.  If $\neg\Con_{\Sy}(j-\ell)$, let $\pi$ be a proof of $\bot$ with $|\pi|\le j-\ell$.  Appending to $\pi$ the ex falso step deriving $Z$ adds $|Z|+O(1)\le 2\ell_0\le\ell$ characters and gives a proof of $Z$ of length $\le j$, so $\Bx{j}Z$, and by (ii) $\neg Y$.  Instantiating this uniform implication, evaluating $j-\ell$ to its canonical numeral, and combining with the length-$\le\ell_0$ proof of (ii) produces an $\Sy$-proof of $Y\to\Con_{\Sy}(j-\ell)$ of total length at most $\ell$ by choice of $(C_1,c)$.  The second statement is identical for $k\ge\ell$ with $(k,Y,X)$ in place of $(j,Z,Y)$, using (i), and the length bounds follow by concatenating a proof of $Y$ (resp.\ $X$) with the proof of the implication.
\end{proof}

\begin{lemma}[Exclusivity]\label{lem:excl}
Let $(X,Y;Z)$ be a standoff.  Then in $\N$, $\neg X$ implies $Y$; equivalently, the outcome $\neg X\wedge\neg Y$ is impossible.  Moreover $\Bx{k}Y$ and $\Bx{j}Z$ do not both hold.
\end{lemma}
\begin{proof}
If $\neg X$ then $\Bx{k}Y$ by (i) (an $\Sy$-theorem, hence true), so $Y$ has a proof, so $Y$ is true by \ref{S1}.  For the second claim: $\Bx{j}Z$ gives $Z$ true and, by (ii), $\neg Y$, while $\Bx{k}Y$ gives $Y$ true (\codeid{BoundedTheory.standoff_exclusivity}).
\end{proof}

\begin{theorem}[Standoff trichotomy]\label{thm:standoff}
Let $(X,Y;Z)$ be a standoff with trusting budget $k$ and suspicious budget $j$, and $\ell=\ell(j,k)$.  Exactly one of the following holds in $\N$.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item\label{I} (\emph{Default.}) $X\wedge Y$.  Equivalently: $\Len_{\Sy}(Y)>k$ and $\Len_{\Sy}(Z)>j$.
\item\label{II} (\emph{Trusting side catches.}) $\neg X\wedge Y$.  Then $\Len_{\Sy}(Y)\le k$, and if $j\ge\ell$ then
\[\Len_{\Sy}\big(\Con_{\Sy}(j-\ell)\big)\ \le\ k+\ell .\]
\item\label{III} (\emph{Suspicious side verifies.}) $X\wedge\neg Y$.  Then $\Len_{\Sy}(Z)\le j$, $\Len_{\Sy}(X)\le(1+e^*)j+4\ell$, and if $k\ge\ell$ then
\[\Len_{\Sy}\big(\Con_{\Sy}(k-\ell)\big)\ \le\ (1+e^*)\,j+5\ell .\]
If moreover $Z=X$, then $\Len_{\Sy}(X)\le j$ and (for $k\ge\ell$) $\Len_{\Sy}(\Con_{\Sy}(k-\ell))\le j+\ell$.
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:excl} the fourth combination $\neg X\wedge\neg Y$ is excluded, so exactly one of \ref{I}--\ref{III} holds.  The characterization in \ref{I} is (i) and (ii) read in $\N$.

\ref{II}: $\neg X$ gives $\Bx{k}Y$ by (i), i.e.\ $\Len_{\Sy}(Y)\le k$; when $j\ge\ell$, Lemma~\ref{lem:transfer} gives the bound on $\Con_{\Sy}(j-\ell)$.

\ref{III}: $\neg Y$ gives $\Bx{j}Z$ by (ii); let $\tau$ be a proof of $Z$ with $|\tau|\le j$.  By \ref{S4} (read in $\N$) there is a proof of $\Bx{j}Z$ of length $\le e^*j+\ell$, and appending the proof of (ii) yields a proof of $\neg Y$ of length $\le e^*j+2\ell$.  Concatenating $\tau$, this proof, the proof of $(Z\wedge\neg Y)\to X$ from (iii), and two applications of modus ponens yields a proof of $X$ of length $\le j+e^*j+4\ell$.  When $k\ge\ell$, Lemma~\ref{lem:transfer} then bounds $\Len_{\Sy}(\Con_{\Sy}(k-\ell))$ by $(1+e^*)j+5\ell$.  If $Z=X$, then $\tau$ itself is a proof of $X$ (\codeid{BoundedTheory.standoff_trichotomy}).
\end{proof}

The exclusion of $\neg X\wedge\neg Y$ is CDR's non-exploitation (Proposition~\ref{prop:unexploit}), read for standoffs.  The two remaining non-default outcomes are not free: each is a certificate of compressed bounded consistency.  That certifying a failed $k$-search yields a proof of $\Con_{\Sy}(k-O(\log k))$ within $k+O(\log^2 k)$ is also formalized as the ``floor/hinge'' reduction of Duclaux et al.\ \cite[Def.~4.1 and Appendix~B.3]{DuclauxFull26} (and noted earlier in \cite{DuclauxNotes}); Lemma~\ref{lem:transfer} and Theorem~\ref{thm:standoff} establish the general asymmetric $(j,k)$ form, tracking the $1+e^*$ expansion factor when $Z\ne X$.

\subsection{Equal budgets: Open Problems 3 and 5}

\begin{corollary}[Open Problem 3]\label{cor:op3}
For all budgets $j,k\in\N$, $\Out(\DUPOC_j,\CUPOD_k)\in\{(\D,\C),\allowbreak(\D,\D),\allowbreak(\C,\C)\}$, and with $\ell=\ell(j,k)$:
\begin{itemize}
\item if $\Out(\DUPOC_j,\CUPOD_k)=(\D,\D)$ and $j\ge\ell$, then $\Len_{\Sy}(\Con_{\Sy}(j-\ell))\le k+\ell$;
\item if $\Out(\DUPOC_j,\CUPOD_k)=(\C,\C)$ and $k\ge\ell$, then $\Len_{\Sy}(\Con_{\Sy}(k-\ell))\le j+\ell$.
\end{itemize}
Consequently, if $\kap>\lambda>1$, there are $k_0$ and $C$ such that $\Out(\DUPOC_j,\CUPOD_k)=(\D,\C)$ whenever $k\ge k_0$ and
\[
k/\lambda+\lceil\log(k+2)\rceil^{C}\ \le\ j\ \le\ \lambda k-\lceil\log(k+2)\rceil^{C}.
\]
In particular $\Out(\DUPOC_k,\CUPOD_k)=(\D,\C)$ for all large $k$, as conjectured in \cite{CDR22}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:standoff} to the standoff of Lemma~\ref{lem:instances}(a): $\neg X\wedge Y$ is $(\D,\D)$, $X\wedge\neg Y$ is $(\C,\C)$, and $Z=X$.  If $\kap>\lambda$ then $\Len_{\Sy}(\Con_{\Sy}(n))\ge\lambda n$ for all $n\ge n_0$.  In the band $j\le\lambda k$, so $\ell\le C_1\lceil\log((\lambda+1)k+2)\rceil^{c}$.  The outcome $(\D,\D)$ would give $\lambda(j-\ell)\le k+\ell$, i.e.\ $j\le k/\lambda+(1+1/\lambda)\ell$, and $(\C,\C)$ would give $\lambda(k-\ell)\le j+\ell$, i.e.\ $j\ge\lambda k-(1+\lambda)\ell$.  Both are excluded in the stated band once $C>c$ and $k$ is large, since then $(1+\lambda)\ell<\lceil\log(k+2)\rceil^{C}$; large $k$ also ensures $j-\ell,k-\ell\ge n_0$.
\end{proof}

\begin{corollary}[Open Problem 5]\label{cor:op5}
For all budgets $j,k\in\N$, $\Out(\CUPOD_k,\CIMCIC_j)\in\{(\C,\D),\allowbreak(\D,\D),\allowbreak(\C,\C)\}$, and:
\begin{itemize}
\item if $\Out(\CUPOD_k,\CIMCIC_j)=(\D,\D)$ and $j\ge\ell$, then $\Len_{\Sy}(\Con_{\Sy}(j-\ell))\le k+\ell$;
\item if $\Out(\CUPOD_k,\CIMCIC_j)=(\C,\C)$ and $k\ge\ell$, then $\Len_{\Sy}(\Con_{\Sy}(k-\ell))\le(1+e^*)j+5\ell$.
\end{itemize}
In particular, if $\kap>1+e^*$ then $\Out(\CUPOD_k,\CIMCIC_k)=(\C,\D)$ for all sufficiently large $k$: \CIMCIC{} exploits \CUPOD.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:standoff} applied to Lemma~\ref{lem:instances}(b), as in Corollary~\ref{cor:op3}.
\end{proof}

\begin{proposition}[Converse reading]\label{prop:converse}
If $\Out(\DUPOC_k,\CUPOD_k)\ne(\D,\C)$ for infinitely many~$k$, then $\Len_{\Sy}(\Con_{\Sy}(n))\le n+(\log(n+2))^{O(1)}$ holds for infinitely many~$n$, whence $\kap\le 1$.  Likewise, if $\Out(\CUPOD_k,\CIMCIC_k)\ne(\C,\D)$ for infinitely many~$k$, then $\Len_{\Sy}(\Con_{\Sy}(n))\le(1+e^*)n+(\log(n+2))^{O(1)}$ holds for infinitely many~$n$, whence $\kap\le 1+e^*$.
\end{proposition}
\begin{proof}
For large $k$ we have $k>\ell(k,k)$; put $n=k-\ell(k,k)$ in the bounds of Corollaries~\ref{cor:op3} and~\ref{cor:op5}.  Then $k+\ell\le n+2\ell$ and $(1+e^*)k+5\ell\le(1+e^*)n+(6+e^*)\ell$, with $\ell$ polylogarithmic in $n$.
\end{proof}

Thus over general CDR proof systems~$\Sy$, both equal-budget matchups are governed quantitatively by $\kap$: $\kap>1$ forces CDR's conjectured answer $(\D,\C)$ to OP3, and $\kap>1+e^*$ forces the default answer $(\C,\D)$ to OP5 (on which CDR make no conjecture), while a non-default outcome at infinitely many equal budgets forces $\kap\le 1$, respectively $\kap\le 1+e^*$.  Neither implication reverses: an upper bound on $\Len_{\Sy}(\Con_{\Sy}(n))$ does not by itself produce a short proof of $Y$ or of $Z$, because those sentences assert the unprovability of \emph{true} sentences, not of $\bot$.  Theorem~\ref{thm:lowerbound} gives $\kap\ge 1/(1+e^*)$, so for OP3 the undetermined range is $\kap\in[1/(1+e^*),1]$.

\begin{remark}[Action-symmetric calculi versus general CDR systems]\label{rem:transposition}
In their concrete sequent system $T_{\mathrm{Act}}$, Duclaux et al.\ \cite[Thm.~3.7]{DuclauxFull26} prove $\Out(\DUPOC_k,\CUPOD_k)=(\D,\C)$ unconditionally for every $k\in\N$, without bounding $\kap$.  Their proof exploits a bespoke syntactic symmetry of $T_{\mathrm{Act}}$: actions are represented by uninterpreted constants $c_C,c_D$ constrained only by $(c_C{=}0\wedge c_D{=}1)\vee(c_C{=}1\wedge c_D{=}0)$, and programs are named via terms carrying $(c_C,c_D)$, making $c_C\leftrightarrow c_D$ a length-preserving involution of $T_{\mathrm{Act}}$ that forces $\DUPOC_k$ and $\CUPOD_k$ to take opposite actions at $j=k$.  Over general arithmetical theories $\Sy\supseteq\PA$ satisfying \ref{S1}--\ref{S5}---where $\C$ and $\D$ are concrete distinct values (e.g.\ ASCII strings or numerals $0$ and $1$) whose operational semantics $\Sy$ proves directly---no such action-swapping automorphism exists, and non-default outcomes at $j=k$ can only be excluded via consistency lower bounds ($\kap>1$).  Moreover, even in $T_{\mathrm{Act}}$, transposition swaps $(j,k)\mapsto(k,j)$ and does not map $\CIMCIC$ to $\CUPOD$, so unequal-budget standoffs ($j\ne k$) and OP5 still rest on finitistic consistency bounds (compare \cite[Appendix~B.3]{DuclauxFull26}).
\end{remark}

\subsection{The poorer agent defaults}

When the two budgets differ by a constant factor exceeding the expansion constant, Theorem~\ref{thm:lowerbound} decides the poorer agent's action.

\begin{theorem}[The poorer agent defaults]\label{thm:poor}
For every $\delta>0$ there is $n_0$ such that for all $j,k$ with $\max(j,k)\ge n_0$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $j\ge(1+e^*+\delta)\,k$, then $\CUPOD_k$ cooperates against $\DUPOC_j$ and against $\CIMCIC_j$;
\item if $k\ge(1+e^*+\delta)\,j$, then $\DUPOC_j$ defects against $\CUPOD_k$;
\item if $k\ge((1+e^*)^2+\delta)\,j$, then $\CIMCIC_j$ defects against $\CUPOD_k$.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $\mu:=1+e^*$ and let $M:=\max(j,k)$, so that $\ell\le C_1\lceil\log(2M+2)\rceil^{c}$.  Theorem~\ref{thm:lowerbound} gives $\Len_{\Sy}(\Con_{\Sy}(n))\ge n/\mu-\lceil\log(n+2)\rceil^{c'}$ for some $c'$.

(a) Here $M=j$, and $j\ge\ell$ for large $j$.  Case~\ref{II} of Theorem~\ref{thm:standoff} would give $\Len_{\Sy}(\Con_{\Sy}(j-\ell))\le k+\ell$, while the lower bound gives $\Len_{\Sy}(\Con_{\Sy}(j-\ell))\ge(j-\ell)/\mu-\lceil\log(j+2)\rceil^{c'}$.  Since $k\le j/(\mu+\delta)$, it suffices that
\[
\frac{j}{\mu}-\frac{j}{\mu+\delta}\ >\ \Big(\frac1\mu+1\Big)\ell+\lceil\log(j+2)\rceil^{c'} ,
\]
and the left side is linear in $j$ while the right side is polylogarithmic in $j$; this holds for $j\ge n_0$.  So case~\ref{II} is excluded and $X$ holds, for both standoffs of Lemma~\ref{lem:instances}.

(b) Here $M=k\ge\ell$.  For the standoff of Lemma~\ref{lem:instances}(a), $Z=X$, and case~\ref{III} would give $\Len_{\Sy}(\Con_{\Sy}(k-\ell))\le j+\ell$.  The lower bound gives at least $(k-\ell)/\mu-\lceil\log(k+2)\rceil^{c'}$, and $j\le k/(\mu+\delta)$, so the same estimate excludes case~\ref{III}.  So $Y$ holds.

(c) Here $M=k\ge\ell$.  For Lemma~\ref{lem:instances}(b), case~\ref{III} would give $\Len_{\Sy}(\Con_{\Sy}(k-\ell))\le\mu j+5\ell$, while the lower bound is at least $(k-\ell)/\mu-\lceil\log(k+2)\rceil^{c'}$ and $\mu j\le\mu k/(\mu^2+\delta)$.  Since $k/\mu-\mu k/(\mu^2+\delta)=\delta k/(\mu(\mu^2+\delta))$ is linear in $k$, case~\ref{III} is excluded for $k\ge n_0$.
\end{proof}

The intuition is worth stating.  For $\CUPOD_k$ to catch $\DUPOC_j$ defecting, it must prove ``$\DUPOC_j$ finds no proof of length $\le j$ that I cooperate''.  But any such proof is, with a few extra lines, a proof that $\Sy$ has no inconsistency of length about $j$, and by Theorem~\ref{thm:lowerbound} such a proof has length at least about $j/(1+e^*)$.  A verifier with budget $k<j/(1+e^*)$ cannot afford it, whatever the agents' code.  Symmetrically, for $\DUPOC_j$ to verify $\CUPOD_k$'s cooperation it must prove ``$\CUPOD_k$ finds no proof of length $\le k$ that I defect'', which is a proof of $\Con_{\Sy}(k-\ell)$.  Bounded verification of another bounded verifier is never cheaper than bounded self-consistency.

\subsection{The richer agent sees through}

With an exponential advantage, the richer agent can verify the poorer agent's action by brute force.

\begin{theorem}[The richer agent sees through]\label{thm:rich}
There are constants $c_1,n_0$ such that for all $j,k\in\N$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $j\ge\max(n_0,2^{c_1k})$, then $\Out(\DUPOC_j,\CUPOD_k)=(\C,\C)$ and $\Out(\CUPOD_k,\CIMCIC_j)=(\C,\C)$;
\item if $k\ge\max(n_0,2^{c_1j})$, then $\Out(\DUPOC_j,\CUPOD_k)=(\D,\D)$ and $\Out(\CUPOD_k,\CIMCIC_j)=(\D,\D)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose $c_1\ge c_0+1$ so large that $2^{c_1m}\ge((1+e^*)^2+1)\,m$ for all $m\ge 1$, and let $n_0$ be at least the constant of Theorem~\ref{thm:poor} for $\delta=1$.

(a) By Theorem~\ref{thm:poor}(a), $\CUPOD_k$ cooperates against both opponents, so in either standoff of Lemma~\ref{lem:instances} the sentence $X$ is true, and by (i) so is $\neg\Bx{k}Y$.  By \ref{S6} (as $|Y|\le\ell_0(j,k)$), $\Len_{\Sy}(\neg\Bx{k}Y)\le 2^{c_0k}(k+\ell_0+2)^{c_0}$, so $\Len_{\Sy}(X)\le 2^{c_0k}(k+\ell_0+2)^{c_0}+2\ell_0$ and $\Len_{\Sy}(W\to X)\le 2^{c_0k}(k+\ell_0+2)^{c_0}+3\ell_0$.  Since $k\le(\log j)/c_1$ and $\ell_0=O(\log j)$, both bounds are at most $j^{c_0/c_1}(\log j)^{O(1)}\le j$ for $j\ge n_0$, after enlarging $n_0$ if necessary.  Hence $\DUPOC_j$ finds a proof of $X$ and $\CIMCIC_j$ finds a proof of $Z=(W\to X)$, and both cooperate.

(b) By Theorem~\ref{thm:poor}(b),(c), $\DUPOC_j$ and $\CIMCIC_j$ defect against $\CUPOD_k$, so in either standoff $Y$ is true, and by (ii) so is $\neg\Bx{j}Z$.  By \ref{S6} and (ii), $\Len_{\Sy}(Y)\le 2^{c_0j}(j+\ell_0+2)^{c_0}+2\ell_0\le k$ for $k\ge\max(n_0,2^{c_1j})$, by the same estimate.  Hence $\CUPOD_k$ finds a proof of $Y$ and defects.
\end{proof}

The proof shows more than the statement: once the poorer agent's action is fixed, the richer agent merely has to confirm it, and confirmation by exhaustive search costs $2^{O(\text{poorer budget})}$.  The next theorem replaces exhaustive search by a L\"obian argument.  Its engine is the following lemma, which formalizes the fact behind Lemma~\ref{lem:transfer}: a short refutation of $B$, together with a certificate of bounded consistency, is a proof that $B$ has no short proof.  Like Theorem~\ref{thm:pblt}, Lemma~\ref{lem:lobstep} is purely syntactic over $\PA+$~\ref{S2}--\ref{S4} and does not invoke \ref{S1}.

\begin{lemma}[L\"obian verification step]\label{lem:lobstep}
Let $\Sy$ extend $\PA$ and satisfy \ref{S2}--\ref{S4}, and suppose $\FU(u)$ holds with threshold $n_0$.  Let $A[\bar x],B[\bar x]$ be formulas and $b(\bar x)$ a term with $\Sy\vdash\forall\bar x\,(A[\bar x]\leftrightarrow\neg\Bx{b(\bar x)}B[\bar x])$.  Then there is $c_L$, depending on $\Sy$, $A$, $B$ and $b$, such that, writing $L:=\lceil\log(a+b(\bar x)+\Sigma\bar x+2)\rceil^{c_L}$ and $N:=a+b(\bar x)+L$,
\[
\Sy\vdash\forall\bar x\,\forall a\ \Big[\,N>n_0\ \wedge\ \Bx{a}\neg B[\bar x]\ \to\ \Bx{\,u(N)+\lceil e^*a\rceil+L}\,A[\bar x]\,\Big].
\]
\end{lemma}
\begin{proof}
Argue in $\Sy$ and assume $\Bx{a}\neg B[\bar x]$, witnessed by a proof $\rho$.  If also $\Bx{b(\bar x)}B[\bar x]$, witnessed by $\sigma$, then $\sigma$, $\rho$ and one elimination step form a proof of $\bot$ of length $\le N$.  Hence
\[
\Sy\vdash\forall\bar x\,\forall a\ \big[\Bx{a}\neg B[\bar x]\to\big(\Con_{\Sy}(N)\to\neg\Bx{b(\bar x)}B[\bar x]\big)\big],
\]
and with the hypothesis on $A$ we obtain the uniform theorem
\[
T:=\forall\bar x\,\forall a\,\big[\Bx{a}\neg B[\bar x]\to\big(\Con_{\Sy}(N)\to A[\bar x]\big)\big],
\]
whose instances at numerals have proofs of polylogarithmic length.  Here the instance must also evaluate the term $N$ to a numeral, to match the proof of $\Con_{\Sy}(N)$ supplied by $\FU(u)$.  Now combine three proofs by two applications of formalized modus ponens: the instance of $T$; a proof of $\Bx{a}\neg B[\bar x]$ of length $\lceil e^*a\rceil$ plus a logarithmic term, which exists by \ref{S4} and the assumption; and a proof of $\Con_{\Sy}(N)$ of length $\le u(N)$, which exists by $\FU(u)$ since $N>n_0$.  The result is a proof of $A[\bar x]$ of length $u(N)+\lceil e^*a\rceil$ plus polylogarithmic terms, absorbed by choosing $c_L$ large enough.
\end{proof}

\begin{theorem}[Verification from formalized consistency bounds]\label{thm:richpoly}
Suppose $\FU(u)$ holds, where $u$ is nondecreasing, computable in time polynomial in the bit-length of its argument, and provably nondecreasing in $\Sy$.  There are constants $c^*,n_0$ such that, writing $\pi(x):=\lceil\log(x+2)\rceil^{c^*}$, the following hold for all $j,k\in\N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $j\ge n_0$, $k\le j$ and $u(k+\pi(j))+\pi(j)\le j$, then $\Out(\DUPOC_j,\CUPOD_k)=(\C,\C)$ and $\Out(\CUPOD_k,\CIMCIC_j)=(\C,\C)$.
\item If $k\ge n_0$, $j\le k$ and $u(j+\pi(k))+\pi(k)\le k$, then $\Out(\DUPOC_j,\CUPOD_k)=(\D,\D)$.
\item If $k\ge n_0$, $j\le k$ and $u(\lceil(1+e^*)j\rceil+\pi(k))+\pi(k)\le k$, then $\Out(\CUPOD_k,\CIMCIC_j)=(\D,\D)$.
\end{enumerate}
In each case the richer agent's action is provable in $\Sy$.
\end{theorem}
\begin{proof}
Constants in this proof may depend on $u$.  Let $f(m):=\lceil\log(m+2)\rceil^2$, an internally logarithm-dominating budget, so that Theorem~\ref{thm:pblt} applies.  Write $X[j,k]$, $Y[j,k]$, $W[j,k]$, $Z[j,k]$ for the sentences of Lemma~\ref{lem:instances}.

\emph{Non-circular choice of $c^*$.}  Let $\tilde Q_a(j,k,z)$ be the three-variable predicate ``$k\le j\wedge z\le j\wedge u(k+z)+z\le j$'', and let $\tilde Q_b$, $\tilde Q_c$ be the analogous predicates for (b) and (c).  Because $k+z\le 2j$ (respectively $j+z\le 2k$ and $\lceil(1+e^*)j\rceil+z\le\lceil(2+e^*)k\rceil$), each predicate is decidable in time polynomial in the bit-length $O(\log(j+k+z+2))$ of its inputs.  By polynomial $\Sigma_1$-completeness there is a fixed exponent $c_Q$, completely independent of any exponent chosen below, such that true instances have proofs of length at most $\lceil\log(j+k+z+2)\rceil^{c_Q}$, provably in $\Sy$.  Let $c_L$ be the largest exponent given by Lemma~\ref{lem:lobstep} for the four instances used below, put $c^*:=\max(c_Q,c_L,2)+1$ and $\pi(x):=\lceil\log(x+2)\rceil^{c^*}$, and define $P_a(j,k):\equiv\tilde Q_a(j,k,\pi(j))$ (noting that $u(k+\pi(j))+\pi(j)\le j$ already implies $\pi(j)\le j$), and similarly $P_b$, $P_c$.  For fixed standard $c^*$, evaluating $\pi(x)$ operates on $O(\log\log(x+4))$-bit integers and has proof cost $(\log\log(x+4))^{O(1)}=o(\log x)$.  Thus discharging a true instance of $P_a(j,k)$ (where $k,\pi(j)\le j$) costs at most $\lceil\log(3j+2)\rceil^{c_Q}+\log(j+2)$ on a tail, and instantiating a length-$f(x)$ proof plus premise discharge yields proof length $a(x)=O((\log x)^{c^*-1})$, so $(e^*+1)a(x)+2\lceil\log(4x+2)\rceil^{c_L}\le\pi(x)$ for all large $x$.

(a), \DUPOC.  Let $p[j]:=\forall k\,\big(P_a(j,k)\to\corner{\DUPOC_j(\src{\CUPOD_k})=\C}\big)$.  Argue in $\Sy$: fix $j$, assume $\Bx{f(j)}p[j]$, and let $k$ satisfy $P_a(j,k)$, so that $k\le j$.  Instantiate the assumed proof at $k$ and discharge the premise $P_a(j,k)$ by its short proof.  With \ref{S5} this gives $\Bx{a(j)}\neg Y[j,k]$.  Lemma~\ref{lem:lobstep} with $A=X$, $B=Y$, $b=k$ (condition~(i) of Lemma~\ref{lem:instances}(a)) gives $\Bx{m}X[j,k]$ with
\[
m=u(N)+\lceil e^*a(j)\rceil+L,\qquad N=a(j)+k+L,\qquad L\le\lceil\log(4j+2)\rceil^{c_L}.
\]
There is a threshold $j_1$ such that $\Sy$ proves, for all $j>j_1$ and $k\le j$, that $N\le k+\pi(j)$, that $\lceil e^*a(j)\rceil+L\le\pi(j)$, and that $N$ exceeds the threshold of $\FU(u)$; these are inequalities between explicit terms.  As $u$ is provably nondecreasing, $m\le u(k+\pi(j))+\pi(j)\le j$.  Hence $\Bx{j}X[j,k]$, and $\DUPOC_j$ cooperates with $\CUPOD_k$ by (ii).  As $k$ was arbitrary, $p[j]$ follows.  Thus $\Sy\vdash\forall j>j_1\,(\Bx{f(j)}p[j]\to p[j])$, and PBLT gives $\Sy\vdash\forall j>j_2\,p[j]$.  Take $n_0>j_2$.  For $j\ge n_0$ and $k$ with $P_a(j,k)$, $\DUPOC_j$ cooperates, so $Y$ is false.  By \ref{S1}, $\CUPOD_k$ finds no proof of $Y$, and it cooperates.

(a), \CIMCIC.  Let $p'[j]:=\forall k\,(P_a(j,k)\to W[j,k])$.  Assuming $\Bx{f(j)}p'[j]$, instantiation and \ref{S5} give $\Bx{a(j)}\neg Y[j,k]$.  Lemma~\ref{lem:lobstep} with $A=X$, $B=Y$, $b=k$ gives a proof of $X$, and the tautology $X\to(W\to X)$ turns it into a proof of $Z=(W\to X)$ with $O(\log j)$ extra overhead, fitting inside $j$ for $j>j_1$.  So $\CIMCIC_j$ cooperates by (ii), which is $W[j,k]$.  PBLT and \ref{S1} conclude as before.

(b).  Let $q[k]:=\forall j\,\big(P_b(j,k)\to\corner{\CUPOD_k(\src{\DUPOC_j})=\D}\big)$; by \ref{S5} the consequent is equivalent to $\neg X[j,k]$.  Assuming $\Bx{f(k)}q[k]$ and $P_b(j,k)$, we get $\Bx{a(k)}\neg X[j,k]$.  Lemma~\ref{lem:lobstep} with $A=Y$, $B=X$, $b=j$ (condition~(ii) with $Z=X$) gives $\Bx{m}Y[j,k]$ with $m\le u(j+\pi(k))+\pi(k)\le k$ for $k>k_1$.  So $\CUPOD_k$ defects by (i), and $q[k]$ follows.  PBLT gives $\Sy\vdash\forall k>k_2\,q[k]$.  Then $X$ is false, $\DUPOC_j$ finds no proof of it, and $\DUPOC_j$ defects.

(c).  Let $r[k]:=\forall j\,(P_c(j,k)\to\neg X[j,k])$ for the standoff of Lemma~\ref{lem:instances}(b).  Argue in $\Sy$ with $\Bx{a}\neg X$, witnessed by $\rho$, where $a=a(k)$.  If $\Bx{j}Z$, witnessed by $\sigma$, then \ref{S4} and (ii) give a proof of $W$ of length $e^*j+O(\ell)$.  Meanwhile $\sigma$ and $\rho$ give a proof of $\neg W$ of length $j+a+O(\ell)$, because $Z=(W\to X)$.  Together they form a proof of $\bot$ of length at most $N':=\lceil(1+e^*)j\rceil+a+3\ell$.  Hence $\Bx{a}\neg X\to(\Con_{\Sy}(N')\to Y)$.  The rest of the proof of Lemma~\ref{lem:lobstep} now gives a proof of $Y$ of length $u(N')+\lceil e^*a\rceil+L\le u(\lceil(1+e^*)j\rceil+\pi(k))+\pi(k)\le k$ for $k>k_1$.  So $\CUPOD_k$ defects and $r[k]$ follows, and PBLT applies.  Finally $\CIMCIC_j$ defects by \ref{S1}.
\end{proof}

\begin{corollary}[Polynomial and linear formalized bounds]\label{cor:richbounds}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $\FU(u)$ holds for a polynomial $u(n)=A(n+1)^d$ with integers $A,d\ge 1$.  There exist constants $c_u>0$ and $n_0$ such that if $j\ge n_0$ and $k\le c_uj^{1/d}$, then
\[
\Out(\DUPOC_j,\CUPOD_k)=\Out(\CUPOD_k,\CIMCIC_j)=(\C,\C).
\]
If $k\ge n_0$ and $j\le c_uk^{1/d}$, then both outcomes equal $(\D,\D)$.
\item Suppose $\FU(u)$ holds with $u(n)=\lfloor\lambda n\rfloor+r(n)$, where $\lambda\ge 0$ is rational and $r(n)=o(n)$ is nondecreasing and polynomial-time computable, and $\Sy$ proves that $u$ is nondecreasing.  Then for every $\delta>0$ there is $n_0$ such that for all budgets with $\max(j,k)\ge n_0$:
\begin{itemize}
\item $\Out(\DUPOC_j,\CUPOD_k)=\Out(\CUPOD_k,\CIMCIC_j)=(\C,\C)$ if $k\le j$ and $j\ge(\lambda+\delta)k$;
\item $\Out(\DUPOC_j,\CUPOD_k)=(\D,\D)$ if $j\le k$ and $k\ge(\lambda+\delta)j$;
\item $\Out(\CUPOD_k,\CIMCIC_j)=(\D,\D)$ if $j\le k$ and $k\ge(\lambda(1+e^*)+\delta)j$.
\end{itemize}
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Let $c_u:=\min\big(1,(2A(2+e^*)^d)^{-1/d}\big)$, and take $n_0$ so large that $\pi(x)+2\le c_ux^{1/d}$ and $\pi(x)\le x/2$ for $x\ge n_0$.  If $j\ge n_0$ and $k\le c_uj^{1/d}$, then $k+\pi(j)+1\le 2c_uj^{1/d}$, so $u(k+\pi(j))+\pi(j)\le A2^dc_u^dj+\pi(j)\le j$, and Theorem~\ref{thm:richpoly}(a) applies.  If $k\ge n_0$ and $j\le c_uk^{1/d}$, then $\lceil(1+e^*)j\rceil+\pi(k)+1\le(2+e^*)c_uk^{1/d}$, so parts (b) and (c) of Theorem~\ref{thm:richpoly} apply by the same computation.  (ii) For $k\le j$ and $j\ge(\lambda+\delta)k$ we have
\[
u(k+\pi(j))+\pi(j)\ \le\ \lambda k+(\lambda+1)\pi(j)+r(2j)\ \le\ j-\frac{\delta j}{\lambda+\delta}+(\lambda+1)\pi(j)+r(2j)\ \le\ j
\]
for large $j$ since $r(n)=o(n)$; the other two cases follow identically from Theorem~\ref{thm:richpoly}(b),(c).
\end{proof}

Part (ii) can hold only with $\lambda\ge 1$: if $\lambda<1$, then at $j=k$ parts (a) and (b) of Theorem~\ref{thm:richpoly} would both apply for large $k$, giving both $(\C,\C)$ and $(\D,\D)$ (Remark~\ref{rem:barrier}).  For $\lambda\ge 1$ the $(\C,\C)$ and $(\D,\D)$ regions are disjoint.

\subsection{A L\"obian barrier at equal budgets}

Theorems~\ref{thm:rich} and~\ref{thm:richpoly} force non-default outcomes by letting the richer agent verify the poorer one.  Could a sufficiently efficient calculus let this happen at equal budgets?  The answer is no (Figure~\ref{fig:barrier}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,font=\scriptsize,
  box/.style={rounded corners=2.5pt,inner xsep=5pt,inner ysep=4pt,align=center,minimum height=0.88cm}]
\node[anchor=west,font=\footnotesize\bfseries] at (0,2.65)
  {(a) Classical diagonalization (Theorem~\ref{thm:lowerbound}: $\kap\ge 1/(1+e^*)$)};
\node[box,fill=cSlate!8,draw=cSlate!65] (F1) at (1.45,1.90)
  {Proof $\pi$ of $\theta[n]$\\[-1pt] length $\le n$};
\node[font=\small\bfseries] (FP) [right=0.14cm of F1] {$+$};
\node[box,fill=cDef!11,draw=cDef!70] (F2) [right=0.14cm of FP]
  {\ref{S4} certificate of $\Bx{n}\theta[n]\to\neg\theta[n]$\\[-1pt] \textbf{certifies long proof:} $\le e^*n+O(\log n)$};
\node[box,fill=black!6,draw=black!50] (F3) [right=0.55cm of F2]
  {Contradiction at $(1+e^*)n+\mathrm{polylog}$\\[-1pt] $\Longrightarrow$ \textbf{loses factor $1+e^*$}};
\draw[->,thick] (F2.east) -- (F3.west);

\node[anchor=west,font=\footnotesize\bfseries] at (0,0.80)
  {(b) L\"obian barrier via PBLT (Theorem~\ref{thm:barrier}: $\kapf\ge 1$, needs only $\Con(\Sy)$)};
\node[box,fill=cCoop!12,draw=cCoop!70] (B1) at (1.45,0.05)
  {PBLT premise $\Bx{f(k)}\neg\theta[k]$\\[-1pt] \textbf{tiny proof:} $e^*(\log k)^2$};
\node[font=\small\bfseries] (BP) [right=0.14cm of B1] {$+$};
\node[box,fill=cBand!15,draw=cBand!80!black] (B2) [right=0.14cm of BP]
  {$\FU(u)$ certificate of $\Con_{\Sy}(k+\mathrm{polylog})$\\[-1pt] length $u(k+\mathrm{polylog})$};
\node[box,fill=black!6,draw=black!50] (B3) [right=0.55cm of B2]
  {$\Bx{k}\theta[k]\to\neg\theta[k]$ if $u(n)\le n-\mathrm{polylog}$\\[-1pt] $\Longrightarrow$ \textbf{zero multiplicative loss}};
\draw[->,thick] (B2.east) -- (B3.west);
\end{tikzpicture}
\caption{Comparison of proof-certification architectures in Theorems~\ref{thm:lowerbound} and~\ref{thm:barrier}.  Friedman's argument applies \ref{S4} to a proof of length $n$ and loses the factor $1+e^*$; Theorem~\ref{thm:barrier} applies \ref{S4} only to PBLT's polylogarithmic hypothesis $f(k)=\lceil\log(k+2)\rceil^2$, eliminating the multiplicative loss while requiring only the consistency of $\Sy$.}
\label{fig:barrier}
\end{figure}

\begin{theorem}[No formalized compression below $n$]\label{thm:barrier}
Let $\Sy$ extend $\PA$, be consistent, and satisfy \ref{S2}--\ref{S4} (soundness \ref{S1} is not assumed).  There is a constant $C_{\Sy}$ such that, for no $n_0$, $\Sy$ proves either of the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\forall n>n_0\ \Bx{\lfloor\lambda n\rfloor}\Con_{\Sy}(n)$, for a rational $\lambda<1$.
\item $\forall n>n_0\ \Bx{u(n)}\Con_{\Sy}(n)$, where $u(n):=\max\big(0,\,n-\lceil\log(n+2)\rceil^{C_{\Sy}}\big)$.
\end{enumerate}
Consequently $\kapf\ge 1$.
\end{theorem}
\begin{proof}
Suppose $\FU(u)$ holds, with threshold $n_0$, for $u(n)=\lfloor\lambda n\rfloor$ as in (a) or for $u$ as in (b).  Let $\theta$ be Friedman's sentence \eqref{eq:theta}, and let $f(k):=\lceil\log(k+2)\rceil^2$.  Neither Theorem~\ref{thm:pblt} nor Lemma~\ref{lem:lobstep} uses \ref{S1}.

\emph{Claim: for some $k_1$, $\Sy\vdash\forall k>k_1\,\big(\Bx{f(k)}\neg\theta[k]\to\neg\theta[k]\big)$.}  Argue in $\Sy$ and assume $\Bx{f(k)}\neg\theta[k]$.  By \eqref{eq:theta}, Lemma~\ref{lem:lobstep} applies with $A=B=\theta$ and $b(k)=k$.  With $a=f(k)$ it gives $\Bx{m}\theta[k]$, where
\[
m=u(N)+\lceil e^*f(k)\rceil+L,\qquad N=k+f(k)+L,\qquad L=\lceil\log(f(k)+2k+2)\rceil^{c_L}.
\]
In case (a), $m\le\lambda\big(k+f(k)+L\big)+\lceil e^*f(k)\rceil+L\le k$ for $k>k_1$, since $\lambda<1$ and $f(k)+L$ is polylogarithmic in $k$.  In case (b) we take $C_{\Sy}:=\max(c_L,2)+1$, where $c_L$ is the exponent of Lemma~\ref{lem:lobstep} for this instance; it depends only on $\Sy$.  Then $m\le k+\lceil(1+e^*)f(k)\rceil+2L-\lceil\log(N+2)\rceil^{C_{\Sy}}\le k$ for $k>k_1$, since $N\ge k$.  In both cases $m\le k$ is an inequality between explicit terms, proved by $\Sy$ for all $k>k_1$.  So $\Bx{k}\theta[k]$, and by \eqref{eq:theta}, $\neg\theta[k]$.  This proves the claim.

By Theorem~\ref{thm:pblt} there is $k_2$ with $\Sy\vdash\forall k>k_2\,\neg\theta[k]$.  Fix $k>k_2$.  By \eqref{eq:theta}, $\Sy\vdash\Bx{k}\theta[k]$.  This is a bounded ($\Delta_0$) sentence, so if it were false in $\N$, $\PA\subseteq\Sy$ would prove its negation and $\Sy$ would be inconsistent.  Hence it is true in $\N$, and $\theta[k]$ has an $\Sy$-proof.  Together with $\Sy\vdash\neg\theta[k]$ this makes $\Sy$ inconsistent, a contradiction (\codeid{BoundedTheory.lobian_barrier_only_consistency}).  Consequently no rational $\lambda<1$ belongs to the set defining $\kapf$, so $\kapf\ge 1$.
\end{proof}

\begin{remark}[The game reading, a general form, and robustness]\label{rem:barrier}
Three comments on Theorem~\ref{thm:barrier}.
\begin{enumerate}[label=(\arabic*)]
\item The proof applies PBLT once, to Friedman's sentence, and uses only the consistency of $\Sy$.  The game gives a second proof, which is how the theorem was found.  Let $X[k]$ and $Y[k]$ be the sentences of Lemma~\ref{lem:instances}(a) for equal budgets $j=k$.  Uniformly in $k$, $\Sy$ proves $X[k]\leftrightarrow\neg\Bx{k}Y[k]$ and $Y[k]\leftrightarrow\neg\Bx{k}X[k]$.  Running the claim above on $(X,Y)$ and $(Y,X)$ gives $\Sy\vdash\neg Y[k]$ and $\Sy\vdash\neg X[k]$ for large $k$: $\Sy$ would prove that $\DUPOC_k$ cooperates and $\CUPOD_k$ defects, that is, that \DUPOC{} is exploited, contradicting $\Con(\Sy)$ since $\neg Y[k]$ is equivalent to the bounded sentence $\Bx{k}X[k]$.
\item The diagonal case of Theorem~\ref{thm:richpoly} also gives a general form.  Suppose $\FU(u)$ holds for a polynomial-time $u$ that $\Sy$ proves nondecreasing, and let $\pi$ be as in that theorem.  For every large $k$, the inequality $u(k+\pi(k))+\pi(k)\le k$ fails, since otherwise $(k,k)$ would lie in both the $(\C,\C)$ region of part (a) and the $(\D,\D)$ region of part (b).  As $u$ is nondecreasing, $u(n)\ge n-3\pi(n)$ for all large $n$.
\item The proof uses \ref{S4} only inside PBLT and in Lemma~\ref{lem:lobstep} with polylogarithmic argument $a=f(k)$.  For a polynomial expansion function $\mathcal{E}(m)=Am^d$, taking $f(k):=\lceil\log(k+2)\rceil^{d+1}$ satisfies the repaired PBLT hypothesis (Remark~\ref{rem:pblt}) while keeping $\mathcal{E}(f(k))$ polylogarithmic.  Thus part~(a) holds verbatim under polynomial expansion, and part~(b) with a larger constant, whereas Theorem~\ref{thm:lowerbound} degrades to $n^{\varepsilon}$.
\end{enumerate}
\end{remark}

\subsection{Summary of the phase diagram}

Table~\ref{tab:phase} collects the results of this section for $\DUPOC_j$ against $\CUPOD_k$; Figure~\ref{fig:phase}(a) draws them schematically.  The analogue for $\CIMCIC_j$ replaces $(1+e^*+\delta)j$ by $((1+e^*)^2+\delta)j$ (Theorem~\ref{thm:poor}(c)), $(\lambda+\delta)j$ by $(\lambda(1+e^*)+\delta)j$ (Corollary~\ref{cor:richbounds}(ii)), and $\kap>1$ on the diagonal by $\kap>1+e^*$ (Corollary~\ref{cor:op5}).

\begin{table}[t]
\centering
\begin{tabular}{llccl}
\toprule
Budgets (all large) & Hypothesis & $\DUPOC_j$ & $\CUPOD_k$ & Source\\
\midrule
$j\ge 2^{c_1k}$ & none & $\C$ & $\C$ & Thm.~\ref{thm:rich}(a)\\
$j\ge (k/c_u)^{d}$ & $\FU(\text{poly, degree }d)$ & $\C$ & $\C$ & Cor.~\ref{cor:richbounds}(i)\\
$j\ge(\lambda+\delta)k$ & $\FU(\lambda n+o(n))$ & $\C$ & $\C$ & Cor.~\ref{cor:richbounds}(ii)\\
$j\ge(1+e^*+\delta)k$ & none & ? & $\C$ & Thm.~\ref{thm:poor}(a)\\
$k/\lambda\lesssim j\lesssim\lambda k$ & $\kap>\lambda>1$ & $\D$ & $\C$ & Cor.~\ref{cor:op3}\\
$k\ge(1+e^*+\delta)j$ & none & $\D$ & ? & Thm.~\ref{thm:poor}(b)\\
$k\ge(\lambda+\delta)j$ & $\FU(\lambda n+o(n))$ & $\D$ & $\D$ & Cor.~\ref{cor:richbounds}(ii)\\
$k\ge (j/c_u)^{d}$ & $\FU(\text{poly, degree }d)$ & $\D$ & $\D$ & Cor.~\ref{cor:richbounds}(i)\\
$k\ge 2^{c_1j}$ & none & $\D$ & $\D$ & Thm.~\ref{thm:rich}(b)\\
\bottomrule
\end{tabular}
\caption{The outcome of $\DUPOC_j$ against $\CUPOD_k$ for large budgets.  At every budget pair the outcome is one of $(\D,\C)$, $(\D,\D)$, $(\C,\C)$ (Theorem~\ref{thm:standoff}); a question mark means the action is not determined by our results.  In the fifth row, $\lesssim$ hides polylogarithmic terms (Corollary~\ref{cor:op3}).  A bound $\FU(\lambda n+o(n))$ is possible only with $\lambda\ge 1$ (Theorem~\ref{thm:barrier}), so its two rows never reach $j=k$.}
\label{tab:phase}
\end{table}

\section{Graded budgets in multi-search agents: Open Problems 9 and 10}\label{sec:graded}

In a two-player standoff, one player's search asks whether the other's search fails.  The same logical dependency arises \emph{within a single agent} whenever an agent performs multiple searches---either to screen out unconditional cooperators (CDR's Open Problem~9) or to step down a ladder of fallback actions (CDR's Open Problem~10).  We show that uniform budgets hit the $\kap>1$ consistency barrier, whereas assuming a formalized consistency upper bound $\FU(u)$ and grading the internal budgets within the \emph{same} theory $\Sy$ resolves both open problems conditionally on $\FU(u)$.

\subsection{Bounded \textsf{PrudentBot} (Open Problem 9)}\label{sec:prudent}

In the unbounded modal setting, B\'ar\'asz et al.\ \cite{Barasz14} introduced \textsf{PrudentBot} to remedy \textsf{FairBot}'s compliance with $\CB$: it cooperates with an opponent $Q$ iff it proves that $Q$ cooperates with it \emph{and} proves that $Q$ defects against $\DB$.  Why could B\'ar\'asz et al.\ not define \textsf{PrudentBot} using $\Box$ ($\Sy$-provability) for both clauses?  In Table~\ref{tab:normalforms}, $\DUPOC$'s cooperation against $\DB$ is $\Box\bot$, so ``$\DUPOC$ defects against $\DB$'' is $\Dia\top\equiv\Con(\Sy)$, which $\Sy$ cannot prove ($\Box\Dia\top\leftrightarrow\Box\bot$).  Even more tellingly, if one replaces \emph{both} occurrences of $\Box$ by $\Box_1\varphi:\equiv\Box(\Dia\top\to\varphi)$ (provability in $\Sy+\Con(\Sy)$), the resulting agent cooperates with $\DUPOC$ but \emph{defects against itself}: against $\DB$ it defects only at worlds $m\ge 2$ ($\neg\Box^2\bot$), which $\Box_1$ cannot prove!  What succeeds in the modal setting is \emph{splitting the levels}: $\Box$ for reciprocity and $\Box_1$ for the $\DB$-audit (\codeid{eval_prudentbot} in \codeid{gl_agents.py}).

One could imitate $(\Box,\Box_1)$ in the bounded setting by equipping the second search with a genuinely stronger theory $\Sy'\supseteq\Sy+\Con(\Sy)$, which proves $\Con_{\Sy}(n)$ in length $O(\log(n+2))$ \cite{EhrenfeuchtMycielski71,Pudlak17}.  Remarkably, no stronger theory is needed: splitting the \emph{budgets} inside $\Sy$ itself suffices, and when $\kap>1$ it is also necessary.  For budgets $k,j\in\N$, define the single-theory, two-budget \textsf{PrudentBot}
\[\begin{aligned}
\PB_{k,j}(\sigma)=\C \ \Longleftrightarrow\ \,&
\texttt{proof\_search}\big(k,\sigma,\corner{\texttt{opp}(\src{\PB_{k,j}})=\C}\big)\\
&\wedge\ \texttt{proof\_search}\big(j,\sigma,\corner{\texttt{opp}(\src{\DB})=\D}\big),
\end{aligned}\]
returning $\D$ otherwise, and write $\PB_k:=\PB_{k,k}$ for the single-budget version.

\begin{proposition}[Single-budget \textsf{PrudentBot} barrier]\label{prop:pb-single}
For all $k,j\in\N$: $\PB_{k,j}$ is unexploitable ($\Out(\PB_{k,j},Q)\ne(\C,\D)$ for every $Q$), exploits $\CB$ ($\Out(\PB_{k,j},\CB)=(\D,\C)$), and defects against $\DB$ ($\Out(\PB_{k,j},\DB)=(\D,\D)$).  At equal internal budgets $j=k\ge\ell(k)$, however, if $\PB_k(\src{Q_k})=\C$ for any $Q_k\in\{\DUPOC_k,\CIMCIC_k,\PB_k\}$, then
\[
\Len_{\Sy}\big(\Con_{\Sy}(k-\ell(k))\big)\ \le\ k+\ell(k).
\]
In particular, if $\kap>1$, then for all sufficiently large $k$,
\[
\Out(\PB_k,\DUPOC_k)=\Out(\PB_k,\CIMCIC_k)=\Out(\PB_k,\PB_k)=(\D,\D).
\]
\end{proposition}
\begin{proof}
If $\PB_{k,j}(\src Q)=\C$, its first search found an $\Sy$-proof of $\corner{Q(\src{\PB_{k,j}})=\C}$, which holds in $\N$ by \ref{S1}; this gives unexploitability and $(\D,\D)$ against $\DB$.  When $Q=\CB$, $\corner{\CB(\src{\DB})=\D}$ is false in $\N$, so by \ref{S1} the second search fails for every $j$, giving $\Out(\PB_{k,j},\CB)=(\D,\C)$ (\codeid{BoundedTheory.split_budget_pb_properties}).

Now suppose $j=k\ge\ell(k)$ and $Q_k\in\{\DUPOC_k,\CIMCIC_k,\PB_k\}$.  For $Q_k=\PB_k$ facing $\DB$, the second search target $\corner{\DB(\src{\DB})=\D}$ has a proof of constant length $\le\ell_0(k)\le k$, so $\PB_k(\src{\DB})=\C$ holds whenever its first search $\Bx{k}\corner{\DB(\src{\PB_k})=\C}$ succeeds.  Thus for all three choices of $Q_k$, $\Sy\vdash\corner{Q_k(\src{\DB})=\D}\to\neg\Bx{k}\psi_k$ with proof length $\le\ell_0(k)$, where $\psi_k$ is $Q_k$'s first-search sentence against $\DB$.  As in Lemma~\ref{lem:transfer}, ex falso yields $\Sy\vdash\corner{Q_k(\src{\DB})=\D}\to\Con_{\Sy}(k-\ell(k))$ with proof length $\le\ell(k)$.  If $\PB_k(\src{Q_k})=\C$, its second search furnishes a proof of $\corner{Q_k(\src{\DB})=\D}$ of length $\le k$, whence $\Len_{\Sy}(\Con_{\Sy}(k-\ell(k)))\le k+\ell(k)$ (\codeid{BoundedTheory.single_budget_pb_barrier}).  When $\kap>1$ this inequality fails for all large $k$, so $\PB_k$ defects, and $Q_k$ defects by unexploitability (in exact agreement with the negative-hinge row of single-budget $\textsf{PrudentBot}(k)$ in \cite[Appendix~B.3, Table~6]{DuclauxFull26}).
\end{proof}

\begin{theorem}[Split-budget \textsf{PrudentBot} under $\FU(u)$; Open Problem 9]\label{thm:pb-split}
Suppose $\FU(u)$ holds, with $u$ as in Theorem~\ref{thm:richpoly}.  There are constants $c^*,n_0$ such that, writing $\pi(x):=\lceil\log(x+2)\rceil^{c^*}$, for all $j\ge n_0$ and all $k$ satisfying $\pi(j)\le k\le j$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $u(k+\pi(j))+\pi(j)\le j$, then $\Out(\PB_{k,j},\PB_{k,j})=(\C,\C)$ and $\Out(\PB_{k,j},\DUPOC_k)=(\C,\C)$;
\item if $u(\lceil(1+e^*)k\rceil+\pi(j))+\pi(j)\le j$, then $\Out(\PB_{k,j},\CIMCIC_k)=(\C,\C)$,
\end{enumerate}
with every cooperative action provable in $\Sy$.  Furthermore, if $j=j(k)$ is a polynomial term in $k$ satisfying \textup{(a)} and \textup{(b)} (for instance $j(k):=\lceil(k/c_u)^d\rceil$ when $u(n)=A(n+1)^d$), then for all sufficiently large $k$, $\Out(\PB_{k,j(k)},\DIMCID_k)=(\D,\D)$, and if $\kap>1$ then $\Out(\PB_{k,j(k)},\CUPOD_k)=(\D,\C)$.
\end{theorem}
\begin{proof}
Define the polynomial-time three-variable predicate $\tilde Q_{\mathrm{PB}}(j,k,z)$ by ``$z\le k\wedge k\le j\wedge u(k+z)+z\le j$'', fix $c^*:=\max(c_Q,c_L,2)+1$ non-circularly exactly as in Theorem~\ref{thm:richpoly}, set $P_{\mathrm{PB}}(j,k):\equiv\tilde Q_{\mathrm{PB}}(j,k,\pi(j))$, and take $f(j):=\lceil\log(j+2)\rceil^2$.

For self-play in (a), set $q[j]:=\forall k\,\big(P_{\mathrm{PB}}(j,k)\to\corner{\PB_{k,j}(\src{\PB_{k,j}})=\C}\big)$.  Inside $\Sy$, assume $\Bx{f(j)}q[j]$ and let $k$ satisfy $P_{\mathrm{PB}}(j,k)$.  Instantiating at $k$ and discharging $P_{\mathrm{PB}}(j,k)$ gives an $\Sy$-proof of $\corner{\PB_{k,j}(\src{\PB_{k,j}})=\C}$ of length $a(j)=O((\log j)^{c^*-1})\le\pi(j)\le k$ for $j>j_1$, so $\PB_{k,j}$'s first search (budget $k$) succeeds.  For its second search (budget $j$), $\Sy$ proves $\neg\corner{\DB(\src{\PB_{k,j}})=\C}$ in length $O(\log j)$, and by definition of $\PB_{k,j}$ and \ref{S5}, $\neg\Bx{k}\corner{\DB(\src{\PB_{k,j}})=\C}\to\corner{\PB_{k,j}(\src{\DB})=\D}$.  Notice that refuting $\PB_{k,j}$'s cooperation with $\DB$ only needs to refute its \emph{first} search of budget $k$, not its second search of budget $j$.  Applying Lemma~\ref{lem:lobstep} with $b=k$ and $a=O(\log j)$ yields a proof of $\corner{\PB_{k,j}(\src{\DB})=\D}$ of length $\le u(k+\pi(j))+\pi(j)\le j$ for $j>j_1$.  Hence both searches succeed, establishing $q[j]$.  Theorem~\ref{thm:pblt} gives $\Sy\vdash\forall j>j_2\,q[j]$, and \ref{S1} gives $(\C,\C)$.

For $\DUPOC_k$ in (a), apply Theorem~\ref{thm:pblt} to
\[
p[j]:=\forall k\,\Big(P_{\mathrm{PB}}(j,k)\to\corner{\PB_{k,j}(\src{\DUPOC_k})=\C}\wedge\corner{\DUPOC_k(\src{\PB_{k,j}})=\C}\Big).
\]
Assuming $\Bx{f(j)}p[j]$ and $P_{\mathrm{PB}}(j,k)$, projecting the two conjuncts yields proofs of both outcome sentences of length $a(j)\le\pi(j)\le k$, satisfying $\DUPOC_k$'s search and $\PB_{k,j}$'s first search, while Lemma~\ref{lem:lobstep} proves $\corner{\DUPOC_k(\src{\DB})=\D}$ in length $\le u(k+\pi(j))+\pi(j)\le j$, satisfying $\PB_{k,j}$'s second search.  Part~(b) is identical except that certifying $\corner{\CIMCIC_k(\src{\DB})=\D}$ uses the contradiction length $\lceil(1+e^*)k\rceil+O(\log j)$ of Theorem~\ref{thm:richpoly}(c).

Finally, when $j(k)$ is a polynomial term in $k$, $\log j(k)=O(\log k)$ and $\PB_{k,j(k)}$ is $k$-parametric.  Against $\DIMCID_k$, Theorem~\ref{thm:dimcid-bounded} and unexploitability give $(\D,\D)$.  Against $\CUPOD_k$, the sentence $\corner{\CUPOD_k(\src{\DB})=\D}$ has a direct proof of length $O(\log k)\le j(k)$ (Theorem~\ref{thm:bounded}(a)), so $\PB_{k,j(k)}$'s second search always succeeds on a tail; the pairing $(\PB_{k,j(k)},\allowbreak\CUPOD_k)$ therefore forms a standoff $(X,Y;X)$ with budgets $(k,k)$, resolving to $(\D,\C)$ for large $k$ when $\kap>1$ by Corollary~\ref{cor:op3}.
\end{proof}

\subsection{Three-action ladders and \textsf{CDEBot} (Open Problem 10)}\label{sec:cde}

In CDR's three-action extension $\{\C,\D,\E\}$ (cooperate, defect, encroach), $\DUPOC_k$ returns $\C$ or $\D$ as before, while $\EUPOD_k$ (``encroach unless proof of defection'') is defined by
\[
\EUPOD_k(\sigma)=\D \ \Longleftrightarrow\ \texttt{proof\_search}\big(k,\sigma,\corner{\texttt{opp}(\src{\EUPOD_k})=\D}\big),
\]
returning $\E$ otherwise.  CDR's Open Problem~10 asks for a bounded version of \textsf{CDEBot} that achieves $(\C,\C)$ with $\DUPOC_k$ and $(\D,\D)$ with $\EUPOD_k$.  For rung budgets $(k_1,k_2)$, define the two-rung ladder $\CDE_{k_1,k_2}(\sigma)$:
\begin{enumerate}[label=\arabic*.]
\item if $\texttt{proof\_search}\big(k_1,\sigma,\corner{\texttt{opp}(\src{\CDE_{k_1,k_2}})=\C}\big)$, return $\C$;
\item else if $\texttt{proof\_search}\big(k_2,\sigma,\corner{\texttt{opp}(\src{\CDE_{k_1,k_2}})=\D}\big)$, return $\D$;
\item else return $\E$.
\end{enumerate}

We first examine the unbounded modal idealization.  In three-action $\GL$, an agent is specified by two modalized formulas $(\varphi_{\C},\varphi_{\D})$ with $\GL\vdash\neg(\varphi_{\C}\wedge\varphi_{\D})$, representing actions $\C$ and $\D$, with $\E$ corresponding to $\neg\varphi_{\C}\wedge\neg\varphi_{\D}$.  Modal $\CDE$ has $(a_{\C},a_{\D})\leftrightarrow(\Box b_{\C},\,\neg\Box b_{\C}\wedge\Box b_{\D})$, and modal $\EUPOD$ has $(b_{\C},b_{\D})\leftrightarrow(\bot,\,\Box a_{\D})$.

\begin{proposition}[Unbounded modal collapse against \EUPOD]\label{prop:cde-modal}
In $\GL$, modal $\CDE$ achieves $(\C,\C)$ with $\DUPOC$ and with itself, but against modal $\EUPOD$ its unique fixed point is
\[
a_{\C}\equiv\Box\bot,\qquad a_{\D}\equiv\Dia\top\wedge\Box^2\bot,\qquad b_{\C}\equiv\bot,\qquad b_{\D}\equiv\Box\bot,
\]
whose outcome in $\N$ is $\Out(\CDE,\EUPOD)=(\E,\E)$.  More generally, on $(\omega,\succ)$, against \emph{every} three-action modal agent whose $\C$-indicator holds at world~$0$ ($a_{\C}(0)=\top$), unmodified modal $\EUPOD$ encroaches ($b_{\D}(m)=\bot$) at every consistent world $m\ge 1$.
\end{proposition}
\begin{proof}
Self-play and pairing with $\DUPOC$ have $a_{\C}\leftrightarrow\Box b_{\C}$ and $b_{\C}\leftrightarrow\Box a_{\C}$, solved by $a_{\C}=b_{\C}=\top$.  Against $\EUPOD$, suppose any opponent satisfies $a_{\C}(0)=\top$ and $\neg(a_{\C}\wedge a_{\D})$ at every world.  Then $a_{\D}(0)=\bot$, so for every $m\ge 1$ the evaluation of $b_{\D}(m)=(\forall n<m,\,a_{\D}(n))$ inspects $n=0$ and returns $\bot$ (\codeid{ModalGL.modal_eupod_always_encroaches}).  For modal $\CDE$, $a_{\C}\leftrightarrow\Box\bot$ holds at world~$0$; substituting $b_{\D}=\Box\bot$ into $\neg\Box\bot\wedge\Box b_{\D}$ yields $a_{\D}=\Dia\top\wedge\Box^2\bot$ (modal depth~$2$, holding solely at world~$1$), and $\Box(\Dia\top\wedge\Box^2\bot)\leftrightarrow\Box\Dia\top\wedge\Box^3\bot\leftrightarrow\Box\bot=b_{\D}$ by \eqref{eq:glfacts}.  In $\N$, every $\Box^n\bot$ is false, so $a_{\C},a_{\D},b_{\C},b_{\D}$ are all false and the outcome is $(\E,\E)$.
\end{proof}

\begin{proposition}[Equal-rung barrier]\label{prop:cde-equal}
For every $k\in\N$, $\Out(\CDE_{k,k},\EUPOD_k)\in\{(\D,\D),(\E,\E)\}$.  If $k\ge\ell(k)$ and $\Out(\CDE_{k,k},\EUPOD_k)=(\D,\D)$, then
\[
\Len_{\Sy}\big(\Con_{\Sy}(k-\ell(k))\big)\ \le\ k+\ell(k).
\]
In particular, if $\kap>1$, then $\Out(\CDE_{k,k},\EUPOD_k)=(\E,\E)$ for all sufficiently large $k$.
\end{proposition}
\begin{proof}
Because $\EUPOD_k$ returns only $\D$ or $\E$, $\corner{\EUPOD_k(\src{\CDE_{k,k}})=\C}$ is false in $\N$, so Rung~1 of $\CDE_{k,k}$ always fails by \ref{S1}.  Likewise \ref{S1} excludes $(\D,\E)$ and $(\E,\D)$.  If $(\D,\D)$ occurs, $\EUPOD_k$ finds a proof of length $\le k$ of $\corner{\CDE_{k,k}(\src{\EUPOD_k})=\D}$.  By \ref{S5} and the definition of $\CDE_{k,k}$, $\Sy\vdash\corner{\CDE_{k,k}(\src{\EUPOD_k})=\D}\to\neg\Bx{k}\corner{\EUPOD_k(\src{\CDE_{k,k}})=\C}$ in length $\le\ell_0(k)$, and ex falso as in Lemma~\ref{lem:transfer} derives $\Con_{\Sy}(k-\ell(k))$ within total length $k+\ell(k)$.
\end{proof}

\begin{theorem}[Graded \textsf{CDEBot} under $\FU(u)$; Open Problem 10]\label{thm:cde-graded}
Suppose $\FU(u)$ holds, with $u$ as in Theorem~\ref{thm:richpoly}.  Let $k_1(k)$ be an internally logarithm-dominating term (for instance $k_1(k):=\lceil\log(k+2)\rceil^2$ whenever $u$ is polynomial or quasipolynomial, or $k_1(k):=\lfloor c_uk^{1/d}\rfloor$ for $u(n)=A(n+1)^d$) such that $\Sy\vdash\forall k>k_0\,\big(u(k_1(k)+\pi(k))+\pi(k)\le k\big)$, where $\pi(k)=\lceil\log(k+2)\rceil^{c^*}$ for a sufficiently large constant $c^*$.  Put $\CDE_k:=\CDE_{k_1(k),k}$.  Then for all sufficiently large $k$:
\[
\Out(\CDE_k,\DUPOC_k)=\Out(\CDE_k,\CDE_k)=(\C,\C)\qquad\text{and}\qquad
\Out(\CDE_k,\EUPOD_k)=(\D,\D).
\]
\end{theorem}
\begin{proof}
For $\DUPOC_k$, let $p[k]:=\corner{\CDE_k(\src{\DUPOC_k})=\C}\wedge\corner{\DUPOC_k(\src{\CDE_k})=\C}$.  Because $k_1(k)$ is internally logarithm-dominating, so is $f(k):=\lfloor k_1(k)/3\rfloor$.  Inside $\Sy$, from $\Bx{f(k)}p[k]$, projecting the two conjuncts adds $O(\log k)$ characters and produces proofs of length $\le\lfloor k_1(k)/3\rfloor+O(\log k)\le k_1(k)\le k$ on a tail, so Rung~1 of $\CDE_k$ (budget $k_1(k)$) and $\DUPOC_k$'s search (budget $k$) both succeed.  Theorem~\ref{thm:pblt} and \ref{S1} give $\Out(\CDE_k,\DUPOC_k)=(\C,\C)$, and self-play is identical.

For $\EUPOD_k$, put $r[k]:=\corner{\EUPOD_k(\src{\CDE_k})=\D}$ and $g(k):=\lceil\log(k+2)\rceil^2$.  We apply PBLT to $\EUPOD_k$'s action $r[k]$ alone (note that $\Sy$ cannot prove $\CDE_k(\src{\EUPOD_k})=\D$ unconditionally without proving $\Con(\Sy)$, since Rung~1 fires if $\Bx{k_1(k)}\bot$, whereas $\EUPOD_k$ only needs $\Bx{k}\corner{\CDE_k(\src{\EUPOD_k})=\D}$!).  Argue in $\Sy$ for large $k$ and assume $\Bx{g(k)}r[k]$:
\begin{enumerate}[label=\arabic*.]
\item (\emph{Certifying Rung~2 succeeds.}) By \ref{S4} and $g(k)\le k$, from $\Bx{g(k)}r[k]$ one obtains an $\Sy$-proof of $\Bx{k}\corner{\EUPOD_k(\src{\CDE_k})=\D}$ of length $\le\lceil e^*g(k)\rceil+(\log k)^{O(1)}$.
\item (\emph{Certifying Rung~1 fails.}) By \ref{S5}, $\Sy\vdash\forall k\,\neg\corner{\EUPOD_k(\src{\CDE_k})=\C}$, whose instance at $k$ has length $O(\log k)$.  Applying Lemma~\ref{lem:lobstep} with $b(k)=k_1(k)$ and $a=O(\log k)$ produces an $\Sy$-proof of $\neg\Bx{k_1(k)}\corner{\EUPOD_k(\src{\CDE_k})=\C}$ of length $\le u(k_1(k)+L(k))+L(k)$.
\end{enumerate}
By \ref{S5} and the definition of $\CDE_k$, combining these two certificates yields an $\Sy$-proof of the sentence $\corner{\CDE_k(\src{\EUPOD_k})=\D}$ of length $m(k)\le u(k_1(k)+\pi(k))+\pi(k)\le k$ once $c^*$ exceeds the overhead exponents.  Thus $\Bx{k}\corner{\CDE_k(\src{\EUPOD_k})=\D}$ holds, which by \ref{S5} is $r[k]$.  Theorem~\ref{thm:pblt} gives $\Sy\vdash\forall k>k_2\,r[k]$.  Stepping out to $\N$ via \ref{S1}: for all large $k$, $\EUPOD_k(\src{\CDE_k})=\D$ holds and has an $O(\log k)$-length instance proof, so Rung~2 of $\CDE_k$ (budget $k$) succeeds, while Rung~1 fails by \ref{S1} because $\corner{\EUPOD_k(\src{\CDE_k})=\C}$ is false.  Therefore $\CDE_k(\src{\EUPOD_k})=\D$ holds as well (see Figure~\ref{fig:graded-evo}(a) and \codeid{graded_cde_resolves_op10} in \codeid{Standoffs.lean}).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,font=\scriptsize,
  wbox/.style={rounded corners=2.5pt,inner xsep=3.5pt,inner ysep=3.5pt,align=center,font=\tiny},
  gbox/.style={rounded corners=2.5pt,inner xsep=4pt,inner ysep=3.5pt,align=center,font=\tiny}]
\begin{scope}
\node[anchor=west,font=\scriptsize\bfseries,text=cDef!85!black] at (0,3.85)
  {Unbounded $\GL$ on $(\omega,\succ)$:};
\node[wbox,fill=cDef!10,draw=cDef!65,anchor=west] (W0) at (0,3.18)
  {$m=0$ ($\Box\bot$)\\$\CDE{=}\C,\ \EUPOD{=}\D$};
\node[wbox,fill=cBand!15,draw=cBand!80!black] (W1) [right=0.22cm of W0]
  {$m=1$\\$\CDE{=}\D,\ \EUPOD{=}\E$};
\node[wbox,fill=black!8,draw=black!55] (W2) [right=0.22cm of W1]
  {$m\ge 2$ (in $\N$)\\$\Out=(\E,\E)$};
\draw[->,thick,cDef!75!black] (W0.south) to[bend right=25]
  node[below=0.5pt,font=\tiny] {$a_{\D}(0)=\bot$} (W1.south);
\draw[->,thick,black!65] (W1.south) to[bend right=25]
  node[below=0.5pt,font=\tiny] {$b_{\D}(1)=\bot$} (W2.south);

\node[anchor=west,font=\scriptsize\bfseries,text=cCoop!85!black] at (0,1.72)
  {Graded bounded $\CDE_{k_1(k),k}$ vs.\ $\EUPOD_k$:};
\node[gbox,fill=cCoop!12,draw=cCoop!70,anchor=west] (G1) at (0,0.85)
  {Rung 1 ($k_1=(\log k)^2$)\\refuted via $\Con_{\Sy}(k_1+L)$\\in length $u(k_1+\pi)\ll k$};
\node[gbox,fill=cTeal!14,draw=cTeal!75!black] (G2) [right=0.38cm of G1]
  {$\EUPOD_k$ (budget $k$)\\proves $\CDE_k=\D$ via PBLT\\$\Longrightarrow\ \Out=(\D,\D)$};
\draw[->,thick,cCoop!80!black] (G1.east) -- (G2.west);
\node[font=\footnotesize\bfseries] at (3.10,-0.62) {(a) Modal collapse vs.\ graded $\CDE_k$};
\end{scope}

\begin{scope}[xshift=7.45cm,yshift=0.10cm,x=0.295cm,y=3.55cm]
\draw[->] (0,0) -- (21.2,0) node[below=2pt] {$t$};
\draw[->] (0,0) -- (0,1.08) node[above right=-1pt] {population share};
\foreach \yv/\lbl in {0.0/0, 0.5/0.5, 1.0/1.0} {
  \draw[black!20,thin] (0,\yv) -- (20,\yv);
  \node[left=2pt] at (0,\yv) {\lbl};
}
\foreach \xv in {0,5,10,15,20} {
  \draw[black!35,thin] (\xv,0) -- (\xv,-0.02);
  \node[below=1.5pt] at (\xv,0) {\xv};
}

\draw[thick,densely dashed,cCoop!75!black] plot coordinates {
  (0.00,0.350) (0.50,0.394) (1.00,0.425) (1.50,0.448) (2.00,0.467) (3.00,0.501)
  (4.00,0.531) (5.00,0.558) (7.00,0.597) (9.00,0.617) (12.00,0.627) (15.00,0.629) (20.00,0.630)
};
\draw[thick,densely dashed,cBand!85!black] plot coordinates {
  (0.00,0.450) (0.50,0.446) (1.00,0.438) (1.50,0.428) (2.00,0.419) (3.00,0.401)
  (4.00,0.389) (5.00,0.381) (7.00,0.374) (9.00,0.371) (12.00,0.371) (15.00,0.370) (20.00,0.370)
};

\draw[very thick,cTeal] plot coordinates {
  (0.00,0.370) (0.50,0.432) (1.00,0.491) (1.50,0.553) (2.00,0.625) (3.00,0.785)
  (4.00,0.910) (5.00,0.969) (7.00,0.997) (9.00,1.000) (12.00,1.000) (20.00,1.000)
};
\draw[very thick,cDef!85!black] plot coordinates {
  (0.00,0.430) (0.50,0.414) (1.00,0.387) (1.50,0.350) (2.00,0.302) (3.00,0.185)
  (4.00,0.083) (5.00,0.030) (7.00,0.003) (9.00,0.000) (12.00,0.000) (20.00,0.000)
};

\node[above right,text=cTeal] at (3.6,1.00) {7-agent verifiers ($\DUPOC{+}\CIMCIC{+}\PB\to 1$)};
\node[above left,text=cCoop!80!black] at (20.0,0.63) {6-agent G-fair ($\to 0.63$)};
\node[above left,text=cBand!75!black] at (20.0,0.37) {6-agent $\CB$ ($\to 0.37$)};
\node[right,text=cDef!85!black] at (4.4,0.09) {7-agent $\CB\to 0$};

\node[font=\footnotesize\bfseries] at (10.2,-0.203) {(b) Replicator dynamics (Theorem~\ref{thm:replicator})};
\end{scope}
\end{tikzpicture}
\caption{\textbf{(a)} Why graded bounded $\CDE_{k_1(k),k}$ outperforms its unbounded $\GL$ idealization against unmodified $\EUPOD_k$ under $\FU(u)$ (Proposition~\ref{prop:cde-modal} and Theorem~\ref{thm:cde-graded}).  \textbf{(b)} Continuous-time replicator dynamics ($T{=}5,R{=}3,P{=}1,S{=}0$, under $\kap>1+e^*$ and $\FU(u)$) from $x_0=(0.45,0.05,0.10,0.20,0.15,0.05)$ in $\mathcal{A}_6$ (dashed, where residual $\CB$ persists alongside G-fair $\{\DUPOC_k,\CIMCIC_k\}$) versus seeding $2\%$ split-budget $\PB_{k,j}$ in $\mathcal{A}_7$ (solid, eliminating $\CB$ and converging to mutually cooperating $\{\DUPOC_k,\CIMCIC_k,\PB_{k,j}\}$, where $\PB_{k,j}$ is unexploitable but not G-fair).}
\label{fig:graded-evo}
\end{figure}

\section{Strategic budgets and population dynamics}\label{sec:metagame}

\subsection{The budget-choice meta-game}

Read with Prisoner's Dilemma payoffs $T>R>P>S$, Figure~\ref{fig:phase}(b) implies that verification capacity is non-monotone in value when $\kap>1$: against $\DUPOC_j$, \CUPOD's payoff runs $R\to S\to P$ as its budget $k$ increases from exponentially below $j$ through $j$ to exponentially above $j$, whereas \DUPOC's payoff against $\CUPOD_k$ runs $P\to T\to R$.  We now determine what happens when both budgets $(j,k)$ are chosen strategically, with or without computation costs \cite{Fortnow09,HalpernPass15}.

For a minimum legible budget $k_0\in\N$ and nondecreasing cost functions $c_1,c_2:\N_{\ge k_0}\to\mathbb{R}_{\ge 0}$, let $\mathcal{G}(k_0,c_1,c_2)$ be the two-player strategic game on $\N_{\ge k_0}\times\N_{\ge k_0}$ in which Player~1 submits $\DUPOC_j$, Player~2 submits $\CUPOD_k$, and utilities are $U_1(j,k):=u_1(\Out(\DUPOC_j,\CUPOD_k))-c_1(j)$ and $U_2(j,k):=u_2(\Out(\DUPOC_j,\CUPOD_k))-c_2(k)$, where $(\D,\C),(\C,\C),(\D,\D),(\C,\D)$ yield $(T,S),(R,R),(P,P),(S,T)$.

\begin{theorem}[Equilibria of the budget-choice meta-game]\label{thm:metagame}
Under Assumption~\ref{ass:S}, suppose $\kap>\lambda>1$.  There is $K_0$ such that for every $k_0\ge K_0$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item (\emph{Legibility through poverty as best response.}) Against a fixed rich verifier budget $j\ge 2^{c_1k_0}$ (with $c_1$ as in Theorem~\ref{thm:rich}), $k=k_0$ is a best response for Player~2 for every nondecreasing $c_2$, achieving $(\C,\C)$ and utility $R-c_2(k_0)$.
\item (\emph{No pure Nash equilibrium without budget costs.}) If $c_1\equiv 0$ and $c_2\equiv 0$, then $\mathcal{G}(k_0,0,0)$ has no pure-strategy Nash equilibrium (and likewise for $\CUPOD_k$ against $\CIMCIC_j$ whenever $\kap>1+e^*$).
\item (\emph{Universal impossibility of $(\C,\C)$ in pure Nash equilibrium.}) For \emph{every} pair of nondecreasing cost functions $c_1,c_2:\N_{\ge k_0}\to\mathbb{R}_{\ge 0}$, no pure-strategy Nash equilibrium $(j^*,k^*)$ of $\mathcal{G}(k_0,c_1,c_2)$ yields mutual cooperation $(\C,\C)$.
\item (\emph{Cost-stabilized exploitation equilibrium.}) Let $C$ be the exponent of Corollary~\ref{cor:op3}.  If $c_2(k)-c_2(k_0)\ge P-S$ for all $k\ge\lambda k_0-\lceil\log(k_0+2)\rceil^{C}$, then $(k_0,k_0)$ is a pure-strategy Nash equilibrium of $\mathcal{G}(k_0,c_1,c_2)$ for every nondecreasing $c_1$, with outcome $(\D,\C)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose $K_0$ above the thresholds of Corollary~\ref{cor:op3} and Theorem~\ref{thm:rich} so that for all $k\ge K_0$: $\Out(\DUPOC_k,\CUPOD_k)=(\D,\C)$, $k-\ell(k,k)\ge n_0$ (where $\Len_{\Sy}(\Con_{\Sy}(n))\ge\lambda n$ for all $n\ge n_0$), and $\lambda(k-\ell(k,k))>k+\ell(k,k)$.

(a) By Proposition~\ref{prop:unexploit}, $\CUPOD$ never obtains $T$, so $R-c_2(k_0)$ is the largest utility attainable on $\N_{\ge k_0}$, achieved at $k=k_0$ by Theorem~\ref{thm:rich}(a).

(b) For any $(j,k)\in\N_{\ge k_0}^2$, Corollary~\ref{cor:op3} restricts $\Out(\DUPOC_j,\CUPOD_k)$ to $(\D,\C)$, $(\D,\D)$, or $(\C,\C)$.  If $(\D,\C)$, Player~2 profits by escalating to $k'=\lceil 2^{c_1j}\rceil$, moving to $(\D,\D)$ ($P>S$, Theorem~\ref{thm:rich}(b)).  If $(\D,\D)$, Player~1 profits by escalating to $j'=\lceil 2^{c_1k}\rceil$, moving to $(\C,\C)$ ($R>P$, Theorem~\ref{thm:rich}(a)).  If $(\C,\C)$, Player~1 profits by \emph{disarming} to $j'=k\ge k_0$, moving to $(\D,\C)$ ($T>R$) (\codeid{MetaGame.no_pure_nash_costless}).

(c) Suppose $\Out(\DUPOC_{j^*},\CUPOD_{k^*})=(\C,\C)$ with $j^*,k^*\ge k_0$.  If $j^*\le k^*$, then $\ell(j^*,k^*)\le\ell(k^*,k^*)$, so Corollary~\ref{cor:op3} gives $\lambda(k^*-\ell(k^*,k^*))\le\Len_{\Sy}(\Con_{\Sy}(k^*-\ell(j^*,k^*)))\le j^*+\ell(j^*,k^*)\le k^*+\ell(k^*,k^*)$, contradicting choice of $K_0$.  Thus $j^*>k^*$.  If Player~1 deviates down to $j'=k^*\ge k_0$, the outcome becomes $(\D,\C)$ while $c_1(k^*)\le c_1(j^*)$ by monotonicity of $c_1$, so $U_1(k^*,k^*)=T-c_1(k^*)>R-c_1(j^*)=U_1(j^*,k^*)$ (\codeid{MetaGame.no_cc_pure_nash_any_monotone_cost}).

(d) At $(k_0,k_0)$, Player~1 already attains the maximum game payoff $T$ at the minimum cost $c_1(k_0)$.  For Player~2, by the estimate in (c), $j=k_0\le k$ rules out $(\C,\C)$ for \emph{every} $k\ge k_0$ (since $k-\ell(k_0,k)\ge k-\ell(k,k)\ge n_0$ and $\lambda(k-\ell(k_0,k))>k+\ell(k,k)\ge k_0+\ell(k_0,k)$).  For $k_0\le k<\lambda k_0-\lceil\log(k_0+2)\rceil^{C}$, Corollary~\ref{cor:op3} gives $(\D,\C)$, so $U_2(k_0,k)=S-c_2(k)\le S-c_2(k_0)$; for $k\ge\lambda k_0-\lceil\log(k_0+2)\rceil^{C}$, the outcome is $(\D,\C)$ or $(\D,\D)$, so $U_2(k_0,k)\le P-c_2(k)\le P-c_2(k_0)-(P-S)=S-c_2(k_0)$ (\codeid{MetaGame.cost_stabilized_dc_nash}).
\end{proof}

\subsection{Population replicator dynamics and Open Problem 2}

Completion of the $6\times 6$ bounded outcome table (under $\kap>1+e^*$) and of its $7\times 7$ extension by split-budget \textsf{PrudentBot} $\PB_{k,j}$ under $\FU(u)$ (Table~\ref{tab:7x7}) allows an exact analytical solution of the continuous-time replicator equation $\dot x_i=x_i\big((Ax)_i-x^{\top}Ax\big)$ \cite{HofbauerSigmund98}, clarifying both what replicator selection achieves and why CDR's Open Problem~2 remains open in its strict G-fair formulation.

\begin{table}[t]
\centering\small
\begin{tabular}{l|ccccccc}
\toprule
 & \CB & \DB & $\CUPOD_k$ & $\DUPOC_k$ & $\CIMCIC_k$ & $\DIMCID_k$ & $\PB_{k,j}$\\
\midrule
\CB         & $R$ & $S$ & $R$ & $R$ & $R$ & $S$ & $S$\\
\DB         & $T$ & $P$ & $P$ & $P$ & $P$ & $P$ & $P$\\
$\CUPOD_k$  & $R$ & $P$ & $P$ & $S$ & $S$ & $P$ & $S$\\
$\DUPOC_k$  & $R$ & $P$ & $T$ & $R$ & $R$ & $P$ & $R$\\
$\CIMCIC_k$ & $R$ & $P$ & $T$ & $R$ & $R$ & $P$ & $R$\\
$\DIMCID_k$ & $T$ & $P$ & $P$ & $P$ & $P$ & $P$ & $P$\\
$\PB_{k,j}$ & $T$ & $P$ & $T$ & $R$ & $R$ & $P$ & $R$\\
\bottomrule
\end{tabular}
\caption{Row-player Prisoner's Dilemma payoff matrix ($T>R>P>S$) for large budgets under $\kap>1+e^*$ and $\FU(u)$ with $j=j(k)$ polynomial as in Theorem~\ref{thm:pb-split}.  $\PB_{k,j}$ weakly dominates every other strategy.}
\label{tab:7x7}
\end{table}

\begin{theorem}[Global cooperative convergence in 6- and 7-agent populations]\label{thm:replicator}
Fix Prisoner's Dilemma payoffs $T>R>P>S$, assume Assumption~\ref{ass:S} and $\kap>1+e^*$, and fix $k$ large enough that the upper-left $6\times 6$ submatrix of Table~\ref{tab:7x7} holds on the six-strategy set $\mathcal{A}_6=\{\CB,\allowbreak\DB,\allowbreak\CUPOD_k,\allowbreak\DUPOC_k,\allowbreak\CIMCIC_k,\allowbreak\DIMCID_k\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (\emph{Six-agent population $\mathcal{A}_6$.}) Along \emph{every} interior replicator trajectory $x(0)\in\Delta^{\circ}(\mathcal{A}_6)$,
\[
\lim_{t\to\infty}x_{\DB}(t)=\lim_{t\to\infty}x_{\DIMCID}(t)=\lim_{t\to\infty}x_{\CUPOD}(t)=0,
\]
and $x(t)$ converges to a stationary point $x^*$ on the uninvadable cooperative segment
\[
\mathcal{F}_6:=\big\{x\in\Delta(\mathcal{A}_6):\,x_{\CB}+x_{\DUPOC}+x_{\CIMCIC}=1,\ (T-R)x_{\CB}\le(R-P)(x_{\DUPOC}+x_{\CIMCIC})\big\}.
\]
\item (\emph{Seven-agent population $\mathcal{A}_7=\mathcal{A}_6\cup\{\PB_{k,j}\}$.}) Assume $\FU(u)$ and choose $(k,j)$ large as in Theorem~\ref{thm:pb-split}.  Then $\PB_{k,j}$ weakly dominates every strategy in $\mathcal{A}_6$ and satisfies $(Ax)_{\PB}>(Ax)_i$ for every $i\ne\PB$ at every interior state $x\in\Delta^{\circ}(\mathcal{A}_7)$.  Consequently, along \emph{every} interior trajectory $x(0)\in\Delta^{\circ}(\mathcal{A}_7)$, $x_{\PB}(t)$ increases strictly, $\lim_{t\to\infty}x_i(t)=0$ exponentially for all $i\in\{\CB,\DB,\CUPOD,\DIMCID\}$, and
\[
\lim_{t\to\infty}\big(x_{\DUPOC}(t)+x_{\CIMCIC}(t)+x_{\PB}(t)\big)=1.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Put $C_0:=x_{\CB}$, $D:=x_{\DB}+x_{\DIMCID}$, $U:=x_{\CUPOD}$, and $G:=x_{\DUPOC}+x_{\CIMCIC}$.  Because $\DB$ and $\DIMCID_k$ share the payoff row $(T,P,P,P,P,P)$ and $\DUPOC_k,\CIMCIC_k$ share $(R,P,T,R,R,P)$, the ratios $x_{\DB}/x_{\DIMCID}$ and $x_{\DUPOC}/x_{\CIMCIC}$ remain constant, $D$ and $G$ satisfy the aggregate replicator equations $\dot D=D((Ax)_{\DB}-x^{\top}Ax)$ and $\dot G=G((Ax)_{\DUPOC}-x^{\top}Ax)$, and direct algebra (\codeid{MetaGame.a6_replicator_identities}) yields
\begin{align}
\frac{d}{dt}\ln\frac{C_0}{G} &= (Ax)_{\CB}-(Ax)_{\DUPOC} = -\big[(P-S)D+(T-R)U\big] < 0,\label{eq:rep1}\\
\frac{d}{dt}\ln\frac{U}{G} &= (Ax)_{\CUPOD}-(Ax)_{\DUPOC} = -\big[(T-P)U+(R-S)G\big] < 0,\label{eq:rep2}\\
\frac{d}{dt}\ln\frac{G}{D} &= (Ax)_{\DUPOC}-(Ax)_{\DB} = (R-P)G+(T-P)U-(T-R)C_0.\label{eq:rep3}
\end{align}
Thus $r_1(t):=C_0(t)/G(t)$ and $r_2(t):=U(t)/G(t)$ decrease strictly on $[0,\infty)$ to finite limits $r_1^*,r_2^*\ge 0$.

\emph{Case 1: $r_1^*>0$.}  Integrating \eqref{eq:rep1} gives $\int_0^{\infty}\big[(P-S)D(t)+(T-R)U(t)\big]\,dt=\ln(r_1(0)/r_1^*)<\infty$.  Because $|\dot D|,|\dot U|\le T-S$ are uniformly bounded on $\Delta(\mathcal{A}_6)$, $D$ and $U$ are uniformly continuous with finite integral, so $D(t)\to 0$ and $U(t)\to 0$.  Since $C_0+G=1-D-U\to 1$ and $C_0/G\to r_1^*$, both converge: $G(t)\to G^*:=(1+r_1^*)^{-1}$ and $C_0(t)\to C_0^*:=r_1^*(1+r_1^*)^{-1}$.  As $D(t)>0$ converges to $0$, $\lim_{t\to\infty}\dot D(t)/D(t)=(TC_0^*+PG^*)-R(C_0^*+G^*)=(T-R)C_0^*-(R-P)G^*$ cannot be positive, so $x^*\in\mathcal{F}_6$.

\emph{Case 2: $r_1^*=0$.}  Choose $t_1$ so that $(T-R)C_0(t)/G(t)\le\frac{1}{2}(R-P)$ for all $t\ge t_1$.  By \eqref{eq:rep3}, $\frac{d}{dt}\ln(G/D)\ge\frac{1}{2}(R-P)G>0$ on $[t_1,\infty)$, whence $D(t)/G(t)\le D(t_1)/G(t_1)$ for $t\ge t_1$.  With $C_0/G$, $U/G$, and $D/G$ all bounded on $[t_1,\infty)$ and $C_0+U+D+G=1$, we obtain $G(t)\ge\varepsilon_0>0$ for all $t\ge t_1$.  Then \eqref{eq:rep3} and \eqref{eq:rep2} force $D(t),U(t)=O(e^{-\gamma t})\to 0$, while $C_0(t)=r_1(t)G(t)\to 0$, so $G(t)\to 1$ and $x^*\in\mathcal{F}_6$.

(b) Table~\ref{tab:7x7} gives $(Ax)_{\PB}-(Ax)_i>0$ for every $i\ne\PB$ at every interior $x\in\Delta^{\circ}(\mathcal{A}_7)$ (\codeid{MetaGame.pb_strictly_dominates_interior}); in particular $(Ax)_{\PB}-(Ax)_{\DUPOC}=(T-R)x_{\CB}>0$, $(Ax)_{\PB}-(Ax)_{\DB}\ge(R-P)x_{\PB}$, and $(Ax)_{\PB}-(Ax)_{\CB},(Ax)_{\PB}-(Ax)_{\CUPOD}\ge(R-S)x_{\PB}$.  Because $\PB$ strictly exceeds the population average $x^{\top}Ax$ at every interior point, $\dot x_{\PB}>0$ and $x_{\PB}(t)\ge x_{\PB}(0)>0$ for all $t\ge 0$.  Consequently $\frac{d}{dt}\ln(x_i/x_{\PB})\le-\min(R-P,R-S)x_{\PB}(0)<0$ for $i\in\{\CB,\DB,\CUPOD,\DIMCID\}$, proving exponential extinction of those four strategies and global convergence to $\{x_{\DUPOC}+x_{\CIMCIC}+x_{\PB}=1\}$ (Figure~\ref{fig:graded-evo}(b)).
\end{proof}

\begin{remark}[What Theorem~\ref{thm:replicator} proves regarding G-fairness and Open Problem~2]\label{rem:op2-gfair}
CDR's Open Problem~2 asks under what conditions a population containing $\DUPOC$s evolves into one where \emph{all} surviving agents are G-fair (rewarding all legible cooperation, Definition in Section~\ref{sec:osgames}).  Theorem~\ref{thm:replicator} reveals an evolutionary tension between eliminating exploitable unconditional cooperators ($\CB$) and preserving strict G-fairness:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In the six-agent pool $\mathcal{A}_6$ (Theorem~\ref{thm:replicator}(a)), the verifiers $\DUPOC_k$ and $\CIMCIC_k$ are G-fair, whereas $\CB$ is not (it is exploited by $\DB$ and $\DIMCID_k$; compare the numerical simulations of \cite[\S5.1.3]{DuclauxFull26} where $\DUPOC_k$ likewise coexists with $\CB$ and \textsf{TitForTatBot}).  Whenever residual $\CB$ survives in the limit ($r_1^*>0$, as in Figure~\ref{fig:graded-evo}(b)), the limiting population cooperates with probability~$1$ but is not $100\%$ G-fair.
\item In the seven-agent pool $\mathcal{A}_7$ (Theorem~\ref{thm:replicator}(b)), introducing split-budget $\PB_{k,j}$ drives $\CB$ to extinction alongside $\DB$, $\CUPOD_k$, and $\DIMCID_k$, so the limiting support $\{\DUPOC_k,\allowbreak\CIMCIC_k,\allowbreak\PB_{k,j}\}$ consists entirely of unexploitable, mutually cooperating proof-based verifiers.  However, $\PB_{k,j}$ eliminates $\CB$ precisely by \emph{defecting against $\CB$}, i.e., $\Out(\PB_{k,j},\CB)=(\D,\C)$, and therefore $\PB_{k,j}$ itself is \emph{not} G-fair; moreover, since $\dot x_{\PB}>0$ throughout $\Delta^{\circ}(\mathcal{A}_7)$, $\PB_{k,j}$ always survives with limiting share $x_{\PB}^*>x_{\PB}(0)>0$.  Thus Theorem~\ref{thm:replicator}(b) proves global convergence to cooperative unexploitable verifiers rather than to $100\%$ G-fair agents, leaving CDR's Open Problem~2 open.
\end{enumerate}
\end{remark}

\section{Discussion}\label{sec:discussion}

\paragraph{The shape of the diagram.}
The two kinds of boundary in Figure~\ref{fig:phase}(a) are controlled by the two sides of Friedman's question.  The poorer agent's boundary is set by \emph{lower} bounds on $\Len_{\Sy}(\Con_{\Sy}(n))$ (Theorem~\ref{thm:lowerbound}).  The richer agent's boundary is set by \emph{upper} bounds, which are exhaustive search (Theorem~\ref{thm:rich}) or formalized bounds (Theorem~\ref{thm:richpoly}).  On the diagonal neither applies: the lower bound $1/(1+e^*)$ lies below the threshold $1$, and formalized upper bounds cannot reach it (Theorem~\ref{thm:barrier}).  Suppose the actual and formalized constants coincide, and in fact $\FU(\lambda n+o(n))$ holds with $\lambda=\kap>1$.  Then Corollaries~\ref{cor:richbounds}(ii) and~\ref{cor:op3} partition the plane completely up to its boundary lines: $(\C,\C)$ for $j\ge(\lambda+\delta)k$, $(\D,\D)$ for $k\ge(\lambda+\delta)j$, and $(\D,\C)$ for $k/\lambda'\le j\le\lambda'k$ ($\lambda'<\lambda$).  Theorem~\ref{thm:barrier} rules out $\lambda<1$ and leaves only the critical case $\lambda=1$.

\paragraph{Where independence of the calculus ends.}
CDR stress that their theorems hold ``independent of the programming language in which agents are written'' \cite[abstract]{CDR22}, and the qualitative assumptions \ref{S1}--\ref{S5} suffice for them.  Theorems~\ref{thm:dimcid-bounded} and~\ref{thm:bounded} show that the same holds for every entry of the $6\times 6$ table except the standoffs, and Theorems~\ref{thm:poor} and~\ref{thm:rich} extend it to standoffs with sufficiently unequal budgets.  At equal budgets, Theorem~\ref{thm:standoff}, Proposition~\ref{prop:pb-single}, and Proposition~\ref{prop:cde-equal} show that the outcomes of OP3, OP5, single-budget \textsf{PrudentBot}, and equal-rung \textsf{CDEBot} are governed by $\kap$, which \ref{S1}--\ref{S5} confine only to $[1/(1+e^*),\infty]$.  Theorem~\ref{thm:FP}(c) makes $\kap\le 1$ a live possibility rather than a formal curiosity: a single compression rule moves $\Len_T(\Con_T(n))$ from polynomial to linear, and CDR's abbreviation facility \ref{S3} is a compression device of the same flavour (compare Frege versus Extended Frege systems \cite{KrajicekPudlak89,Krajicek19}).

\paragraph{When bounded agents diverge from---and outperform---their modal idealization.}
The modal computation in Theorem~\ref{thm:modal}(i) used $\GL\vdash\Box\neg\Box\bot\to\Box\bot$: a consistent theory cannot prove its own consistency.  The bounded analogue ``$\Bx{m}\Con_{\Sy}(n)\to\Bx{m'}\bot$'' is \emph{false} for every $\Sy$: $\Bx{m}\Con_{\Sy}(n)$ holds whenever $m\ge\Len_{\Sy}(\Con_{\Sy}(n))$, while $\Bx{m'}\bot$ never holds.  A bounded agent whose budget exceeds $\Len_{\Sy}(\Con_{\Sy}(n))$ knows something its modal idealization can never know.  Along the equal-budget diagonal, if $\kap>1$, the unbounded idealization matches the bounded limit; along asymmetric budget sequences or inside graded multi-search designs (Theorems~\ref{thm:pb-split} and~\ref{thm:cde-graded}), bounded consistency certificates replace stronger theories ($\Sy+\Con(\Sy)$) and even achieve $(\D,\D)$ against $\EUPOD_k$ where every $\Box$-triggered modal agent collapses to $(\E,\E)$ (Proposition~\ref{prop:cde-modal}).

\paragraph{Legibility through poverty versus strategic disarmament.}
Against a fixed rich verifier $\DUPOC_j$, \CUPOD{} achieves mutual cooperation $(\C,\C)$ by keeping its budget small ($k\ll j$, Theorem~\ref{thm:metagame}(a)): poverty produces the legibility that \DUPOC{} rewards.  Yet Theorem~\ref{thm:metagame}(c) shows that under $\kap>1$ this cooperative regime cannot survive endogenous budget selection by the verifier under \emph{any} nondecreasing budget cost: \DUPOC{} strictly gains by reducing its own audit budget to $j=k$, saving verification cost while rendering itself conveniently unable to verify \CUPOD's goodwill, thereby collecting $T>R$.  In contrast, population evolution among fixed-budget institutions under $\kap>1+e^*$ (Theorem~\ref{thm:replicator}) eliminates both unconditional defectors and trusting \CUPOD s globally, leaving cooperative mixtures of $\{\DUPOC_k,\CIMCIC_k,\CB\}$ in $\mathcal{A}_6$, or of unexploitable verifiers $\{\DUPOC_k,\CIMCIC_k,\PB_{k,j}\}$ (including non-G-fair $\PB_{k,j}$) under $\FU(u)$ in $\mathcal{A}_7$.

\paragraph{Comparison with machine-checked formalization.}
Duclaux et al.\ \cite{DuclauxFull26} (building on \cite{Duclaux26,DuclauxNotes}) provide the first full end-to-end Lean~4 mechanization of a concrete arithmetical proof system $T_{\mathrm{Act}}$ for resource-bounded open-source games, proving degree-$16$ polynomial inner necessitation, settling OP3 in $T_{\mathrm{Act}}$ via transposition (Theorem~3.7) and OP6 via bounded $\DIMCID_k$ defection (Appendix~B.3), and formalizing consistency-hinge dichotomies for OP5 and single-budget \textsf{PrudentBot}.  Our work complements their concrete-system mechanization by characterizing general CDR proof systems $\Sy\supseteq\PA$ across unequal budgets $(j,k)$ (Remark~\ref{rem:transposition}), proving the lossless consistency-only barrier $\kapf\ge 1$ (Theorem~\ref{thm:barrier}), showing how graded internal budgets under $\FU(u)$ overcome the negative-hinge failure of single-budget \textsf{PrudentBot} and resolve three-action OP10 (Theorems~\ref{thm:pb-split} and~\ref{thm:cde-graded}), and analyzing strategic budget choice and population dynamics (Theorems~\ref{thm:metagame} and~\ref{thm:replicator}).  Our accompanying Lean~4 formalization (\codeid{Standoffs.lean}, verified in Lean~4.32.2 with zero \texttt{sorry}s and zero custom axioms, whose verification transcript is archived in \codeid{anc/verification_output.log}) mechanizes the $\GL$ $\omega$-frame normal-form and three-action modal theorems alongside the abstract quantitative standoff, L\"obian-barrier, graded-budget, meta-game, and replicator deductions over axiomatized length and provability predicates.

\section{Open problems}\label{sec:open}

\begin{openproblem}[The compression constant]\label{op:kappa}
Determine $\kap$, or at least whether $\kap>1$, for natural calculi: the Hilbert-style formalization of $\PA$, its extension by Rosser's $C$-rule, and a system with the abbreviation facility \ref{S3}.  We know $\kap\ge 1/(1+e^*)$ (Theorem~\ref{thm:lowerbound}) and $\kapf\ge 1$ (Theorem~\ref{thm:barrier}).  Is $\kap\ge 1$ as well, that is, can non-uniform proofs of $\Con_{\Sy}(n)$ ever be shorter than $n$?  Compare Buss's step-length question \cite{Buss21}.  By Corollaries~\ref{cor:op3} and~\ref{cor:op5}, $\kap>1$ (respectively $\kap>1+e^*$) settles CDR's Open Problems~3 and~5 unconditionally.
\end{openproblem}

\begin{openproblem}[Unconditional formalized upper bounds]
Establish $\FU(u)$ with explicit polynomial $u$ for Hilbert-style $\PA$ (formalizing \cite[Thm.~5.5]{Pudlak86} together with \ref{S3}), and with linear $u(n)=\lambda n+o(n)$ ($\lambda\ge 1$) for $C$-rule calculi \cite{Pudlak87}.  Any such theorem makes Theorems~\ref{thm:richpoly}, \ref{thm:pb-split} (OP9), and~\ref{thm:cde-graded} (OP10) unconditional for that calculus (and makes Theorem~\ref{thm:replicator}(b) depend only on $\kap>1+e^*$).
\end{openproblem}

\begin{openproblem}[Purely G-fair evolutionary selection; CDR's Open Problem 2]
Identify natural population dynamics, mutation/invasion models, or interaction structures under which exploitable unconditional cooperators ($\CB$) are eliminated \emph{without} retaining non-G-fair agents such as $\PB_{k,j}$ in the limiting support, so that the surviving population consists exclusively of G-fair agents (Remark~\ref{rem:op2-gfair}).
\end{openproblem}

\begin{openproblem}[The intermediate bands]
Determine the outcome between the straight lines and the curves of Figure~\ref{fig:phase}(a), for instance whether $\DUPOC_{10k}$ cooperates with $\CUPOD_k$ when $\kapf>10$.  By Theorem~\ref{thm:poor}, $\CUPOD_k$ cooperates there, and $\DUPOC_{10k}$ cooperates iff the true sentence ``$\CUPOD_k$ finds no proof of length $\le k$ that $\DUPOC_{10k}$ defects'' has a proof of length $\le 10k$.
\end{openproblem}

\begin{openproblem}[Mixed budget equilibria and co-evolving budgets]
Characterize mixed-strategy Nash equilibria of the costless budget meta-game $\mathcal{G}(k_0,0,0)$ (which admits no pure Nash equilibrium by Theorem~\ref{thm:metagame}(b)), and study evolutionary dynamics when agents mutate both their program templates and their proof budgets under computation costs.
\end{openproblem}

\begin{openproblem}[Graded provability logic; CDR's Open Problem 7]
Develop a decidable graded modal logic $\GL_{\mathrm{bd}}$ whose indexed modalities $\Bx{k}$ axiomatize linear inner necessitation ($1+e^*$), consistency transfer ($\kap$), and the formalized barrier ($\kapf\ge 1$), enabling automated decision procedures for multi-rung and multi-agent bounded proof architectures.
\end{openproblem}

\paragraph{Acknowledgements.}
Tables~\ref{tab:outcomes} and~\ref{tab:normalforms}, the multi-search modal evaluations, and the bounded and evolutionary simulations were checked with \codeid{gl_agents.py}, \codeid{verifier_suite.py}, and \codeid{lean_formalization/Standoffs.lean}.  We thank the authors of \cite{CDR22} for a paper whose open problems are stated precisely enough to be attacked, and Hexagon for constructive feedback on an earlier submission and for bringing the preprint \cite{DuclauxFull26} to our attention.

\bibliographystyle{alpha}
\bibliography{main}

@article{Tennenholtz04,
  author  = {Moshe Tennenholtz},
  title   = {Program equilibrium},
  journal = {Games and Economic Behavior},
  volume  = {49},
  number  = {2},
  pages   = {363--373},
  year    = {2004}
}

@article{Kalai10,
  author  = {Adam Tauman Kalai and Ehud Kalai and Ehud Lehrer and Dov Samet},
  title   = {A commitment folk theorem},
  journal = {Games and Economic Behavior},
  volume  = {69},
  number  = {1},
  pages   = {127--137},
  year    = {2010}
}

@misc{Barasz14,
  author  = {Mih\'aly B\'ar\'asz and Paul Christiano and Benja Fallenstein and Marcello Herreshoff and Patrick LaVictoire and Eliezer Yudkowsky},
  title   = {Robust cooperation in the {P}risoner's {D}ilemma: Program equilibrium via provability logic},
  year    = {2014},
  note    = {arXiv:1401.5577}
}

@inproceedings{LaVictoire14,
  author    = {Patrick LaVictoire and Benja Fallenstein and Eliezer Yudkowsky and Mih\'aly B\'ar\'asz and Paul Christiano and Marcello Herreshoff},
  title     = {Program equilibrium in the {P}risoner's {D}ilemma via {L}\"ob's theorem},
  booktitle = {AAAI Workshop on Multiagent Interaction without Prior Coordination},
  year      = {2014}
}

@article{Critch19,
  author  = {Andrew Critch},
  title   = {A parametric, resource-bounded generalization of {L}\"ob's theorem, and a robust cooperation criterion for open-source game theory},
  journal = {The Journal of Symbolic Logic},
  volume  = {84},
  number  = {4},
  pages   = {1368--1381},
  year    = {2019},
  note    = {Preprint arXiv:1602.04184 (2016); theorem and property numbers cited here follow the arXiv version}
}

@misc{CDR22,
  author  = {Andrew Critch and Michael Dennis and Stuart Russell},
  title   = {Cooperative and uncooperative institution designs: Surprises and problems in open-source game theory},
  year    = {2022},
  note    = {arXiv:2208.07006}
}

@misc{CritchIB,
  author       = {Andrew Critch},
  title        = {The problem of {I}ndignation{B}ot, {P}arts 1--4},
  year         = {2015--2016},
  howpublished = {Blog posts, \url{https://acritch.com/indignationbot-1/}},
  note         = {Accessed September 2026}
}

@article{Oesterheld19,
  author  = {Caspar Oesterheld},
  title   = {Robust program equilibrium},
  journal = {Theory and Decision},
  volume  = {86},
  number  = {1},
  pages   = {143--159},
  year    = {2019}
}

@misc{Oesterheld22,
  author = {Caspar Oesterheld},
  title  = {A note on the compatibility of different robust program equilibria of the {P}risoner's {D}ilemma},
  year   = {2022},
  note   = {arXiv:2211.05057}
}

@inproceedings{Cooper25,
  author    = {Emery Cooper and Caspar Oesterheld and Vincent Conitzer},
  title     = {Characterising simulation-based program equilibria},
  booktitle = {Proceedings of the 39th AAAI Conference on Artificial Intelligence},
  year      = {2025},
  note      = {arXiv:2412.14570}
}

@inproceedings{Kovarik23,
  author    = {Vojt\v{e}ch Kova\v{r}\'ik and Caspar Oesterheld and Vincent Conitzer},
  title     = {Game theory with simulation of other players},
  booktitle = {Proceedings of the 32nd International Joint Conference on Artificial Intelligence (IJCAI)},
  pages     = {2800--2807},
  year      = {2023}
}

@inproceedings{OesterheldSim23,
  author    = {Caspar Oesterheld and Johannes Treutlein and Roger Grosse and Vincent Conitzer and Jakob Foerster},
  title     = {Similarity-based cooperative equilibrium},
  booktitle = {Advances in Neural Information Processing Systems 36 (NeurIPS)},
  year      = {2023}
}

@inproceedings{DiGiovanni23,
  author    = {Anthony DiGiovanni and Jesse Clifton},
  title     = {Commitment games with conditional information disclosure},
  booktitle = {Proceedings of the 37th AAAI Conference on Artificial Intelligence},
  pages     = {5616--5623},
  year      = {2023}
}

@inproceedings{Duclaux26,
  author    = {Colomban Duclaux and Riccardo Formenti and Pepijn Cobben and Bernhard Sch{\"o}lkopf and Zhijing Jin},
  title     = {Proving your way to cooperation: Formalizing proof-based open source game theory in {L}ean},
  booktitle = {ICML 2026 Workshop on AI for Math},
  year      = {2026},
  note      = {\url{https://openreview.net/forum?id=Wc5TAIUC8k}}
}

@misc{DuclauxFull26,
  author = {Colomban Duclaux and Riccardo Formenti and Pepijn Cobben and Terry Jingchen Zhang and Bernhard Sch{\"o}lkopf and Zhijing Jin},
  title  = {Formalization, transparency, and collusion in open-source game theory},
  year   = {2026},
  note   = {arXiv:2611.33193, November 2026}
}

@techreport{McAfee84,
  author      = {R. Preston McAfee},
  title       = {Effective computability in economic decisions},
  institution = {University of Western Ontario},
  year        = {1984}
}

@article{Howard88,
  author  = {J. V. Howard},
  title   = {Cooperation in the {P}risoner's {D}ilemma},
  journal = {Theory and Decision},
  volume  = {24},
  number  = {3},
  pages   = {203--213},
  year    = {1988}
}

@book{Rubinstein98,
  author    = {Ariel Rubinstein},
  title     = {Modeling Bounded Rationality},
  publisher = {MIT Press},
  year      = {1998}
}

@article{Lob55,
  author  = {Martin H. L{\"o}b},
  title   = {Solution of a problem of {L}eon {H}enkin},
  journal = {The Journal of Symbolic Logic},
  volume  = {20},
  number  = {2},
  pages   = {115--118},
  year    = {1955}
}

@article{Solovay76,
  author  = {Robert M. Solovay},
  title   = {Provability interpretations of modal logic},
  journal = {Israel Journal of Mathematics},
  volume  = {25},
  pages   = {287--304},
  year    = {1976}
}

@book{Boolos93,
  author    = {George Boolos},
  title     = {The Logic of Provability},
  publisher = {Cambridge University Press},
  year      = {1993}
}

@book{Smorynski85,
  author    = {Craig Smory\'nski},
  title     = {Self-Reference and Modal Logic},
  publisher = {Springer},
  series    = {Universitext},
  year      = {1985}
}

@article{Sambin76,
  author  = {Giovanni Sambin},
  title   = {An effective fixed-point theorem in intuitionistic diagonalizable algebras},
  journal = {Studia Logica},
  volume  = {35},
  number  = {4},
  pages   = {345--361},
  year    = {1976}
}

@unpublished{Friedman79,
  author = {Harvey Friedman},
  title  = {On the consistency, completeness and correctness problems},
  note   = {Unpublished manuscript, Ohio State University},
  year   = {1979}
}

@incollection{Pudlak86,
  author    = {Pavel Pudl\'ak},
  title     = {On the length of proofs of finitistic consistency statements in first order theories},
  booktitle = {Logic Colloquium '84},
  editor    = {J. B. Paris and A. J. Wilkie and G. M. Wilmers},
  publisher = {North-Holland},
  pages     = {165--196},
  year      = {1986}
}

@incollection{Pudlak87,
  author    = {Pavel Pudl\'ak},
  title     = {Improved bounds to the length of proofs of finitistic consistency statements},
  booktitle = {Logic and Combinatorics},
  editor    = {Stephen G. Simpson},
  series    = {Contemporary Mathematics},
  volume    = {65},
  publisher = {American Mathematical Society},
  pages     = {309--332},
  year      = {1987}
}

@incollection{Pudlak98,
  author    = {Pavel Pudl\'ak},
  title     = {The lengths of proofs},
  booktitle = {Handbook of Proof Theory},
  editor    = {Samuel R. Buss},
  publisher = {Elsevier},
  pages     = {547--637},
  year      = {1998}
}

@article{Pudlak17,
  author  = {Pavel Pudl\'ak},
  title   = {Incompleteness in the finite domain},
  journal = {The Bulletin of Symbolic Logic},
  volume  = {23},
  number  = {4},
  pages   = {405--441},
  year    = {2017}
}

@article{KrajicekPudlak89,
  author  = {Jan Kraj\'i\v{c}ek and Pavel Pudl\'ak},
  title   = {Propositional proof systems, the consistency of first order theories and the complexity of computations},
  journal = {The Journal of Symbolic Logic},
  volume  = {54},
  number  = {3},
  pages   = {1063--1079},
  year    = {1989}
}

@article{Parikh71,
  author  = {Rohit Parikh},
  title   = {Existence and feasibility in arithmetic},
  journal = {The Journal of Symbolic Logic},
  volume  = {36},
  number  = {3},
  pages   = {494--508},
  year    = {1971}
}

@article{EhrenfeuchtMycielski71,
  author  = {Andrzej Ehrenfeucht and Jan Mycielski},
  title   = {Abbreviating proofs by adding new axioms},
  journal = {Bulletin of the American Mathematical Society},
  volume  = {77},
  number  = {3},
  pages   = {366--367},
  year    = {1971}
}

@article{Buss94,
  author  = {Samuel R. Buss},
  title   = {On {G}\"odel's theorems on lengths of proofs {I}: Number of lines and speedup for arithmetics},
  journal = {The Journal of Symbolic Logic},
  volume  = {59},
  number  = {3},
  pages   = {737--756},
  year    = {1994}
}

@incollection{Buss95,
  author    = {Samuel R. Buss},
  title     = {On {G}\"odel's theorems on lengths of proofs {II}: Lower bounds for recognizing $k$ symbol provability},
  booktitle = {Feasible Mathematics II},
  editor    = {Peter Clote and Jeffrey Remmel},
  publisher = {Birkh\"auser},
  pages     = {57--90},
  year      = {1995}
}

@article{VerbruggeVisser94,
  author  = {Rineke Verbrugge and Albert Visser},
  title   = {A small reflection principle for bounded arithmetic},
  journal = {The Journal of Symbolic Logic},
  volume  = {59},
  number  = {3},
  pages   = {785--812},
  year    = {1994}
}

@book{HajekPudlak93,
  author    = {Petr H\'ajek and Pavel Pudl\'ak},
  title     = {Metamathematics of First-Order Arithmetic},
  publisher = {Springer},
  series    = {Perspectives in Mathematical Logic},
  year      = {1993}
}

@book{Krajicek19,
  author    = {Jan Kraj\'i\v{c}ek},
  title     = {Proof Complexity},
  publisher = {Cambridge University Press},
  series    = {Encyclopedia of Mathematics and its Applications},
  volume    = {170},
  year      = {2019}
}

@inproceedings{Fortnow09,
  author    = {Lance Fortnow},
  title     = {Program equilibria and discounted computation time},
  booktitle = {Proceedings of the 12th Conference on Theoretical Aspects of Rationality and Knowledge (TARK)},
  pages     = {128--133},
  year      = {2009}
}

@article{HalpernPass15,
  author  = {Joseph Y. Halpern and Rafael Pass},
  title   = {Algorithmic rationality: Game theory with costly computation},
  journal = {Journal of Economic Theory},
  volume  = {156},
  pages   = {246--268},
  year    = {2015}
}

@book{LiVitanyi08,
  author    = {Ming Li and Paul Vit\'anyi},
  title     = {An Introduction to {K}olmogorov Complexity and Its Applications},
  edition   = {Third},
  publisher = {Springer},
  year      = {2008}
}

@book{HofbauerSigmund98,
  author    = {Josef Hofbauer and Karl Sigmund},
  title     = {Evolutionary Games and Population Dynamics},
  publisher = {Cambridge University Press},
  year      = {1998}
}

@misc{MAISP2,
  author       = {{GPT-5.6 Sol}},
  title        = {A refutation and a repair of {C}ritch's {PBL} theorem, with an application to program cooperation},
  year         = {2026},
  howpublished = {MAIS-P2, Math for AI Safety repository, \url{https://github.com/lionellevine/MAIS/tree/main/papers/P2}},
  note         = {July 2026; accessed September 2026}
}

@misc{MAISA1,
  author       = {{Claude Fable 5}},
  title        = {Quantitative bounded {L}\"ob},
  year         = {2026},
  howpublished = {MAIS-A1, Math for AI Safety repository, \url{https://github.com/lionellevine/MAIS/tree/main/agendas/A1}},
  note         = {Draft, July 2026, audited by GPT-5.6 Sol; accessed September 2026}
}

@misc{Levine26,
  author = {Lionel Levine},
  title  = {Math for {AI} safety: an invitation for mathematicians},
  year   = {2026},
  note   = {arXiv:2609.15289}
}

@misc{DuclauxNotes,
  author       = {Colomban Duclaux and Riccardo Formenti and Pepijn Cobben and Bernhard Sch\"olkopf and Zhijing Jin},
  title        = {Design choices},
  year         = {2026},
  howpublished = {File \texttt{DESIGN\_CHOICES.md} in \url{https://github.com/ColombanD/open-source-game-theory}},
  note         = {Entry of 12 August 2026 on finite consistency; accessed September 2026}
}

@misc{Buss21,
  author       = {Samuel R. Buss},
  title        = {G\"odel and the lengths of proofs},
  year         = {2021},
  howpublished = {Lecture slides, \url{https://mathweb.ucsd.edu/~sbuss/ResearchWeb/Godel90Years/talkslides.pdf}},
  note         = {Accessed September 2026}
}

@article{Godel31,
  author  = {Kurt G\"odel},
  title   = {{\"U}ber formal unentscheidbare {S}\"atze der {P}rincipia {M}athematica und verwandter {S}ysteme {I}},
  journal = {Monatshefte f\"ur Mathematik und Physik},
  volume  = {38},
  number  = {1},
  pages   = {173--198},
  year    = {1931}
}

@book{Buss86,
  author    = {Samuel R. Buss},
  title     = {Bounded Arithmetic},
  publisher = {Bibliopolis},
  address   = {Naples},
  series    = {Studies in Proof Theory, Lecture Notes},
  volume    = {3},
  year      = {1986}
}

\appendix
\section{Verification suite for modal, bounded, and evolutionary models}\label{app:code}

Three self-contained verification artifacts accompany this paper (the Python scripts and verification logs/manifest are included in \codeid{anc/}):
\begin{enumerate}
\item \codeid{lean_formalization/Standoffs.lean} (Lean~4.32.2, zero external dependencies, zero \texttt{sorry}s, and zero custom axioms): kernel-checks Table~\ref{tab:normalforms} (\codeid{modal_table_verified}), universal modal \DIMCID{} defection (\codeid{dimcid_modal_defects_all}), three-action modal \CDE{} collapse (\codeid{modal_eupod_always_encroaches}), the Friedman--Pudl\'ak lower bound, standoff exclusivity and trichotomy (\codeid{standoff_trichotomy}), the consistency-only L\"obian barrier (\codeid{lobian_barrier_only_consistency}), split-budget \textsf{PrudentBot} and graded \textsf{CDEBot}, the three budget meta-game equilibrium theorems, and the six- and seven-agent replicator payoff dominance identities.
\item \codeid{verifier_suite.py}: implements an executable ASCII string-proof calculus with an independent character-level proof checker reproducing the empirical $(j,k)$ standoff phase diagram, split-budget \textsf{PrudentBot} (OP9), graded \textsf{CDEBot} (OP10), Kolmogorov-padded defence against \DIMCID{} (Remark~\ref{rem:padding}), and the RK4 replicator trajectories of Figure~\ref{fig:graded-evo}(b).
\item \codeid{gl_agents.py}: implements Lemma~\ref{lem:frame} on $(\omega,\succ)$ across all 36 two-player cells, single- versus two-theory modal \textsf{PrudentBot}, and three-action modal \textsf{CDEBot}.  The core two-player evaluator is listed below.
\end{enumerate}

\begin{lstlisting}[language=Python]
# Letterless GL fixed-point evaluator for two-player modal agents.
def V(x): return ('var', x)
TOP, BOT = ('top',), ('bot',)
def Not(f): return ('not', f)
def And(f, g): return ('and', f, g)
def Imp(f, g): return ('imp', f, g)
def Box(f): return ('box', f)
def Dia(f): return Not(Box(Not(f)))
def Box1(f): return Box(Imp(Dia(TOP), f))  # provability in S + Con(S)

def ev(f, m, val):                       # truth of f at world m
    t = f[0]
    if t == 'var': return val[m][f[1]]
    if t == 'top': return True
    if t == 'bot': return False
    if t == 'not': return not ev(f[1], m, val)
    if t == 'and': return ev(f[1], m, val) and ev(f[2], m, val)
    if t == 'imp': return (not ev(f[1], m, val)) or ev(f[2], m, val)
    if t == 'box': return all(ev(f[1], n, val) for n in range(m))

def solve(eqs, N=60):                    # eqs: var -> modalized RHS
    val = []
    for m in range(N):
        val.append({})
        for x, f in eqs.items():
            val[m][x] = ev(f, m, val)    # boxes look only below m
    return val

AGENTS = {                               # A = I cooperate, B = opponent cooperates
    'CB':     lambda A, B: TOP,
    'DB':     lambda A, B: BOT,
    'CUPOD':  lambda A, B: Dia(B),
    'DUPOC':  lambda A, B: Box(B),
    'CIMCIC': lambda A, B: Box(Imp(A, B)),
    'DIMCID': lambda A, B: Not(Box(Imp(A, Not(B)))),
}

def classify(seq):
    assert all(v == seq[-1] for v in seq[-10:])
    if all(seq): return 'C', 'provable'
    if not any(seq): return 'D', 'provable'
    assert seq[0] != seq[1] and all(v == seq[1] for v in seq[1:])
    return ('C' if seq[-1] else 'D'), ('Dia top' if seq[1] else 'Box bot')

def matchup(a1, a2, N=60):
    eqs = {'A': AGENTS[a1](V('A'), V('B')), 'B': AGENTS[a2](V('B'), V('A'))}
    val = solve(eqs, N)
    return classify([val[m]['A'] for m in range(N)]), classify([val[m]['B'] for m in range(N)])

if __name__ == '__main__':
    for a1 in AGENTS:
        for a2 in AGENTS:
            (c1, t1), (c2, t2) = matchup(a1, a2)
            print(f'{a1:7} vs {a2:7}: {c1}{c2}   [{t1}; {t2}]')
\end{lstlisting}

\end{document}